\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.02in,top=1.02in,bottom=1.02in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,amsthm,booktabs,array}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{RGB}{22,48,72}
\definecolor{marine}{RGB}{0,88,98}
\usepackage[colorlinks=true,linkcolor=marine,citecolor=marine,urlcolor=marine,
  pdfauthor={Rui Hao},pdfsubject={Pipe Poiseuille flow}]{hyperref}
\hypersetup{pdftitle={CGI 85 \unichar{8212} Enlarging the Stability Radius of Pipe Poiseuille Flow from \unichar{957}\unichar{8311}\unichar{8260}\unichar{8312} to \unichar{957}\unichar{8309}\unichar{8260}\unichar{8310} under Zero Initial Axial Mean: A Conditional Result}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Om}{\mathcal O}
\newcommand{\Pn}{P_{\ne}}
\newcommand{\PP}{\mathbb P}
\newcommand{\St}{\mathcal A}
\newcommand{\La}{\mathcal L}
\newcommand{\BB}{\mathcal B}
\newcommand{\DD}{\mathcal D}
\newcommand{\Db}{\mathfrak D}
\newcommand{\ttt}{\mathfrak t}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\dy}{\dd y}
\newcommand{\dt}{\dd t}
\newcommand{\ds}{\dd s}
\newcommand{\dtau}{\dd\tau}
\newcommand{\bd}{\mathsf D}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Div}{\operatorname{div}}

\newcommand{\lo}{\mathrm{lo}}
\newcommand{\hi}{\mathrm{hi}}

\newcommand{\Crefp}[1]{\cite[#1]{C}}
\newcommand{\Mrefp}[1]{\cite[#1]{M}}
\newcommand{\RR}{\mathcal R}
\newcommand{\CC}{\mathcal C}
\newcommand{\NF}{N_{\mathrm{tot}}}
\newcommand{\eps}{\varepsilon}

\newcommand{\Lr}{\Lambda_{\mathrm{rot}}}

\newcommand{\ssect}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\begin{document}
\begin{center}
{\color{marine}\small\scshape CGI 85\enspace$\cdot$\enspace Analysis of the Navier--Stokes equations}\\[10pt]
{\LARGE\bfseries\color{ink} Enlarging the Stability Radius of Pipe Poiseuille Flow\\[4pt]
from \(\boldsymbol{\nu^{7/8}}\) to \(\boldsymbol{\nu^{5/6}}\) under Zero Initial Axial Mean:\\[4pt]
A Conditional Result}\\[10pt]
{\large Rui Hao}\\[5pt]
{\small This is the eighty-fifth paper in the series Complex Geometry of Integers.}
\end{center}

\begin{abstract}
The axial average of a perturbation can grow through the stress of its
nonzero axial modes, even when all three initial averages vanish.
For a fixed periodic pipe with prescribed pressure gradient and no slip,
we derive a stability estimate at physical \(H^2\) size \(d\le c\nu^{5/6}\),
conditional on five groups of estimates and solution results from two
preprints, specified in Section~14.
The nonzero modes have \(L^2\) decay rate \(c_0\sqrt\nu\), and the axial
mean differs from the fixed parabola by at most \(C\nu^{-4/3}d^2\)
in \(L^2\), uniformly in time. On dividing by this quadratic scale the
mean has a viscosity-dependent approximation with error \(O(\nu^{1/24})\).
The proof separates the two endpoints of the temporal spectrum and
bounds the late radial velocity directly. It combines this estimate
with radial localization of angular stresses, and uses two angular
orders in the equations for the mean and the change of variables.
We also prove a sufficient condition on the physical stress and
crossflow independently of these linear estimates.
\end{abstract}

\section{Problem and results}\label{sec:intro}

\ssect{How a mean appears}
Write \(P_0\) for the average over one axial period and set
\(a=\cos(2\pi z/L_z)\), \(b=\cos(2\pi z/L_z+\delta)\).
Both averages vanish, yet
\[
 P_0(ab)=\tfrac12\cos\delta
 =\begin{cases}
     1/2 & \delta=0,\\
     0 & \delta=\pi/2,\\
     -1/2 & \delta=\pi .
   \end{cases}
\]
This scalar example isolates the averaging step in the quadratic stress.
For the velocity field one must also account for incompressibility, the
divergence of the stress and its projection. In the rotating frame the
angular and axial Fourier labels form an integer lattice \((n,k)\in\Z^2\),
with axial frequency \(2\pi k/L_z\). Multiplication adds labels.
The axial average keeps pairs with opposite axial indices, even when
the angular indices do not cancel. This selection rule connects the
mean equation to the integer geometry studied in this series.

\ssect{Comparing the powers}
At \(\nu=2^{-24}\), the power \(\nu^{7/8}\) in \Mrefp{Theorem 1}
equals \(2^{-21}\), whereas \(\nu^{5/6}=2^{-20}\).
The factor of two compares the powers at equal prefactors. The
smallness constants in the two theorems may differ.

\ssect{The pipe and the data}

Let \(D=\{y\in\R^2:|y|<1\}\), \(\T_{L_z}=\R/(L_z\Z)\) and
\(\Om=D\times\T_{L_z}\) for a fixed \(L_z>0\). We use \(x\) or \(y\)
for a disk point, \(r\) for its radius and \(z\) for the axial coordinate.
The periodic part of the pressure is denoted by \(p_{\rm phys}\).
The imposed pressure drop, in units of pipe radius and centerline velocity,
gives
\begin{equation}\label{eq:NS}
 \partial_t u+u\cdot\nabla u-\nu\Delta u+\nabla p_{\rm phys}=4\nu e_3,
 \qquad \Div u=0,\qquad u|_{\partial D\times\T_{L_z}}=0 .
\end{equation}
Thus \(W=1-r^2,\ U_P=We_3\) give the reference velocity. The pressure
is determined up to a function of time. There is no adjustment of the forcing
to keep a prescribed flux. Let
\[
 P_0 f=L_z^{-1}\int_0^{L_z}f(\cdot,z)\dd z,\qquad \Pn=1-P_0 .
\]
The perturbation \(h_0=u(0)-U_P\) satisfies
\begin{equation}\label{eq:data}
 h_0\in H^2(\Om)^3\cap H^1_0(\Om)^3,\qquad
 \Div h_0=0,\qquad P_0(h_0)_1=P_0(h_0)_2=P_0(h_0)_3=0 .
\end{equation}
The zero trace is on the lateral wall and all fields are periodic in \(z\).
We use the physical norm
\[
 d^2=\|h_0\|_{H^2(\Om)}^2=\int_{\Om}
 (|h_0|^2+|\nabla h_0|^2+|\nabla^2 h_0|^2)\dd x\dd z
\]
with all ordered derivatives. A disk mean is extended constantly in \(z\)
when measured in the pipe, so its pipe \(L^2\) norm is \(\sqrt{L_z}\)
times its disk norm. No angular, axial, radial support or additional
componentwise smallness assumption is placed on the data.

For a datum \(g\) as in \eqref{eq:data}, denote by \(V^0[g]\) the solution
of the flat linearization
\begin{equation}\label{eq:flat}
 \partial_\tau V^0+W\partial_z V^0-2(y\cdot V_h^0)e_3
      -\nu\Delta V^0+\nabla p^0=0,\qquad V^0(0)=g ,
\end{equation}
with the same incompressibility, trace and periodicity conditions.
Here flat means that the disk coordinates are fixed. The actual curvature,
wall and axis are retained. Write \(V^0_\theta=e_\theta\cdot V_h^0\).
Define the full-frequency intensity and its tensor by
\[
 I_\nu^0[g]=\nu^{1/3}\int_0^\infty P_0((V^0_\theta[g])^2)\dtau,
 \qquad H_I=I e_\theta\otimes e_\theta .
\]
The response \(\mathcal J_s H\), defined in \eqref{eq:response}, first applies
the Stokes evolution to the projected negative divergence of \(H\), then
transports \(W\) by that crossflow through the Dirichlet heat equation.

\begin{theorem}[Conditional stability and quadratic response]\label{thm:main}
Assume the linear estimates, coordinate results and local solution
theory of the first versions of \cite{C,M} listed in
Section~\ref{sec:status}, with the uniformities stated there.
There are \(c,C,c_0,\nu_0>0\), depending only on \(L_z\) and the uniform
constants in these inputs, such that for \eqref{eq:data} and
\[
 0<\nu\le\nu_0,\qquad d\le c\nu^{5/6},\qquad
 \BB=\nu^{-4/3}d^2 ,
\]
there is a unique global strong solution of \eqref{eq:NS}. At fixed \(\nu\)
it converges to \(U_P\) in \(L^2(\Om)\) as \(t\to\infty\). Uniformly in
the datum and time,
\begin{align}
 \|\Pn u(t)\|_{L^2(\Om)}&\le C d e^{-c_0\sqrt\nu\,t},\label{eq:mainn}\\
 \sup_{t\ge0}\|P_0u(t)-U_P\|_{L^2(\Om)}
 &\le C\BB\le Cc^2\nu^{1/3}.\label{eq:maina}
\end{align}
For \(d>0\) we also have
\begin{equation}\label{eq:mainprofile}
 \sup_{s\ge0}
 \left\|\frac{P_0u(s/\nu)-U_P}{\BB}-
       e_3\mathcal J_s H_{I_\nu^0[h_0/d]}\right\|_{L^2(\Om)}
 \le C\nu^{1/24}.
\end{equation}
The regularity is \(u\in C_{\rm loc}([0,\infty);H^2)\cap
 L^2_{\rm loc}([0,\infty);H^3)\) with
\(\partial_t u\in L^2_{\rm loc}([0,\infty);H^1)\).
\end{theorem}

The profile in \eqref{eq:mainprofile} depends on viscosity.
The theorem makes no claim about an optimizing direction or a sharp exponent.
The separate Theorem~\ref{thm:disk} and Proposition~\ref{prop:composition}
give a criterion for the response on any existing solution, independently
of the modal argument. The proof of Theorem~\ref{thm:main} concludes in
Section~\ref{sec:finish}.

\subsection{Comparison with the preprints}

Write \(\delta_a=\|P_0h_0\|_{H^2(\Om)}\),
\(\delta_n=\|\Pn h_0\|_{H^2(\Om)}\) if a nonzero initial mean is temporarily
allowed. Orthogonality gives \(d^2=\delta_a^2+\delta_n^2\).
Both works below consider the fixed-period, fixed-pressure problem
\eqref{eq:NS}. We cite the specified first versions as preprints.

Chen, Masmoudi, Wei and Zhang \Crefp{Theorem 1.1} give a smallness
condition \(d\le c\nu\) and state the two estimates
\[
 \|\Pn u(t)\|_2\le C\delta_n e^{-b_0\sqrt\nu t},\qquad
 \|u(t)-U_P\|_2\le C\delta_n e^{-b_0\sqrt\nu t}
             +C(\delta_a/\nu+\delta_n^2/\nu^2).
\]
Their solution class in Section 1 includes \(C_{\rm loc}H^1_0\cap
L^2_{\rm loc}H^2\) with time derivative in \(L^2_{\rm loc}L^2\).
Their sharpness examples in Theorem 1.3 use a nonzero initial mean.
For compatible data their (1.4) controls the distance of the mean to a
time-dependent profile by \(C(\delta_a+\nu^{-1}\delta_n^2)\).
For the fixed profile \eqref{eq:maina} requires the displacement itself.

Meng \Mrefp{Theorem 1} gives separate conditions
\(\delta_a\le c\nu,\ \delta_n\le c\nu^{7/8}\), states the same form
of nonzero-mode decay, and bounds
\(\sup_t\|P_0u(t)-u^a(t)\|_2\) by \(C\nu^{-4/3}\delta_n^2\),
where \(u^a\) starts with \(U_P+P_0h_0\) alone. Both preprints state global
existence, uniqueness and return at fixed viscosity on their respective balls,
with constants depending only on the period. For \eqref{eq:data},
\(u^a=U_P\), and the latter bound gives \(O(\nu^{5/12})\) at that radius.
Meng's Proposition 12 states a normalized \(O(\nu^{1/204})\) approximation
on the zero-mean \(7/8\) ball. Its proof motivates \eqref{eq:mainprofile}.
Meng's Theorem 3 concerns departure at size \(\nu^{2/3}\) along a selected
annular direction with specified remainders. Such a statement gives no
stability estimate on the full ball of that size.

For \(0<\nu<1\) the \(5/6\) radius enlarges the \(7/8\) radius by the
factor \(\nu^{-1/24}\) at equal prefactors. This is exactly the gain sought
in the weaker estimates below. The nonlinear theorems of \cite{C,M} cannot
be applied at this enlarged radius. We use the linear estimates and the
coordinate construction with their own smallness assumptions checked
at the point of use. Throughout, \(\lesssim\) allows constants independent
of \(\nu\), the observation time and the Fourier indices, with \(L_z\)
and the stated input constants fixed.

\ssect{The interval for the threshold exponent}
Following \Mrefp{p.~3}, let \(\beta_*\) be the infimum of the exponents
\(\beta\) for which every family satisfying \eqref{eq:data} with
\(d=o(\nu^\beta)\) gives global strong solutions for all sufficiently
small \(\nu\) and \(\sup_{t\ge0}\|u(t)-U_P\|_{L^2(\Om)}\to0\)
as \(\nu\downarrow0\). Under the hypotheses of Theorem~\ref{thm:main},
\eqref{eq:mainn}--\eqref{eq:maina} bound this supremum by
\(C(d+\nu^{-4/3}d^2)\), so \(\beta_*\le5/6\).
For the lower bound assume in addition the departure result of
\Mrefp{Theorem 3}. With zero remainder and fixed small \(\eps>0\),
the data \(\eps\nu^{2/3}H\) there have size \(o(\nu^\beta)\) for
every \(\beta<2/3\), yet the mean departs by at least \(c_*\eps^2\)
at \(s_{\rm dep}/\nu\). The full departure dominates the mean departure
by orthogonality. Hence \(2/3\le\beta_*\le5/6\). Relative to
\([2/3,7/8]\) in \Mrefp{p.~3}, the interval width decreases from
\(5/24\) to \(4/24\), a reduction of \(20\%\). Sufficiency at \(2/3\)
on the full data class \eqref{eq:data} remains unresolved here.

\subsection{How the estimates fit together}

The linear forced evolution costs \(\nu^{-1/2}\) in the forcing norm.
At size \(d\), a quadratic forcing bound \(C\nu^{-1/3}d^2\) then feeds
back an amount \(C\nu^{-5/6}d^2\). This explains the radius in
Theorem~\ref{thm:main}. The full estimate is just sufficient for
absorption. A second estimate, weaker by \(11/24\) of an angular derivative,
gains \(\nu^{1/24}\). This gain makes the linear comparison and the mean
approximation uniform at the stated radius.

Sections~\ref{sec:disk}--\ref{sec:return} isolate the physical conclusion.
Sections~\ref{sec:system}--\ref{sec:graph} compare the actual, regular
and fixed coordinate systems. The product estimates are proved in
Sections~\ref{sec:modal}--\ref{sec:tangential}. In particular,
Lemma~\ref{lem:late} uses two different widths at the axis and wall.
Lemma~\ref{lem:vertex} checks the powers for the shorter intervals needed by
tangential transport. Section~\ref{sec:dual} uses longer intervals for the
adjoint of the mean equation. Sections~\ref{sec:close}--\ref{sec:finish}
close the estimates and return to physical space. The appendices supply
the scalar estimates and the proof of the frequency localization.
\section{The response of the physical mean}\label{sec:disk}

This section gives an implication for the actual disk equations. Its hypotheses involve the
stress and a bound on the crossflow. They make no reference to a choice of coordinates or
to a linearized resolvent. The proof adapts the response calculation in
\Mrefp{Sections 9--10} to a crossflow which may be large for a short time.

Write \(s=\nu t\), \(P_0u=(\nu m,W+q)\) and \(u'=\Pn u\). The two stresses, evaluated at
\(t=s/\nu\), are \(T=P_0(u'_h\otimes u'_h)\) and \(T_3=P_0(u'_h u'_3)\).
We take the divergence of a matrix along its second index. Let \(\St=-\PP\Delta\) be the
positive no-slip Stokes operator on the disk, \(\PP\) the disk Leray projection and
\(\La=-\Delta_D\) the positive Dirichlet Laplacian. Axial averaging gives
\begin{equation}\label{eq:disk}
\begin{aligned}
 m_s+\St m&=-\PP\Div(m\otimes m+\nu^{-2}T),\qquad \Div m=0,\\
 q_s+\La q&=2y\cdot m-\Div(mq+\nu^{-1}T_3),\\
 (m,q)|_{\partial D}&=0,\qquad (m,q)|_{s=0}=0 .
\end{aligned}
\end{equation}
The forcing \(4\nu e_3\) cancels \(-\nu\Delta W\). The factor \(2\) and the sign of the
source follow from \(\nabla W=-2y\). A flux constraint would change this equation.

For disk tensors define
\[
 \ttt(H)=\sup_{0\ne\psi\in C^\infty(\overline D)}
 \frac{|\langle H,\psi\rangle|}
 {\|\psi\|_2^{1/2}\|\psi\|_{H^1}^{1/2}},\qquad
 K_s H=-e^{-s\St}\PP\Div H\quad(s>0),\qquad K_s=0\quad(s\le0).
\]
The test functions have the same tensor type as \(H\). We use \((H^1)^*\) for the
dual with no restriction on the boundary trace. Write
\begin{equation}\label{eq:response}
 \mathcal J_s H=2\int_0^s e^{-(s-v)\La}(y\cdot K_v H)\dd v ,
 \qquad H_I=I e_\theta\otimes e_\theta .
\end{equation}
Equivalently \(\mathcal J_s H_I=\RR_s f_I\), where
\(f_I=-\PP\Div H_I\) and \(\RR_s f=2\int_0^s e^{-(s-v)\La}(y\cdot e^{-v\St}f)\dd v\).
Formula \eqref{eq:response} fixes the interpretation at the axis and at the wall.

\begin{lemma}[Disk kernels]\label{lem:kernel}
For some \(\kappa>0\) and \(s>0\),
\begin{equation}\label{eq:kernel}
 \|K_s H\|_3\lesssim e^{-\kappa s}\min\{
 s^{-11/12}\ttt(H),\,s^{-2/3}\|H\|_2,\,s^{-7/6}\|H\|_{(H^1)^*}\}.
\end{equation}
An infinite norm can be dropped. For \(a>0\) we have
\begin{equation}\label{eq:translate}
 \int_\R\|(K_{s-a}-K_s)H\|_3\ds\lesssim a^{1/12}\ttt(H).
\end{equation}
\end{lemma}
\begin{proof}
The spectral theorem, Poincar\'e's inequality and
\(\|w\|_3\lesssim\|w\|_2^{2/3}\|\nabla w\|_2^{1/3}\) bound the Stokes semigroup from
\(L^2_\sigma\) to \(L^3\) by \(C e^{-2\kappa s}s^{-1/6}\). By duality and a second
half step, the gradient of \(e^{-s\St}\PP g\) has \(L^2\) and \(H^1\) norms bounded
by \(C e^{-\kappa s}\|g\|_{3/2}\) times \(s^{-2/3}\) and \(s^{-7/6}\), respectively.
Here we used the disk \(H^2\) Stokes estimate. Pairing the gradient with \(H\) gives
\eqref{eq:kernel}. A time derivative adds one to each singular exponent. For
\(0<a<1\), integrate the first kernel up to \(2a\) and its time derivative times \(a\)
from \(2a\) to infinity, using \(s-a\ge s/2\) in the latter range. Both integrals
are \(O(a^{1/12})\). Integrability suffices when \(a\ge1\).
\end{proof}

\begin{theorem}[A sufficient stress and crossflow estimate]\label{thm:disk}
Let \(0<\nu\le1\), \(p=1/24\), \(\Theta=\nu^{-5/3}d^2\) and
\(\BB=\nu^{-4/3}d^2=\nu^{1/3}\Theta\), with \(d>0\).
Suppose a strong solution of \eqref{eq:disk} satisfies, for fixed \(C_*,c_*>0\),
\begin{align}
 \int_0^\infty (1+s/\sqrt\nu)\ttt(T(s))\ds
 &\le C_*\nu^{2/3}d^2,\qquad
 \|(T,T_3)\|_{L^2_sL^2}\le C_*\nu^{1/8}d^2,\label{eq:stress}\\
 \|m(s)\|_\infty&\le C_*\Theta
  \big(\nu^p+\nu^{-p}e^{-c_*s/\sqrt\nu}\big).\label{eq:env}
\end{align}
If \(\Theta\) is sufficiently small depending only on these constants and the disk,
then, with \(\bar T=(\nu^2\BB)^{-1}\int_0^\infty T(s)\ds\),
\begin{align}
 \|m\|_{L^1_sL^3}+\nu^{-11/24}\|\nu m\|_{L^\infty_sL^2}
   +\|q\|_{L^\infty_sL^2}+\|q\|_{L^2_sH^1}&\lesssim\BB,\label{eq:meanbounds}\\
 \sup_{s\ge0}\|q(s)/\BB-\mathcal J_s\bar T\|_2&\lesssim\nu^p.\label{eq:meanapprox}
\end{align}
The same conclusions hold on a finite interval with all integrals restricted to it.
\end{theorem}

\begin{proof}
All absorptions can first be performed on a finite interval. From \eqref{eq:env},
finite area and integration of the fast exponential,
\begin{equation}\label{eq:mm}
 \|m\otimes m\|_{L^1_s L^2}\lesssim
 \Theta\nu^p\|m\|_{L^1_s L^3}+\Theta^2\nu^{1/2-2p}.
\end{equation}
Indeed multiply the slow part by \(\|m\|_2\) and use the full bound for the other
factor in the fast part. Since \(1/2-2p=10/24>1/3+p\), the second term is
\(O(\nu^p\BB)\). The \(L^1_sL^3\) Duhamel estimate uses the first two kernels
in \eqref{eq:kernel}, with \(\nu^{-2}\int\ttt(T)\le C_*\BB\).
Absorb the first term of \eqref{eq:mm}. This proves the \(L^1_sL^3\) estimate and
\(\|m\otimes m\|_{L^1_sL^2}\lesssim\nu^p\BB\).

Testing the first equation by \(m\) removes the advection exactly. It gives
\[
 \nu\|m\|_{L^\infty_s L^2}\lesssim\nu^{-1}\|T\|_{L^2_sL^2}
 \lesssim\nu^{11/24}\BB .
\]
In the second energy test, the integrals of the two sources are bounded by
\(2\|m\|_{L^1_sL^2}\|q\|_{L^\infty_sL^2}\) and
\(\nu^{-1}\|T_3\|_{L^2_sL^2}\|\nabla q\|_{L^2_sL^2}\).
Advection again vanishes. This proves \eqref{eq:meanbounds}. In particular
\[
 \|mq\|_{L^2_sL^2}\lesssim
 \Theta\big(\nu^p\|q\|_{L^2_sL^2}
 +\nu^{1/4-p}\|q\|_{L^\infty_sL^2}\big)\lesssim\nu^p\BB .
\]
The heat equation maps a divergence of an \(L^2_sL^2\) vector and an \(L^1_sL^2\)
source boundedly into \(L^\infty_sL^2\). Thus omitting \(mq,\nu^{-1}T_3\) and
replacing \(m\) by \(K*(\nu^{-2}T)\) changes \(q\) by at most \(C\nu^p\BB\).

Finally put \(T_*=T/(\nu^2\BB)\) and extend it by zero outside the interval.
Minkowski's inequality and \eqref{eq:translate} give
\[
 \|K*T_*-K_{\cdot}\bar T\|_{L^1_sL^3}
 \lesssim\int_0^\infty v^{1/12}\ttt(T_*(v))\dd v
 \lesssim \nu^{1/24}.
\]
The last step uses \(x^{1/12}\le1+x\) and \(\nu^2\BB=\nu^{2/3}d^2\).
Applying the heat estimate once more proves \eqref{eq:meanapprox}.
\end{proof}

\begin{remark}[Normalization]\label{rem:sign}
The positive exponent \(2/3\) in \eqref{eq:stress} matters.
This is the power printed in \Mrefp{p.~23, (70)}.
We derive it below from the change of time and the two horizontal factors. A bound with \(\nu^{-2/3}d^2\) alone would fail to
give the claimed scale after multiplication by \(\nu^{-2}\).
\end{remark}
\section{From the moving disk to the stress}\label{sec:return}

Here we specify how much information on the nonzero modes suffices for the profile.
The change of variables is that of \Crefp{Section 23}. Let
\[
 x=X(\tau,y)=y-\eta(\tau,y),\quad
 \frac{d\tau}{dt}=a(\tau)=1+\alpha(\tau),\quad
 B_X=I-M,\quad M=\bd\eta,\quad A_X=B_X^{-1},
\]
where \(\bd=D_y\), \(J=\det A_X\), \(C_X=JB_X\) and \(\tau(0)=0\).
A superscript \(\#\) means composition with \((t(\tau),X(\tau,y),z)\).
The Piola representation is
\begin{equation}\label{eq:piola}
 u_h^\#=C_X(v+V_h),\qquad
 u_3^\#=aW+h+JV_3,\qquad
 P_0V=0,\quad \Div_y v=\Div_{y,z} V=0 .
\end{equation}
Here \(h\) is a scalar disk field. We use the flat measure
\(dr\,d\theta\,dz\) only for the estimates of the pulled back fields. Set
\[
 \|f\|_m=\|f\|_{L^2(dr\,d\theta\,dz)},\quad
 H^{i,j}=H^i_\theta H^j_z,\qquad
 B_h(V)=\|V_h\|_{L^2(dr)H^{1,0}},\quad B_r(V)=\|V_r\|_m .
\]
The subscript \(m\) on a norm denotes measure and is independent of the mean in
\eqref{eq:disk}. In this section \(L^q_\lambda\) means the \(L^q_\tau\) norm after
multiplication by \(e^{\lambda\tau}\), with \(b=b_1\sqrt\nu>0\).

\begin{proposition}[Stress comparison]\label{prop:composition}
Suppose \(\eta|_{\partial D}=0\),
\(\sup_\tau(\|M\|_\infty+|\alpha|)\le1/4\) and
\begin{equation}\label{eq:mapshort}
 \sup_\tau e^{-b\tau/2}(\|M\|_\infty+|\alpha|)\lesssim\nu^{1/3}.
\end{equation}
Assume there are nonnegative functions \(A,B\) such that
\begin{align}
 \|A\|_{L^\infty_b}+\sqrt\nu\|B\|_{L^2_b}&\lesssim d,
 &\|V\|_{L^2(dr)H^{1,0}}&\lesssim A,\nonumber\\
 \sup_r\|V(r)\|_{H^{1,0}}&\lesssim(AB)^{1/2},
 &\|B_r(V)+\nu^{1/6}B_h(V)\|_{L_b^2}&\lesssim d .\label{eq:readin}
\end{align}
For a comparison field \(V^0[g]\) with \(g=h_0/d\), assume
\begin{equation}\label{eq:compare}
 \nu^{1/6}\|B_h(V-dV^0[g])\|_{L^2_\tau}\lesssim \nu^p d .
\end{equation}
Then \eqref{eq:stress} holds. Moreover
\begin{equation}\label{eq:intens}
 I_\nu^0[g]=\nu^{1/3}\int_0^\infty P_0((V_\theta^0[g])^2)\dtau,\quad
 \|I_\nu^0[g]\|_{L^1(dr)L^2_\theta}\lesssim1,\quad
 \sup_s\|\mathcal J_s(\bar T-H_{I_\nu^0[g]})\|_2\lesssim\nu^p .
\end{equation}
The same assertion holds on intervals with corresponding upper limits of integration.
\end{proposition}
\begin{proof}
The trace needed here has a factor \(r\) even for a smooth test tensor. Integration of
the derivative of \(r^2\|\psi(r)\|_{L^2_\theta}^2\) from zero gives
\begin{equation}\label{eq:psitrace}
 \sup_{0<r<1} r\|\psi(r)\|_{L^2_\theta}
 \lesssim\|\psi\|_2^{1/2}\|\psi\|_{H^1}^{1/2}.
\end{equation}
Indeed the two integrals are bounded by \(2\|\psi\|_2^2\) and
\(2\|\psi\|_2\|\bd\psi\|_2\). All maps \(y-\lambda\eta(y)\), \(0\le\lambda\le1\),
fix the boundary, are injective by the Lipschitz bound, and cover the disk by degree.
Their composition operators are uniformly bounded on \(L^2\) and \(H^1\).

In the pairing with \(T\), the coefficients \(C_X\) and \(J^{-1}\) are uniformly
bounded. Use \eqref{eq:psitrace} on \(\psi\circ X\), Cauchy--Schwarz in \(z\)
and \(H^1_\theta\subset L^\infty_\theta\) on one velocity. This yields
\(\ttt(T(s))\lesssim B_h(V(\tau))^2\). In particular
\[
 \int(1+s/\sqrt\nu)\ttt(T)\ds
 \lesssim \nu\int(1+\sqrt\nu\,\tau)B_h(V)^2\dtau
 \lesssim \nu\,(\nu^{-1/6}d)^2 .
\]
Here \(ds=(\nu/a)d\tau\), a factor needed for both stress estimates.
For the second estimate the disk \(L^2\) norm of either axial average is bounded by
\(CA(AB)^{1/2}\), since \(r\le1\). Thus
\[
 \|(T,T_3)\|_{L^2_sL^2}
 \lesssim\sqrt\nu\|A\|_\infty\|A\|_{L^2}^{1/2}\|B\|_{L^2}^{1/2}
 \lesssim \nu^{1/2-1/8-1/4}d^2 ,
\]
where \(\|A\|_{L^2}\lesssim\nu^{-1/4}d\).

Write \(R=P_0(V_h\otimes V_h)\). Using the Frobenius product gives the exact identity
\begin{equation}\label{eq:barpair}
 \langle\bar T,\psi\rangle=
 \frac{\nu^{1/3}}{d^2}\int_0^\infty\!\!\int_D
 \frac{C_X R C_X^T}{aJ}:\psi(X)\dy\dtau .
\end{equation}
Terms with at least one radial velocity cost \(C\nu^{1/6}\) in \(\ttt\),
by \(\nu^{1/3}d^{-2}\|B_r\|_2\|B_h\|_2\). Replacing the matrix factors and
\(1/(aJ)\) by their identity values costs \(C\nu^{1/3}\) in \(\ttt\), by
\eqref{eq:mapshort}. The remaining composition error \(E\) satisfies
\[
 \ttt(E)\lesssim 1,\qquad \|E\|_{(H^1)^*}\lesssim\nu^{1/6}.
\]
For the second estimate integrate \(\bd\psi\) on the straight paths above to get
\(\|\psi\circ X-\psi\|_2\lesssim\|\eta\|_\infty\|\psi\|_{H^1}\).
Use \(\|\eta\|_\infty\le 2\|M\|_\infty\), the uniform \(H^1\) bound and
\eqref{eq:psitrace}. The spare exponential in \eqref{eq:readin} absorbs the
weight in \eqref{eq:mapshort}. Splitting the time integral in \eqref{eq:kernel}
at \(\sqrt\nu\) now gives
\[
 \|K_{\cdot} E\|_{L^1_s L^3}
 \lesssim(\sqrt\nu)^{1/12}+\nu^{1/6}(\sqrt\nu)^{-1/6}
 \lesssim\nu^{1/24}.
\]
Finally replace \(V_\theta\) by \(d V_\theta^0[g]\). Factoring the difference of
squares and using \eqref{eq:readin}--\eqref{eq:compare} bounds the integrated
difference in \(L^1(dr)L^2_\theta\) by \(C\nu^p\) after normalization.
This norm controls \(\ttt\) by \eqref{eq:psitrace}. The same product estimate
bounds \(I_\nu^0[g]\). Use \(\sup_s\|\mathcal J_s H\|_2\lesssim
\|K_{\cdot}H\|_{L^1_sL^3}\) to conclude.
\end{proof}
\section{Equations and norms on the disk}\label{sec:system}

We give the equations used below to make the pressure convention and the nonlinear
terms precise. They follow from the change of variables in \Crefp{(23.1), (23.7)--(23.10)}
and \Mrefp{(5), (6) and Section 7}. Put \(G=A_XA_X^T\), \(g_X=\tr G\),
\(H_p=(aJ)^{-1}\operatorname{diag}(G,1)\), and
\(\mathcal T f(y)=\int_0^1\bd f(\lambda y)\dd\lambda\).
Here \(f(0)\) in spatial formulas denotes a center value. Choose the map by
\begin{equation}\label{eq:coord}
\begin{aligned}
 a_\tau&=4\nu/a-2\nu g_X(0),&
 \gamma&=(\nu/a)[\mathcal T g_X+(g_X(0)-2/a)y],\\
 \eta_\tau-(\nu/a)G:\bd^2\eta&= B_X\gamma-C_X v/a,&
 (\eta,\alpha)|_{\tau=0}&=(0,0).
\end{aligned}
\end{equation}
All velocities, the scalar \(h\) and the displacement have zero lateral trace.
The drift follows from \(y\cdot\mathcal T f=f(y)-f(0)\), so that transport
and diffusion of \(aW\) have their prescribed constant part. The fluctuation equation is
\begin{equation}\label{eq:fluc}
 V_\tau+W\partial_z V-2(y\cdot V_h)e_3
 -(\nu/a)(G:\bd^2+\partial_z^2)V+H_p\nabla p'=F=S_c+S_m+Q .
\end{equation}
We write \(\nabla=(\bd,\partial_z)\) and \(p'\) for the nonzero-mode pressure.
For \(K=C_X\) or \(J\), set
\[
 \mathcal D_K Z=(2\nu/a)\sum_{i,j=1}^2 G_{ij}K^{-1}(\partial_i K)\partial_jZ,
 \qquad M_i=A_X\partial_i M ,
 \qquad Z_\gamma=\bd\gamma-(\Div\gamma)I .
\]
With \(q_\eta=\sum_{i,j}G_{ij}[\tr(M_iM_j)-\tr M_i\tr M_j]\) the sources are
\begin{equation}\label{eq:sources}
\begin{aligned}
 S_{c,h}&=-\gamma\cdot\bd V_h+Z_\gamma V_h+\mathcal D_{C_X} V_h,\\
 S_{c,3}&=-\Div_y(\gamma V_3)-(\nu/a)q_\eta V_3+\mathcal D_J V_3,\\
 S_{m,h}&=-(2/a)A_X\bd(C_Xv)V_h-(h/a)\partial_z V_h,\\
 S_{m,3}&=-(h/a)\partial_z V_3-a^{-1}V_h\cdot\bd h,\\
 Q&=-a^{-1}\Pn[V\cdot\nabla(JV)]
 +(J/a)\big(A_X[\Pn(V_h\otimes V_h):\bd^2\eta],0\big).
\end{aligned}
\end{equation}
In particular the first term of \(S_{m,h}\) has a factor two. One copy comes
from differentiating the Piola coefficient with the material operator. The
other comes from differentiating the mean velocity. The identity
\((V_h\cdot\bd B_X)V_h=-(V_h\otimes V_h):\bd^2\eta\) fixes the last sign.

Set \(R=P_0(V_h\otimes V_h)\), \(R_3=P_0(V_h V_3)\) and
\begin{equation}\label{eq:diskforce}
 F_v=-a^{-1}A_X\Div(C_X R),\qquad F_h=-(J/a)\Div(JR_3).
\end{equation}
The disk pressure is denoted by \(\pi\). For \(\mathcal H=\partial_\tau-\nu\Delta_y\),
the equations of the two means are
\begin{equation}\label{eq:meancoord}
\begin{aligned}
 \mathcal H v+\bd\pi
 &= F_v+\nu(G/a-I):\bd^2 v+(I-G/(aJ))\bd\pi-\gamma\cdot\bd v\\
 &\quad +Z_\gamma v+\mathcal D_{C_X}v-a^{-1}A_X\bd(C_Xv)v,\\
 \mathcal H h
 &= F_h+\nu(G/a-I):\bd^2h-\gamma\cdot\bd h.
\end{aligned}
\end{equation}
The scalar in \eqref{eq:meancoord} is the entire remainder \(h\) in
\eqref{eq:piola}. In particular \(J^{-1}h\) would obey a different equation.

\subsection{Energies and the angular multiplier}

Let \(\Omega=\partial_\theta\) act on Cartesian entries and let \(\rho=\sqrt r\),
\(w=r^{-1/2}\). On pipe fields put
\begin{equation}\label{eq:xy}
\begin{aligned}
 \|U\|_{\mathcal X}
 &=\|(r^{-1}\Omega^2U_h,\partial_z U_h,r\partial_z^2U_h,
             (1,\Omega,r\partial_z)\partial_z U_3)\|_m,\\
 \|U\|_{\mathcal Y}&=\|((1,\Omega)U_h,r\partial_z U)\|_m,\\
 A&=\|V\|_{\mathcal X},\qquad B=\|\nabla V\|_{\mathcal X},\qquad
 \DD=\delta_n+\nu^{-1/2}\|F\|_{L^2_{2b}\mathcal Y}.
\end{aligned}
\end{equation}
The velocity index determines the weight on differentiated arrays. An axial mode
has \(\ell\in(2\pi/L_z)\Z\), \(L=|\ell|\). Only \(\ell\ne0\) enters \(\mathcal X\).
We retain \(2b\) on the source, as in the printed \Mrefp{(7)}.
The angular interpolation
\(\|\Omega f\|_2^2\le\|\Omega^2 f\|_2\|f\|_2\) and \(L\gtrsim1\) yield
\(\|V\|_{L^2(dr)H^{1,0}}\lesssim A\). They also give
\(\|\partial_r V\|_{L^2(dr)H^{1,0}}\lesssim B\) by expanding \(\partial_r\)
in Cartesian derivatives. Integrating the derivative of the squared norm from the
wall proves the radial supremum in \eqref{eq:readin}.

For disk fields set
\[
 \begin{aligned}
 |f|_w&=\|f\|_{L^2(dr)H^1_\theta},&
 |f|_\rho&=\|rf\|_{L^2(dr\,d\theta)},\\
 \CC(f)&=\sup_r\|f(r)\|_{H^1_\theta},&
 I(f)&=\|f\|_{L^2(D)}+\|w\Omega\bd f\|_{L^2(D)} .
 \end{aligned}
\]
Write \(B_d(f)=\|f\|_{L^2(D)}+|\bd^2 f|_w\). The disk estimates used below include
\begin{equation}\label{eq:embeds}
 |\bd f|_w+\CC(f)\lesssim I(f),\quad
 |f|_w+|\bd f|_w+\CC(\bd f)\lesssim B_d(f),\quad
 |h|_w\lesssim|\bd h|_\rho .
\end{equation}
The first two are \Crefp{Lemmas 20.1 and 23.3}. For the last, integrate
\((r|h|^2)'\) using the wall value and use \(|\Omega h|\le r|\bd h|\) for
the angular part. The same proof applies after rotation smoothing.

With outer norms in \(\tau\), define
\begin{equation}\label{eq:energies}
\begin{aligned}
 E_v(v,\pi)&=\|I(v)\|_\infty+\sqrt\nu\|B_d(v)\|_2+
     \nu^{-1/2}\big\||v_\tau|_w+|\bd\pi|_w\big\|_2,\\
 E_h(h)&=\big\||\bd h|_\rho\big\|_\infty+
                    \sqrt\nu\big\||\bd^2h|_\rho\big\|_2,\\
 E_X(\eta,\alpha)&=\nu^{-1}\big\||M_\tau|_w+|\alpha_\tau|\big\|_\infty
   +\nu^{-1/2}\big\||\bd M_\tau|_w+|\alpha_\tau|\big\|_2\\
 &\quad+\big\|\|\eta\|_{L^2(D)}+|\bd^2 M|_w+|\alpha|\big\|_\infty\\
 &\quad+\sqrt\nu\big\|\|\eta\|_{L^2(D)}+|\bd^3 M|_w+|\alpha|\big\|_2 .
\end{aligned}
\end{equation}
The operator \(\Lr\) is the inhomogeneous angular derivative of order one for
simultaneous rotation of argument and tensor indices. In a rotating orthonormal
frame it multiplies mode \(n\) by \(\langle n\rangle=(1+n^2)^{1/2}\).
A minus subscript applies \(\Lr^{-\delta}\) before the norm, with
\begin{equation}\label{eq:powers}
 x=e=5/6,\qquad p=1/24,\qquad \delta=11/24,\qquad
 s_\theta=1-\delta=13/24 .
\end{equation}
At each fixed tensor rank the Cartesian and rotating angular norms are equivalent
by finitely many frequency shifts. Rotation intertwines gradient, divergence, Leray
projection, the radial integral \(\mathcal T\), and center evaluation with the
corresponding rotation of the output. Thus the lower norms use the same linear
estimates. We use \(H^{s_\theta}_\theta\subset L^\infty_\theta\), the algebra
property of \(H^{s_\theta}_\theta\), and multiplication
\(H^1_\theta\times H^{-\delta}_\theta\to H^{-\delta}_\theta\).
The last assertion follows by interpolation between \(L^2,H^1\) and duality.
These facts allow a weak scalar estimate without differentiating an extra angle.

\subsection{Damped and regular parts}

Set \(b'=3b/4\), \(b''=2b/3\) and \(b'''=b/2\).
For \(d_X=\Div\eta\) introduce the linear operator
\[
 \mathcal L_X(\eta,\alpha)=
 \binom{\mathcal H\eta-2\nu[\mathcal T d_X+(d_X(0)+\alpha)y]}
       {\partial_\tau\alpha+4\nu(d_X(0)+\alpha)} .
\]
Define the fast parts by zero initial and Dirichlet data, with \(\Div v_f=0\), through
\begin{equation}\label{eq:fast}
 (\mathcal H+b)(v_f,h_f)+(\bd\pi_f,0)=(F_v,F_h),\qquad
 (\mathcal L_X+b'')(\eta_f,\alpha_f)=(-v_f,0).
\end{equation}
The remainder of every field has subscript \(g\). This splitting is applied to
the actual sources. The fields \(v_f,h_f\) may depend on the whole solution.

Use \(E_{v,f},E_{h,f}\) on the arguments multiplied by \(e^{b\tau}\),
\(E_{X,f}\) on the pair multiplied by \(e^{b''\tau}\), and ordinary energies for
the regular part. With \((\widehat\eta,\widehat\alpha)=
 e^{b'''\tau}(\eta_f,\alpha_f)\), put
\begin{equation}\label{eq:yf}
 Y_f=\big\||\bd\widehat\eta|_w+|\widehat\alpha|\big\|_\infty+
 \sqrt\nu\|B_d(\widehat\eta)\|_2+
 \nu^{-1/2}\big\||\widehat\eta_\tau|_w+b''|\widehat\eta|_w+b''|\widehat\alpha|\big\|_2 .
\end{equation}
Write \(E_{j,g}\) for regular energies. Our dimensionless quantities are
\begin{equation}\label{eq:Ndef}
\begin{aligned}
 N_f&=\nu^{-e}(E_{v,f}+E_{h,f})+
 \nu^{-1}\big\||v_f|_w+|h_f|_\rho\big\|_{L^2_{b'}}
 +\nu^{1-e} E_{X,f}+\nu^{-1/2}Y_f,\\
 N_v&=\nu^{-1}(E_{v,g}+E_{h,g}),\qquad N_X=E_{X,g},\\
 \NF&=N_f+N_v+N_X+\nu^{-p}(N_{f,-}+N_{v,-}+N_{X,-}) .
\end{aligned}
\end{equation}
In \(N_{f,-}\) omit only the low term containing \(|h_f|_\rho\).
In \(N_{v,-}\) retain only \(E_{v,g,-}\). The fast scalar still needs its higher
weak energy. The scalar \(\alpha\) is invariant under rotation and is included in
both displacement norms.
\section{The pressure comparison at the endpoint}\label{sec:graph}

We work on an arbitrary smooth interval on which \(\NF\le k\), where \(k\) is
a small absolute constant after \(L_z\) is fixed. The following bookkeeping
uses only the norms of Section~\ref{sec:system}. Denote the size of the map by
\(m_X=\CC(M)+|\alpha|\), \(h_1=\CC(\bd M)\), \(h_2=|\bd^2M|_w\), with subscripts
\(f,g\) for their evaluations on the two parts. The subscript on \(m_X\)
distinguishes it from the physical crossflow.

\begin{lemma}[Time scales of the coefficients]\label{lem:powers}
Table~\ref{tab:fast} gives bounds \(C\NF\nu^{j/24}\) for the fast fields.
A blank denotes an unused entry. The estimates hold with any fixed exponential
rate strictly below \(b'''\). The supremum for the high derivatives
\(|\bd v_f|_w,|\bd h_f|_\rho\) retains \(b\), and that for \(h_{2f}\) retains \(b''\),
also in the weaker norms. With \(\lambda=\min(1,\nu\tau)\),
\begin{equation}\label{eq:regshort}
 \frac{|M_g|_w+|\alpha_g|}{\lambda}
 +\frac{|\bd M_g|_w}{\lambda^{1/2}}+
 \frac{m_{Xg}}{\lambda^{3/4}}+\frac{h_{1g}}{\lambda^{1/4}}+h_{2g}
 \lesssim N_X \quad(\tau>0).
\end{equation}
The same bound holds with minus subscripts throughout.
\end{lemma}

\begin{table}[ht]
\centering\small
\caption{Powers of \(\nu^{1/24}\) supplied by the fast energies.}\label{tab:fast}
\begin{tabular}{@{}lrr@{\hskip 1.8em}lrr@{}}
\toprule
Quantity & \(\sup\)&\(L^2\)&Quantity&\(\sup\)&\(L^2\)\\
\midrule
\(|v_f|_w\)&26&20&\(|M_f|_{w,-}+|\alpha_f|\)&13&\\
\(\CC(v_f)\)&23&17&\(m_{Xf,-}\)&9&\\
\(|\bd v_f|_w+|\bd h_f|_\rho\)&20&14&\(h_{1f,-}\)&1&\\
\(|\bd^2v_f|_w+|\bd^2h_f|_\rho\)&&8&\(h_{2f,-}\)&$-3$&\\
\(|\bd\pi_f|_w+|\partial_\tau v_f|_w\)&&32&
\(|\bd v_f|_{w,-}+|\bd h_f|_{\rho,-}\)&21&\\
\midrule
\(|M_f|_w+|\alpha_f|\)&12&&\(h_{1f}\)&0&$-6$\\
\(|\bd M_f|_w\)&4&0&\(h_{2f}\)&$-4$&$-10$\\
\(m_{Xf}\)&8&2&\(|\bd^3 M_f|_w\)&&$-16$\\
\(|M_{f,\tau}|_w+|\alpha_{f,\tau}|\)&&14&\(|\bd M_{f,\tau}|_w\)&&8\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
Integrating the regular time derivative from zero gives the first power
of \(\lambda\). For each derivative in the angular norm the one-dimensional
interpolation and trace inequalities imply
\[
 |\bd M|_w\lesssim |M|_w^{1/2}(|M|_w+h_2)^{1/2},\quad
 \CC(M)\lesssim |M|_w^{3/4}(|M|_w+h_2)^{1/4},\quad
 h_1\lesssim |M|_w^{1/4}(|M|_w+h_2)^{3/4}.
\]
For the first inequality one may use the weighted disk interpolation in
\Mrefp{(43)} applied before taking the radial trace. This step controls the
transverse derivatives as well as the radial derivative. For the trace apply
the one-dimensional inequality to \(M,\bd M\) and their angular derivatives,
using \([\partial_r,\Omega]=0\). This gives \eqref{eq:regshort}. On the fast part
the low and high powers are \(12,-4\), giving \(4,8,0\) by these interpolations.
For the weaker estimate the pair is \(13,-3\), giving \(5,9,1\).

A supremum with a spare fixed fraction of \(b\) costs six units in \(L^2_\tau\).
The \(L^2\) bound on \(\bd M_f\) uses \(Y_f\) directly. Differentiating the
conjugated fields adds terms \(b''(M_f,\alpha_f,\bd M_f)\) with powers at least
\(18,18,12\) in \(L^2\). The differentiated high energies supply \(20-6=14\)
and \(8\), respectively. Likewise \(b v_f\) costs at most \(C\nu^{36/24}\NF\)
using the low \(L^2_{b'}\) term. For the supremum of \(v_f\) one can integrate
its weighted derivative, or use
\[
 \|e^{b'\tau}v_f\|_{L^\infty w}^2
 \le 2\|e^{b'\tau}v_f\|_{L^2 w}
       \|\partial_\tau(e^{b'\tau}v_f)\|_{L^2 w}.
\]
The latter even gives \((24+32)/2=28\). We retain \(26\), which suffices.
Radial interpolation against \(20\) gives \(23\) for \(\CC(v_f)\).
The remaining entries follow from \eqref{eq:energies}--\eqref{eq:Ndef}.
\end{proof}

\subsection{Low and high axial frequencies}

We specify the external linear estimates. In the next proposition the input from
\cite{C} is the flat pressure projection of Lemma 20.8, the pressure estimates
in Steps 2--3 of Lemma 20.9, Proposition 21.1, and Lemmas 22.2--22.4 for a
reference map of small energy. We use them at \(s_{\rm wt}=1/2\) in the
weight convention of that paper. This symbol is unrelated to slow time.
Choose \(b_1\) so that \(4b_1<c_{\rm low}\sqrt{2\pi/L_z}\) in \Crefp{Section 22},
reducing it to accommodate Proposition 21.1 as well.

For \(0<\nu L^2\le2\) write \(\nabla_\ell=(\bd,i\ell)\),
\(\Phi=-i y\cdot V_{h,\ell}\), and
\(\|U\|_{Z_\ell}=\|(1,\Omega,rL)U\|_{L^2(dr\,d\theta)}\).
The norm (20.6) of \cite{C} is
\begin{equation}\label{eq:graph}
 \mathcal G_\ell(V)=\nu\|\nabla_\ell V\|_{\mathcal X_\ell}
 +\nu(\nu L^2)^{1/3}\|\nabla_\ell^2V\|_{\mathcal Y_\ell}
 +\sqrt\nu\,L\|\Phi\|_{Z_\ell}.
\end{equation}
Let \(B_j\) denote the spatial differential expression in \eqref{eq:fluc} without
pressure for map \(j\in\{X,g,0\}\) (actual, regular, identity). Write \(H_j\) for
its pressure matrix. Define \(\Pi_j f=f-H_j\nabla_\ell q\) by
\((H_j\nabla_\ell q,\nabla_\ell\varphi)=(f,\nabla_\ell\varphi)\) on the disk
and \(A_j=\Pi_j B_j\) in this subsection. Here \(A_X,B_X\) as \emph{operators}
will be written \(A_{\rm act}, B_{\rm act}\) to distinguish the coordinate
matrices. Denote the actual projection by \(\Pi\).

\begin{proposition}[Comparison with a regular map and with the identity]\label{prop:graph}
Subject to the stated linear estimates of \cite{C}, the solution of \eqref{eq:fluc}
satisfies
\begin{equation}\label{eq:graphout}
 \|A\|_{L^\infty_b}+\sqrt\nu\|B\|_{L^2_{2b}}
 +\nu^{5/6}\|\nabla^2 V\|_{L^2_{2b}\mathcal Y}
 +\|r V_r\|_{L^2_{2b}L^2(dr)H^{1,1}}\lesssim\DD .
\end{equation}
On low axial modes it has the exact decomposition \(V=V^0+V^1\), where \(V^0\)
is the homogeneous flat solution on the given fluctuation datum and \(V^1\)
the zero-data flat solution with force
\begin{equation}\label{eq:flatforce}
 F^1_\ell=\Pi F_\ell+(A_0-A_{\rm act})V_\ell .
\end{equation}
With the force extended by zero beyond the interval, we have
\begin{align}
 \nu^{-1/2}\|F^1\|_{L^2_{7b/4}\mathcal Y}&\lesssim\DD,\label{eq:Fstrong}\\
 D_-:=\nu^{-1/2}\|F^1\|_{L^2_{3b/2}\mathcal Y,-}
 &\lesssim\nu^{-1/2}\|F\|_{L^2_{3b/2}\mathcal Y,-}+\nu^p\NF\DD .
 \label{eq:Fweak}
\end{align}
Below \(\Db=\DD+\nu^{-p}D_-\). The strong nonautonomous estimate uses only
\(\DD\), avoiding a circular estimate for \(D_-\).
\end{proposition}

\begin{proof}
The range of each projection consists of solenoidal fields with zero weak normal
trace. The flat gradient projection maps \(\mathcal Y_\ell\) to \(Z_\ell\) by
\Crefp{Lemma 20.8, Step 1}. For the actual map solve for the gradient by the
Neumann series with perturbation \(P^\nabla_\ell(I-H_p)\). Its norm on
\(Z_\ell\) is \(O(k)\). The same holds after applying \(\Lr^{-\delta}\) since
the flat projection intertwines rotations and \(H^1_\theta\) multiplies both
\(H^{1-\delta}_\theta\) and \(H^{-\delta}_\theta\). This proves the two
projection bounds with constants independent of \(\ell\).

Let \(j=g\) or \(0\). Fix the sign of the reference pressure by
\(A_j V=B_j V+H_j\nabla_\ell p_j\). Applying the actual projection gives
\[
 (A_j-A_{\rm act})V
 =\Pi\{(B_j-B_{\rm act})V+(H_j-H_p)\nabla_\ell p_j\}.
\]
The two pieces of the reference pressure satisfy
\begin{align*}
 \|\nabla_\ell p_{j,d}\|_{Z_\ell}&\lesssim
                 \nu\|\nabla_\ell^2V\|_{\mathcal Y_\ell},\\
 \sup_r\big(\|\nabla_\ell p_{j,\Phi}\|_{H^1_\theta}
             +Lr\|\nabla_\ell p_{j,\Phi}\|_{L^2_\theta}\big)
 &\lesssim L\|\Phi\|_{Z_\ell}.
\end{align*}
The second inequality uses the shear divergence and the radial trace in
\Crefp{Lemma 20.9}. The reference \(g\) starts at the identity and
\(E_{X,g}\le k\). All high derivatives used for this pressure therefore belong
to the regular map. Multiplication against the two estimates gives
\begin{equation}\label{eq:compareop}
 \|(A_g-A_{\rm act})V\|_{\mathcal Y_\ell}
 \lesssim \NF\left(\nu^{8/24}\nu\|\nabla_\ell^2V\|_{\mathcal Y_\ell}
                   +\nu^{12/24}L\|\Phi\|_{Z_\ell}\right)
 \lesssim k\mathcal G_\ell(V).
\end{equation}
The viscosity estimate uses \(\CC(M_f)+|\alpha_f|\). The shear estimate
uses \(|M_f|_w+|\alpha_f|\) against a radial supremum. The two ratios to
\eqref{eq:graph} are \(L^{-2/3}\) and \(1\), up to fixed constants.
Both endpoint powers suffice for absorption. The stronger assumptions
\(\nu^{17/48},\nu^{13/24}\) of \Mrefp{Lemma 5} are unnecessary here.

Apply \Crefp{Lemma 22.4} to \((\partial_\tau+A_g)V=
 \Pi F+(A_g-A_{\rm act})V\). The right side belongs to the common range.
Freeze the reference at the interval endpoints, extend this right side by
zero and use Lemma 22.3 for identification on the interval. Absorb
\eqref{eq:compareop} in \(L^2_{2b}\mathcal G_\ell\) before square summation.
For \(\nu L^2>2\), the actual coefficient differences and their first angular
derivatives are \(O(k)\) in \(L^\infty\), since
\(|\Omega M|\le r|\bd M|\). Thus \Crefp{Proposition 21.1} applies directly at
weight \(2b\le c_s\nu L^2\). On this range \(A\) in \(L^2_{2b}\) is controlled
mode by mode by \(L^{-1}B\) and \(L^{-1}\lesssim\sqrt\nu\).
This gives \eqref{eq:graphout}, using \(\|rV_r\|_{L^2(dr)H^{1,1}}\lesssim A\)
at high frequencies and the last graph term at low frequencies.

For \(j=0\) use \eqref{eq:regshort}. Multiplication by \(e^{-c b\tau}\)
changes \(\lambda^\beta\) into \(O_c(\nu^{\beta/2})\). In the strong estimate
the powers are again \(8,12\), now with the spare \(b/4\). In the weak estimate
the two powers are \(9,13\) using the spare \(b/2\). Indeed a weak coefficient
of order \(1-\delta>1/2\) multiplies a strong horizontal \(H^1_\theta\)
factor into \(H^{1-\delta}_\theta\), and a strong axial \(L^2_\theta\)
factor into \(H^{-\delta}_\theta\). Smooth matrix inversion preserves these
bounds by the algebra property. Division by \eqref{eq:graph} leaves a gain
\(\nu^{1/24}\) in the weak estimate. This proves \eqref{eq:Fstrong} and
\eqref{eq:Fweak}. The flat evolution has the same initial condition and its
projected equation is exactly \eqref{eq:flatforce}, giving the asserted
decomposition by uniqueness.
\end{proof}
\section{Modal estimates and radial derivatives}\label{sec:modal}

This section separates the estimates inherited from the linear theory from the
extra uniform estimates needed below. Set \(N=|n|\), \(M_n=1+N\),
\(\kappa=(N^2+L^2r^2)^{1/2}\), \(K=1+N+Lr\), \(P=(N^2+L^2)^{1/2}\).
The polar order is \(n\), with axial frequency \(\ell\ne0\).
For \(N\ge1\) put \(k_r=\kappa/r\), \(D_k=(\partial_r,k_r)\).
Write \(|f|=\|f\|_{L^2(dr)}\) for modal amplitudes and
\([f]=\|e^{b\tau} f\|_{L^2(d\tau\,dr)}\), with the indicated angular and axial
norms for sums. At each radius set
\[
 Y(Z)=\|Z_h\|_{H^{1,0}}+\|r\partial_z Z\|_{H^{0,0}},\qquad
 T_1(Z)=\|Z\|_{H^{1,1}}+\|r\partial_z^2 Z\|_{H^{0,0}} .
\]
Let \(Y_n(Z)=M_n|Z_h(r)|+rL|Z(r)|\) pointwise.
Write \(\Lambda_z\) for the multiplier \(L\) on nonzero modes.

\subsection{Linear inputs from the two preprints}\label{sec:linearinputs}

We use the flat estimates in \Crefp{Lemmas 14.5, 14.14, 17.6, Proposition 18.1,
Lemmas 18.2--18.4, 19.1--19.7 and Proposition 19.8} through the decomposition in
\Mrefp{Lemma 6 and its proof}. Here is the precise convention. At low axial
frequency we apply the linear parts of that proof separately to \(V^0,V^1\)
of \eqref{eq:flatforce}. At high axial frequency keep the actual solution
and use \Crefp{Proposition 21.1}. Denote a modal input cost by \(E_{n\ell}\)
or simply \(E\). The homogeneous cost is bounded by the physical \(H^2\)
norm of that mode, and the zero-data cost by its
\(\nu^{-1/2}L^2_{7b/4}\mathcal Y_\ell\) force norm. Their squared sum is
\(O(\DD^2)\) by \eqref{eq:Fstrong}. Applied after rotation smoothing, the
zero-data cost has squared sum \(O(D_-^2)\) using \(3b/2\) instead.
Angular square summation always uses simultaneous rotation. In particular
physical Cartesian derivatives are included in the data cost. All unweighted
sums over modes in this section are square sums unless specified otherwise.

The radial component is denoted by \(v_*=(V_r)_{n\ell}\). For \(N\ge1\) let
\(\Phi=-irv_*\) and
\[
 T_p\Phi=\Phi''+(r^{-1}-2L^2r/\kappa^2)\Phi'-k_r^2\Phi .
\]
The poloidal and toroidal components in the order \(r,\theta,3\) are
\[
 V^p=(i\Phi/r,-n\Phi'/\kappa^2,-\ell r\Phi'/\kappa^2),\qquad
 V^o=(0,\ell r,-n)u/\kappa .
\]
The scalar \(u\) solves \((\partial_\tau+i\ell W+\nu\mathcal H_o)u=g_*\),
where
\[
 \mathcal H_o=-\partial_r^2-r^{-1}\partial_r+k_r^2+P_o,\qquad
 P_o=L^2(2N^2+L^2r^2)/\kappa^4 .
\]
Use \(U\) for the poloidal velocity and the toroidal response to the applied
force, viscous coupling and lift residual. Denote the latter response by
the ordinary toroidal response. The remaining field \(S\) contains the explicit
initial lift and the zero-data response to \(g_*=-2in\Phi/\kappa\). Thus
\(V=U+S,\ S_r=0\). At \(n=0\) put the meridional part and the ordinary swirl
in \(U\), and the swirl lift \(G_0 g_0\) in \(S\).
For clarity, put
\[
 \beta=(1-i\sgn\ell)\sqrt{2\nu L},\qquad
 \beta_1(\tau)=-\beta\tanh(\beta\tau)/(4\nu).
\]
In the formulas below \(G_0\) denotes the appropriate multiplier in
\Crefp{Lemmas 18.4 and 19.2}, namely
\[
 G_0=e^{-i\ell\tau+\beta_1 r^2}
 \begin{cases}
 e^{-\nu L^2\tau}/\cosh(\beta\tau), & N\ge1,\\
 1/\cosh^2(\beta\tau),&N=0 .
 \end{cases}
\]
For \(N\ge1\) the scalar lift is \(G_0 u_0\) with
\(u_0=(\ell r g_\theta-n g_3)/\kappa\) for the initial velocity \(g\).
For \(N=0\) the heat factor is \(g_0=e^{\nu\tau\mathcal B_0}g_\theta\),
where \(\mathcal B_0=\partial_r^2+r^{-1}\partial_r-r^{-2}-L^2\)
has regular axis and Dirichlet wall conditions. In the splitting
\(\partial_r V=Z^a+Z^b\), differentiate \(U,S\) respectively, except that
\(G_0\partial_r g_0\) belongs to \(Z^a\). All high axial modes belong to
\(U,Z^a\).

For precision we list the bounds from \Mrefp{(11)--(19)} used as inputs.
Subscripts on brackets indicate the angular order with \(L^2_z\).
\begin{align}
 \sup_r\big(\|V_r\|_{H^{1,0}}+\sqrt r\|\partial_z V_r\|_{H^{0,0}}\big)
 &\lesssim A,\qquad
 \sum_{n,\ell}L[\sqrt K(rv_*',K v_*)]^2\lesssim\DD^2,
 \label{eq:vrbase}\\
 [U_h]_1+\nu^{1/4}[\partial_r U_h]_1&\lesssim\DD,\notag\\
 \intertext{and, writing \(U_\theta=U_\theta^{(0)}+U_\theta^{(1)}\)
 as in \Mrefp{(19)},}
 [U_\theta^{(0)}]_2+\nu^{1/6}[r^{-2/3}U_\theta^{(1)}]_2 &\lesssim\DD,\label{eq:us}\\
 [r^{-2/3}S_\theta]_2+[r^{1/3}V_3]_1+
        \nu^{1/12}[S_\theta/r]_2&\lesssim\nu^{-1/6}\DD,\label{eq:ss}\\
 [Y(Z^a)]+\nu^{1/4}[T_1(Z^a)]&\lesssim\nu^{-1/4}\DD,\label{eq:za}\\
 \sup_\tau e^{b\tau}\big(\|r^{-1/2}Y(\Lambda_z^{1/6}Z^b)\|_{L^2(dr)}
       +\|\Lambda_z^{2/3}Z^b\|_m\big)&\lesssim\nu^{-1/3}\DD .\label{eq:zb}
\end{align}
Here \(U_\theta^{(1)}\) contains the low axial poloidal component at \(N\ge4\)
and the ordinary low axial toroidal component at every \(N\ge1\).
The remaining terms of \(U_\theta\) comprise \(U_\theta^{(0)}\).
Thus \(B_r\) and \(\nu^{1/6}B_h\) have \(L_b^2\) norm \(O(\DD)\).
These are linear inputs after Proposition~\ref{prop:graph}.
With \(b_1\) small one can use an intermediate weight, in particular
\(3b/2\) with input \(7b/4\), or \(b\) with input \(3b/2\).

\subsection{Gains from the axial frequency}

\begin{lemma}\label{lem:traces}
Under these linear inputs,
\begin{align}
 R_V&=\sup_r\big(\|V_h\|_{H^{1,1}}+\|r\partial_z^2 V\|_{H^{0,0}}\big),
 &\|R_V\|_{L^2_{3b/2}}&\lesssim\nu^{-1/3}\DD,\label{eq:R}\\
 [Y(\Lambda_z^{1/4}Z^a)]&\lesssim\nu^{-1/4}\DD,
 &\sup_\tau e^{b\tau}\|r\partial_z Z^a_{3,\lo}\|_{m,r<1/2}&\lesssim\DD .
 \label{eq:extraa}
\end{align}
Here the first line follows by radial trace from an \(L^2(dr)\) bound of
\(C\nu^{-1/6}\DD\) at the same time weight. We also have
\begin{equation}\label{eq:highS}
 [r^{-2/3}\Lambda_z^{1/3}(S_\theta,U_\theta^{(1)})]_2\lesssim\nu^{-1/6}\DD,
 \qquad \sup_\tau e^{b\tau}\|S_\theta/r\|_{L^2(dr)H^{2,0}}\lesssim\DD .
\end{equation}
The corresponding linear bounds hold on \(V^1\) with a minus subscript and cost
\(D_-\) at time weight \(b\).
\end{lemma}

\begin{proof}
For the first line, \(L\ge\nu^{-1/3}\) gives the desired volume estimate
by \(L^{-1}\|B\|_{L^2_{2b}}\), using \Crefp{(23.3)}. For smaller \(L\)
bound \([LK V_h]+[rL^2V_3]\) per mode. The poloidal input
\(\sqrt L[\kappa^{3/2}V^p]\lesssim E\) costs at most \(C\sqrt L E\).
For \(n=0\) the analogous input is
\(\sqrt L[\sqrt K(r\psi',K\psi)]\lesssim E\), with \(v_*=i\psi\),
\(\ell V_3=-(\psi'+\psi/r)\). It gives the same cost. The toroidal
expression is bounded by \(CL^2[ru]\). For the ordinary part use
\([ru]\lesssim L^{-3/2}E\), and for the rest use
\([r^{1/3}\kappa u]\lesssim\nu^{-1/6}L^{-4/3}E\) and
\((Lr)^{2/3}\lesssim\kappa\). For the ordinary swirl use
\([K U_\theta]\lesssim L^{-1/2}E\). For its lift use
\(\sup_\tau|K^2g_0/r|\lesssim E\) and the Gaussian of \Mrefp{(21)}.
Specifically the supremum in \(r\) of
\(e^{3b\tau/2}|G_0|Lr/(1+Lr)\) is bounded by
\(\min(1,C\nu^{-1/2}\tau^{-3/2})\) up to time \(c(\nu L)^{-1/2}\),
then by \(C\nu^{1/4}L^{3/4}e^{-c'\sqrt{\nu L}\tau}\).
Its time \(L^2\) norm is \(O(\nu^{-1/6}+\sqrt L)\). These bounds give
the asserted volume estimate. Integrate squared norms from the wall, discarding
the favorable derivative of \(r^2\), and interpolate with \(\|B\|_{L^2_{2b}}\)
to obtain \eqref{eq:R}. In particular \(R_V\lesssim B\) also holds pointwise
by the wall and axial Poincar\'e.

We detail the ordinary toroidal contribution to \eqref{eq:extraa}.
The input bounds of \Mrefp{p.~9} are
\begin{equation}\label{eq:ordinary}
\begin{aligned}
 [rg_*]&\lesssim\sqrt\nu L^{-1}E,\qquad
 [r\mathcal H_o u]+[\kappa D_k u]\lesssim\nu^{-1/2}L^{-1}E,\\
 [ru]&\lesssim L^{-3/2}E,\qquad
 [r^{5/3}u]\lesssim\nu^{1/6}L^{-5/3}E.
\end{aligned}
\end{equation}
The real part in \(r^2dr\) gives
\([rD_k u]^2\lesssim[ru][r\mathcal H_o u]\).
Use \(Y_n(\partial_rV^o)\lesssim Lr|D_k u|\). This proves the first estimate.
For the supremum use the identity
\[
 \Re\int r^{8/3}\bar u\mathcal H_o u\dd r
 =\int r^{8/3}\left(|u'|^2+
     (k_r^2+P_o-25/(18r^2))|u|^2\right)\dd r .
\]
The derivative gives \(25/36\) of the inverse-square term by Hardy's inequality.
Since \(N^2\ge1\), a positive fraction of both terms remains. Thus
\([r^{4/3}D_k u]^2\lesssim[r^{5/3}u][r\mathcal H_o u]\).
Test the weighted evolution with \(\mathcal H_2=\mathcal H_o-r^{-1}\partial_r\),
symmetric in \(r^2dr\), acting on \(e^{b\tau}u\). Integration by parts in
the skew term leaves \(W'\), so
\begin{align*}
 \sup_\tau e^{2b\tau}|rD_k u|^2
 &\lesssim([rg_*]+\nu[r\mathcal H_o u])[r\mathcal H_2u]
 +b[rD_k u]^2+L[r^{5/3}u][r^{4/3}D_k u]\\
 &\lesssim L^{-2}E^2 .
\end{align*}
Indeed \([r\mathcal H_2u]\lesssim[r\mathcal H_o u]+[D_k u]\).
These calculations extend by approximation in the source norm of
\eqref{eq:ordinary} and zero initial data.

For the poloidal part use \Crefp{(5.14), Lemmas 19.4--19.7} with
\(\rho_0=\min(1,P(1-r))\). The inputs are
\((\nu L)^{1/4}[T_p\Phi]\lesssim E\) and
\(\sup e^{b\tau}|\rho_0T_p\Phi|\lesssim E\). In the interior use
\[
 \partial_r V^p_3=-\ell r\, T_p\Phi/\kappa^2-\ell\Phi/r,\qquad
 L^2|\Phi|\lesssim L|D_k\Phi|\lesssim|\rho_0T_p\Phi|.
\]
At \(N=1\) the last estimate uses Step 2 of Lemma 19.7.
The stronger replacement of \(L\) by \(k_r\) on \(D_k\Phi\) fails there,
as seen by taking \(\Phi=r\) near zero with a smooth outer cutoff.
For the meridional part use \(\mathcal B_0=\partial_r^2+r^{-1}\partial_r-r^{-2}-L^2\),
\(\ell V_3'=-\mathcal B_0\psi-L^2\psi\),
\((\nu L)^{1/4}[r\mathcal B_0\psi]\lesssim E\) and the interior bound of
\Crefp{Lemma 18.2}. The ordinary swirl and \(G_0\partial_r g_0\) obey the
\((\nu L)^{-1/4}\) bound of \Mrefp{p.~11}. High modes use
\(L^{1/4}Y_n\lesssim L^{-3/4}T_1\) mode by mode, with \(T_1\) on the same field.

Finally the factor \(\Lambda_z^{1/3}\) in \eqref{eq:highS} follows for
\(N\ge1\) toroidal terms from \(L[r^{1/3}\kappa u]\lesssim\nu^{-1/6}L^{-1/3}E\).
For the swirl lift obtain the estimate by integrating in radius using
\(|g_0(r)|\lesssim r^{3/4}E\) and \(\|e^{b\tau}G_0(\tau,r)\|_2
 \lesssim\nu^{-1/6}(Lr)^{-1/3}\).
For the poloidal term in \(U_\theta^{(1)}\) interpolate two thirds of
\([N^{3/2}V_\theta^p]\lesssim L^{-1/2}E\) with one third of
\([N^3r^{-2}V_\theta^p]\lesssim\nu^{-1/2}E\) for \(N\ge4\).
For the ordinary toroidal term, \eqref{eq:ordinary} gives
\([r^{1/3}\kappa u]\le[r^{5/3}u]^{1/2}[\kappa^2u/r]^{1/2}
 \lesssim\nu^{-1/6}L^{-4/3}E\).
The supremum follows from \(L\sup e^{b\tau}|\kappa u|\lesssim E\)
for the two parts of \(S\) at \(N\ge1\) and the heat bound on \(K^2g_0/r\)
at \(N=0\).
\end{proof}
\section{Products with a radial derivative}\label{sec:radial}

\subsection{Two radial traces}

Put \(f=\partial_z V_r\). The divergence identity in Cartesian components and the
modal bound in \eqref{eq:vrbase} give
\begin{equation}\label{eq:tracef}
\begin{aligned}
 r\partial_r V_r&=-e_\theta\cdot\Omega V_h-r\partial_zV_3,\\
 \sup_r\big(\|V_r\|_{H^{1,1/2}}+\sqrt r\,\|f\|_{H^{1/2,0}}\big)&\lesssim A,\\
 \left\|\sup_r\left(\sqrt r\,\|V_r\|_{H^{1,1/2}}+
 r\|f\|_{H^{1/2,0}}+r\|f\|_{L^\infty_\theta L^2_z}\right)\right\|_{L_b^2}
 &\lesssim\DD .
\end{aligned}
\end{equation}
Indeed integrate the squared radial-velocity norm from the wall and pair
\(\partial_zV_r\) with \(\partial_r V_r\) in \(L^2(dr)H^{1,0}\).
For the first trace of \(f\) use
\(\|\partial_z V_r\|_{L^2(dr)H^{1,0}}\|r\partial_z\partial_r V_r\|_m\).
For the integrated traces, the monotonicity of \(rK^2\) gives
\[
 \sup_r rLK^2|v_*|^2\le
 2L|K^{3/2}v_*|\,|\sqrt K\,r v_*'|.
\]
Use \(LrM_n\lesssim K^2\) and, for the angular supremum,
\(\sum_n Lr/(1+|n|+Lr)^2\lesssim1\) at fixed \(\ell,r\).
Both traces of \(f\) on \(r\ge1/2\) also hold in \(L^2_{\theta,z}\)
after division by \(\sqrt{1-r}\). Use the wall value and Cauchy--Schwarz
on \(f'\), with the divergence identity or \(r\sqrt{LK}v_*'\) respectively.

\begin{proposition}[Strong quadratic estimate]\label{prop:strongQ}
On a smooth interval with \(\NF\le k\), under the linear inputs of
Section~\ref{sec:modal},
\begin{equation}\label{eq:strongQ}
 \|Q\|_{L^2_{2b}\mathcal Y}
 +\big\||F_v|_w+|F_h|_\rho\big\|_{L^2_{2b}}
 \lesssim\nu^{-1/3}\DD^2 .
\end{equation}
\end{proposition}
\begin{proof}
For terms without \(\partial_r\) on the velocity, the horizontal products are
\(V_\theta\Omega V_h/r\) and \(V_3\partial_z V_h\).
In the first use the trace of \(V_\theta\), in the second that of \(\partial_z V_h\).
For the output \(r\partial_z\) use the following factorizations with the
first factor in the radial supremum,
\[
 (\partial_z V_\theta)\Omega V,\qquad V_\theta\Omega\partial_z V,\qquad
 (r\partial_z V_3)\partial_z V,\qquad (r\partial_z^2 V)V_3.
\]
Here and below fixed constants from changing frames are harmless.
Use \(H^{1,1}\subset L^\infty\),
\(H^{1,0}\cdot H^{0,1}\subset L^2\) and
\(\|T_1(V)\|_{L^2(dr)}+\|r^{-1}\Omega V_h\|_{L^2(dr)H^{1,0}}\lesssim A\)
from \Crefp{(23.3)}. Thus the cost is bounded by
\(C\|e^{2b\tau}R_V A\|_2\). Coefficients in \eqref{eq:sources} and their
required first derivatives have uniformly bounded \(\CC\) norms.

In the contribution \(V_r Z^b\), when \(\partial_z\) misses \(V_r\) use the
integrated \(\sqrt r V_r\) trace and the first bound of \eqref{eq:zb}.
Use \(H_z^{1/2}\subset L_z^6\) and \(H_z^{1/6}\subset L_z^3\).
When it hits \(V_r\), pair \(rf\) in \(L^\infty_\theta L^2_z\)
with \(Z^b\) in \(L^2_\theta H_z^{2/3}\).
For \(Z^a\) the Hilbert-valued inequality
\[
 \|w_0\|_{L^\infty_z H}\lesssim
 \|\Lambda_z^{1/4}w_0\|_{L^2_z H}^{2/3}
 \|\Lambda_z w_0\|_{L^2_z H}^{1/3}
\]
follows by splitting its nonzero Fourier series at \(M\) with costs
\(M^{1/4}\) and \(M^{-1/2}\). Apply it to \(Z_h^a\) in \(H^1_\theta\)
and \(r\partial_z Z^a\) in \(L^2_\theta\). By \eqref{eq:za}--\eqref{eq:extraa}
the cost in \(L^2_bL^2(dr)\) is
\(C\nu^{-(1/4)(2/3)-(1/2)(1/3)}\DD=C\nu^{-1/3}\DD\).
This also estimates \(rf Z_h^a\) using the instantaneous trace of \(\sqrt r f\).

For \(rf Z^a_3\) with \(\nu L^2>2\) on the second factor, use
\(\sqrt r\|Z\|_\infty\lesssim(Y(Z)T_1(Z))^{1/2}\) from angular
interpolation with values in \(H^1_z\). In this range \(Y\lesssim\sqrt\nu T_1\),
so this costs only \(C\nu^{-1/4}\DD\). For the other modes use the following
three regions, with spaces indicating the tangential norms.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Radius & First factor & Second factor\\
\midrule
\(r<\nu^{1/3}\)&\(\sqrt r f\) in \(H^{0,0}\)&
 \(\sqrt r Z^a_3\) in \(H^{1,1}\)\\
\(\nu^{1/3}\le r\le1/2\)&\(rf\) in \(L^\infty_\theta L^2_z\)&
 \(Z^a_3\) in \(H^{0,1}\)\\
\(r>1/2\)&\(\sqrt r f\) in \(H^{1/2,0}\)&
 \(\sqrt r Z^a_3\) in \(H^{1/3,1}\)\\
\bottomrule
\end{tabular}
\end{center}
The first row gains \(\nu^{1/6}\) on \(\nu^{-1/2}\).
The second uses the integrated trace and the interior supremum in
\eqref{eq:extraa} at a cost \(r^{-1}\le\nu^{-1/3}\).
The last uses two thirds of \(Y\) and one third of \(T_1\) on the second factor.
Use \(L^3_\theta L^2_z\) and \(L^6_\theta L^\infty_z\), respectively.

Finally \(\Div P_0(V_h V_i)=P_0(V\cdot\nabla V_i)\) by solenoidality.
For the horizontal mean omit the output axial derivative. For the scalar
mean the required output is \(r L^2_\theta\). Pair at opposite axial
frequencies using \(L^2_z\) on each factor, using \(L\gtrsim1\) on the
differentiated input in place of the omitted axial derivative. The term
\(P_0(V_3\partial_z V_3)\) vanishes. Products with a derivative of \(C_X\)
or \(J\) use the same bounds with one fewer derivative on a velocity.
This gives the two remaining estimates.
\end{proof}

\subsection{Further modal weights}

We record the derivation of the strengthened estimates needed for the
weak radial product. Superscript \(0\) on a field designates the low
homogeneous solution in this section. For the time supremum the estimates are
\begin{align}
 \sup_\tau e^{b\tau}\left(
 |r^{-1/2}L^{5/12}Y_n(Z^b)|+M_n^{1/2}L^{2/3}|Z^b|\right)
 &\lesssim\nu^{-1/3}E,\label{eq:zbplus}\\
 \sup_\tau e^{b\tau}|\sqrt r(1-r) Z^{a,0}|&\lesssim E .\label{eq:zaplus}
\end{align}
In \eqref{eq:zaplus} the vanishing wall factor is essential to the argument.

For the zero-data toroidal contribution driven by \(g_*=-2in\Phi/\kappa\),
use \Mrefp{(22)--(24)}. In the \(\sqrt r\) energy on p.~10 of that paper
the right side for \(L^2\sup_\tau e^{2b\tau}|\sqrt rD_k u|^2\) is
\[
 C E^2(\nu^{-1/2}L^{-1/2}+\nu^{-2/3}L^{-5/6}+b\nu^{-1}L^{-1}).
\]
It is bounded by \(C E^2\nu^{-2/3}L^{-5/6}\) since \(\nu L^2\le2\).
This proves the first weight. For the second put \(q_N=u'-Nu/r\). The equation
has angular order \(N+1\), right side
\((\partial_r-N/r)g_*+2i\ell ru-\nu P_o'u\), and
\(q_N'(1)=-(N+1)q_N(1)\). The Robin contribution is nonnegative in the flat
energy. Also \(|q_N|^2=|u'|^2+N(N-1)|u/r|^2\), which controls the angular
term at \(N=1\) by Hardy's inequality. Testing and using
\(|P_o'|\lesssim L^2/r\) gives
\begin{equation}\label{eq:raise}
 \sup e^{2b\tau}|D_k u|^2
 \lesssim ([D_k g_*]+L[ru])[D_k u]+(\nu L^2+b)[D_k u]^2
          + L^2\sup e^{2b\tau}|u|^2 .
\end{equation}
The last term is retained to cover the axial piece of \(D_k\).
Use
\[
 [D_k g_*]\lesssim (NL)^{-1/2}E,\quad
 [D_k u]\lesssim\nu^{-1/2}(NL)^{-1}E,\quad
 L[ru]\lesssim\nu^{-1/6}L^{-1/3}\min(N^{-1},L^{-2/3})E .
\]
These follow by keeping \(\kappa\ge N\) in the source and dissipation estimates,
and using \(r^{2/3}/\kappa\lesssim\min(N^{-1},L^{-2/3})\).
Multiply \eqref{eq:raise} by \(NL^{4/3}\) and use
\(L\sup e^{b\tau}|\kappa u|\lesssim E\) to obtain the second weight of
\eqref{eq:zbplus}. Using \(L^2\) instead gives
\(L\sup e^{b\tau}|D_k u|\lesssim\nu^{-1/3}E\) for \(L\le\nu^{-1/3}\).

For the lift at \(N\ge1\), the phase derivative is bounded by
\(C\nu^{-1/3}(Lr)^{1/3}e^{-b\tau}\). For the initial amplitude \(u_0\)
use \(|\kappa D_k u_0|+L|\kappa u_0|\lesssim E\) and
\(L|\sqrt r D_k u_0|\lesssim E\). The latter follows by differentiating
\(u_0=(\ell r (h_0)_\theta-n(h_0)_3)/\kappa\) and using the mixed derivatives
in physical \(H^2\). The extra factor \(L^{5/12}\) on the initial derivative
is paid by \(L^{5/12}\lesssim\nu^{-1/3}\). On the phase derivative use
\(L^{3/4}r^{5/6}\lesssim\kappa\) and
\(N^{1/2}r^{1/3}\lesssim\kappa\).
For \(n=0\) use \(\sup|K^2g_0/r|\lesssim E\) on the phase derivative.
All the energy tests pass from smooth sources by the zero-trace approximation
in \Mrefp{p.~10}.

Here are the details of the physical derivative bound \eqref{eq:zaplus}.
For the homogeneous ordinary toroidal part the source satisfies
\([\sqrt r g_*]\lesssim\sqrt\nu E\). For the viscous coupling use
\(NL/\kappa^3\lesssim k_r\) and \(\sqrt\nu[k_rT_p\Phi]\lesssim E\).
For the lift residual use the two terms of \Crefp{Lemma 19.2, Step 2}
with the data identity of Lemma 17.6. They are controlled by
\(|\sqrt r\mathcal H_o u_0|\lesssim(1+L)E\) and the preceding mixed
derivative bound, using the uniform time bounds
\(\|e^{b\tau}G_0\|_{L^2_\tau}\lesssim(\sqrt\nu L)^{-1}\) and
\(\|e^{b\tau}\partial_rG_0\|_{L^2_\tau}\lesssim\nu^{-1/2}\)
from \Crefp{Lemma 19.2, Step 2}. For the ordinary swirl the residual is
\(-4\nu\beta_1G_0r(g_0'-g_0/r)\) by \Crefp{Lemma 18.4}.
Step 3 there controls its \(K\)-weighted norm in \(d\tau\,dr\) with
weight \(e^{b\tau}\) by \(C\sqrt\nu E\), which also bounds the required
physical norm.

For clarity, the physical scalar estimate used at this point is the
unweighted version in measure \(r\,dr\) of the first steps of
\Crefp{Lemma 19.1}. It suffices to know
\begin{equation}\label{eq:scalphys}
 [\sqrt r\mathcal H_o u]\lesssim\nu^{-1/2}E,\qquad
 [\sqrt r u]\lesssim L^{-1/2}E,\qquad
 [r^{7/6}u]\lesssim\nu^{1/6}L^{-2/3}E .
\end{equation}
A direct argument for this version is given in Appendix~\ref{app:scalar}.
The real part with weight \(r^{5/3}dr\) loses \(2/9\) in the inverse-square
potential. Consequently
\([r^{5/6}D_k u]^2\lesssim[r^{7/6}u][\sqrt r\mathcal H_o u]\).
Testing the conjugated equation with \(\mathcal H_o u\) in physical measure
costs at most
\[
 C\big(([\sqrt r g_*]+b[\sqrt r u])[\sqrt r\mathcal H_o u]
          +L[r^{7/6}u][r^{5/6}D_k u]\big)\lesssim E^2 .
\]
This yields the physical gradient supremum, including ordinary swirl with
order one and \(P_o=0\).

For the poloidal field use the identity for \(\partial_r V_3^p\) above and
\[
 \partial_rV_\theta^p
 =-n\kappa^{-2}\{T_p\Phi+(n^2-1)\Phi/r^2+i\partial_r V_r+L^2\Phi\}.
\]
The singular term vanishes for \(N=1\). For \(N\ge2\) use
\(r^{-1}\Omega^2 V_h\) on Cartesian orders \(n\pm1\).
Use \(\rho_0\ge1-r\) and solenoidality for the other terms.
For the axisymmetric meridional part the outer region uses the wall estimate
of \Crefp{Lemma 18.2}. In the inner region choose a cutoff \(\chi\) equal to
one on \(r\le1/2\) and vanishing for \(r\ge3/4\).
Then \(\chi\mathcal B_0\psi\) solves a scalar Dirichlet problem with
a viscous commutator of physical \(L^2_bL^2\) norm \(C\sqrt\nu E\)
by the interior dissipation in that lemma. Its initial physical norm is
\(O(E)\) by \(\ell V_3'=-\mathcal B_0\psi-L^2\psi\).
For a homogeneous Dirichlet solution use contraction up to time
\((\nu L)^{-1/2}\), then apply the estimate of Appendix~\ref{app:scalar}
to the solution multiplied by \(\min(1,\sqrt{\nu L}\,\tau)\).
The new source costs \(O((\nu L)^{1/4}E)\) in physical space-time norm.
This bounds the time integral of its squared norm by \(C(\nu L)^{-1/2}E^2\).
The conjugated scalar energy now gives the required supremum.
Together with the heat bound on \(G_0\partial_r g_0\) this proves
\eqref{eq:zaplus}.
\section{Time localization and the weak radial product}\label{sec:late}

The early and late parts of a homogeneous wave have different uses.
We estimate its tail after one specified time. This avoids any inversion
at a spectral endpoint. All the localization estimates below refer to the
linear homogeneous solution, with arbitrary physical \(H^2\) data.

\subsection{Frequency estimates on a rectangle of modes}

\begin{lemma}[Differentiated observations]\label{lem:obs}
Let \(1\le N\le N_*=\nu^{-1/8}\), \(L\le L_*=\nu^{-2/15}\), with \(L\)
in the nonzero axial lattice. Take a homogeneous flat solution with physical
modal datum of norm one. A hat denotes the Fourier transform with phase
\(e^{-i\omega\tau}\) of the zero extension of the field multiplied by \(e^{b\tau}\).
Set
\begin{align*}
 J_*(f)&=|\sqrt\kappa D_k f|,\quad
 \|f\|_{\mathfrak m}=|\kappa^{3/2}f/r|,\quad p_0(z)=z(1-z),\\
 F_*(\xi)&=LJ_*(\widehat\Phi(-\ell\xi)),\qquad
 a_\nu=(\nu/L)^{1/4}\sqrt P .
\end{align*}
In addition to \(\|F_*\|_{L^2(\R)}\lesssim1\) from \Crefp{Lemma 19.4},
for any fixed \(C_0\ge 3\) we have
\begin{align}
 \sqrt L\|p_0(-\omega/\ell)\partial_\omega\widehat\Phi\|_
 {L^2(|\omega|\le C_0L\,;\,\mathfrak m)}
 &\lesssim P/L,\label{eq:Sm}\\
 \|p_0 F_*'\|_{L^2(|\xi|\le C_0)} &\lesssim P .\label{eq:Sd}
\end{align}
The constants may depend on \(C_0\). The scalar derivative can be read
locally off the two endpoints. See Appendix~\ref{app:commute} for the proof.
\end{lemma}

\begin{lemma}[Endpoint bands]\label{lem:endpoint}
On the same rectangle, independently of \eqref{eq:Sd},
\begin{align}
 \|F_*\|_{L^2(|\xi-1|\le q^2)}&\lesssim\sqrt q
        &&(a_\nu\le q\le1),\label{eq:Sa}\\
 \|F_*\|_{L^2(|\xi|\le q)}&\lesssim\sqrt{Pq}
        &&(\nu^{1/3}\le q\le1).\label{eq:Sw}
\end{align}
Constant multiples of the widths are permitted by enlargement and the global
bound. The proof is given in Appendix~\ref{app:endpoint}.
\end{lemma}

\subsection{A time tail from two frequency cutoffs}

Set
\[
 T_*=\nu^{-1/4},\qquad R_*=\nu^{1/8},\qquad
 a_1=\nu^{1/4},\qquad L_b^*=\nu^{-2/7}.
\]
These cutoffs impose no restriction on the data.
For the homogeneous radial velocity define
\(H_*=e^{b\tau}\sqrt{Lr}\,K|v_*|\).
The basic trace bound \(\|\sup_r H_*\|_{L^2_\tau}\lesssim E\)
follows from \eqref{eq:vrbase} by wall integration.

\begin{lemma}[Late trace]\label{lem:late}
For the rectangle in Lemma~\ref{lem:obs} one has
\begin{equation}\label{eq:later}
 \left\|\mathbf1_{\tau\ge T_*}\sup_{r\ge a_1} H_*\right\|_{L^2_\tau}
 \lesssim \left(\nu^{1/24}(P/L)^{1/6}
                  +\nu^{1/16}P^{1/2}L^{-1/4}\right) E .
\end{equation}
For \(N=0\) and \(L\le\nu^{-1/8}\) one has
\begin{equation}\label{eq:Tzero}
 \left\|\mathbf1_{\tau\ge T_*}\sup_r H_*\right\|_{L^2_\tau}
 \lesssim \nu^{1/24}E .
\end{equation}
\end{lemma}
\begin{proof}
We give the argument for \eqref{eq:later} with \(E=1\).
For any field \(f\) in the potential variable of a nonzero angular mode
and \(0\le a<1\), integrating \((\kappa^2|f|^2/r)'\) from the wall gives
\begin{equation}\label{eq:lateinterp}
 \sup_{r\ge a}\frac{\kappa^2}{r}|f|^2
 \lesssim \|\mathbf1_{r\ge a} f\|_{\mathfrak m}\, J_*(f)
 \qquad (f(1)=0).
\end{equation}
Here \(\|f\|_{\mathfrak m}\le J_*(f)\). Thus a frequency portion
of the potential with multiplier of modulus at most one costs at most
its \(F_*\) mass in the \(L^2_\tau\) norm of the trace, by Plancherel.
If the norm of its frequency derivative in \(L^2_\omega(\mathfrak m)\)
restricted to \(r\ge a\), multiplied by \(\sqrt L\), is at most \(D\),
then the trace restricted to \(\tau\ge T_*,r\ge a\) costs at most
\(C(D/T_*)^{1/2}\) by Cauchy--Schwarz in time and the global \(F_*\)
bound. We apply these facts to the inverse transforms of weighted fields.
Individual frequency portions need not be causal.

Use smooth cutoffs of fixed shape around \(\xi=1,0\) of widths
\(q_A^2,q_W\), respectively, where
\[
 q_A=(P/(LT_*))^{1/3},\qquad q_W=(LT_*)^{-1/2}.
\]
They equal one on those bands and vanish beyond twice their widths.
Both tend to zero uniformly on the rectangle. In fact
\(q_A/a_\nu=\nu^{-1/6}P^{-1/6}L^{-1/12}\gtrsim1\)
and \(q_W\gtrsim\nu^{23/120}\).
Hence \eqref{eq:Sa} and \eqref{eq:Sw} bound their trace costs by
\(C\sqrt{q_A}\) and \(C\sqrt{Pq_W}\).

Choose a smooth cutoff on \(|\omega|\le C_0 L\) equal to one up to
\(C_0 L/2\), with \(C_0\) sufficiently large depending on the period.
On this band after removing both endpoint cutoffs,
\(|p_0(\xi)|^{-1}\lesssim q_A^{-2}+q_W^{-1}\).
Equation \eqref{eq:Sm} and the differentiated cutoffs give
\[
 D\lesssim (P/L)(q_A^{-2}+q_W^{-1}).
\]
The two resulting trace bounds are
\(C(P/(LT_*q_A^2))^{1/2}=C\sqrt{q_A}\) and
\(C(P/(LT_*q_W))^{1/2}=C\sqrt{Pq_W}\).

For the complement of the large cutoff use the projected physical
Stokes equation. The Stokes part is self-adjoint and the remaining
zeroth order operator has norm at most \(L+2\) on physical \(L^2\).
Taking imaginary parts first for the velocity and then for its
frequency derivative gives
\[
 \|\widehat V\|_{L^2(D)}\lesssim |\omega|^{-1}\|g\|_{L^2(D)},\qquad
 \|\partial_\omega\widehat V\|_{L^2(D)}
       \lesssim|\omega|^{-2}\|g\|_{L^2(D)} .
\]
Here \(g\) denotes the initial mode. Since \(\|g\|_{L^2(D)}\lesssim P^{-2}\)
by the axial derivatives and the Cartesian orders \(n,n\pm1\), and
\(\|\mathbf1_{r\ge a_1}\widehat\Phi\|_{\mathfrak m}
 \le C P^{3/2}a_1^{-1/2}\|\widehat V\|_{L^2(D)}\),
one obtains \(D\lesssim a_1^{-1/2}P^{-1/2}L^{-1}\) including the cutoff
derivative. This portion costs at most \(C\nu^{1/16}\).
Adding the bounds proves \eqref{eq:later}. The axisymmetric comparison
proving \eqref{eq:Tzero} is in Appendix~\ref{app:zero}.
\end{proof}

\subsection{Localized derivative estimates}

For \(Z^b\) from the homogeneous field define
\[
 Z_1=r^{-1/2}L^{1/16}Y_n(Z^b),\qquad
 Z_2=M_n^{1/12}L^{25/48}|Z^b(r)|.
\]

\begin{lemma}[Early time and small radii]\label{lem:localZ}
For \(L\le L_b^*\) and \(R_*\le a_0\le1\),
\begin{align}
 \sup_{\tau\le T_*}e^{b\tau}|(Z_1,Z_2)|
 &\lesssim\nu^{-7/24}E,\label{eq:early}\\
 \sup_\tau e^{b\tau}|(Z_1,Z_2)|_{r\le\min(2a_0,1)}
 &\lesssim\nu^{-1/3}a_0^{1/3}E .\label{eq:smalla}
\end{align}
\end{lemma}
\begin{proof}
First take the toroidal equation with zero initial value and forcing
\(-2in\Phi/\kappa\). The finite-time raised equation leading to
\eqref{eq:raise}, using \(L\sup|\kappa u|\lesssim E\) and
\(\nu L^2T_*\le\nu^{5/28}\), gives
\[
 \sup_{\tau\le T_*}|(u',Nu/r)|
 \lesssim E\big(\sqrt{T_*}(NL)^{-1/2}
            +T_*\min(N^{-1},L^{-1})\big).
\]
Indeed integrate the differential inequality for \(|q_N|\) using
Cauchy--Schwarz on \([D_k g_*]\), use \(Lr\le\kappa\) or \(N\le\kappa\)
on the shear term and use Gronwall for \(\nu L^2\).
Here one uses \(|P_o'|\lesssim L^2/r\) and Hardy on \(u/r\) to close the
inequality for \(q_N\) alone. For this short-time estimate the angular
and radial parts suffice, because direct differentiation gives
\[
 |\partial_rV^o|\lesssim |u'(r)|+N|u(r)|/r,\qquad
 Y_n(\partial_rV^o)\lesssim Lr(|u'(r)|+N|u(r)|/r).
\]
Introducing an extra \(L|u|\) here would lose a power in the first product.
On multiplying by
\(L^{1+1/16}\) and \(N^{1/12}L^{25/48}\), the largest time costs are
\(T_* L^{1/16}\) and \(\sqrt{T_*}L^{9/16}\), both \(O(\nu^{-7/24})\).

For \(Z_1\), interpolate a fraction \(3/20\) of the first estimate of
\eqref{eq:zbplus} with \(Y_n(Z^b)\lesssim Lr|D_k u|\) and the bound
on \(L|D_k u|\) after \eqref{eq:raise}. This retains
\(a_0^{17/40}\) on the stated interval. For \(Z_2\) take \(a_0<1/4\)
and a cutoff equal to one up to \(2a_0\), supported on \(r\le4a_0\)
with derivatives bounded by \(C_j a_0^{-j}\). In the raised energy use its
square as multiplier. In addition to the terms in \eqref{eq:raise} the
cost is
\[
 C\nu a_0^{-2}[D_k u]^2+C a_0^{-2}\sup e^{2b\tau}|u|^2.
\]
The first term follows by absorbing the cutoff-gradient term against the
dissipation and the second by applying the raising identity to the cut off
\(u\). The shear term is now at most
\(C a_0^{2/3}\nu^{-2/3}N^{-2}L^{-4/3}E^2\), by using the localized
\(r^{2/3}/\kappa\) in \([ru]\). After multiplication by
\(N^{1/12}L^{25/48}\) the other square-root costs are bounded by
\(C(\nu^{-1/4}+a_0^{-1}+\nu^{-25/168})E\).
All are bounded by \(C\nu^{-1/3}a_0^{1/3}E\). For larger \(a_0\) use
\eqref{eq:zbplus}. For a lift replace the phase derivative by
\(CLrT_*\) at early times, and by \(C\nu^{-1/3}(Lr)^{1/3}\) at small
radii. The bounds on \(u_0,D_k u_0\) used after \eqref{eq:raise} and
\(\sup|K^2g_0/r|\lesssim E\) give the same inequalities. For example,
the unweighted initial derivative costs at most \(CL^{25/48}E\) in
\(Z_2\), and its contribution to \(Z_1\) is bounded by
\(CL^{1+1/16}|\sqrt r D_k u_0|\lesssim L^{1/16}E\).
On the phase term of \(Z_1\) use
\(L^{19/48}r^{5/6}/(1+Lr)\lesssim r^{7/16}\).
For \(Z_2\) the initial bound on \(L\kappa u_0\) leaves
\(L^{-7/48}N^{1/12} r^{1/3}/\kappa\lesssim r^{1/3}\).
At \(N=0\) the corresponding factor after extracting \(K^2g_0/r\)
is \(L^{41/48}r^{4/3}/K^2\lesssim r^{23/48}\).
At early times the same calculation with \(LrT_*\) gives bounds
\(CT_*L^{1/16}E\) and \(CT_*E\), respectively.
\end{proof}

\begin{proposition}[Weak radial estimate]\label{prop:weakradial}
With the preceding estimates and the linear inputs of Section~\ref{sec:modal},
\[
 \|V_r\partial_r V\|_{L^2_{3b/2}\mathcal Y,-}
 \lesssim \nu^{-7/24}\Db^2 .
\]
Here the expression uses the seminorm \(\mathcal Y\) before removal of the
axial mean. The same right side bounds the horizontal \(w,-\) and scalar
\(\rho,-\) norms of the corresponding averaged products in \(L^2_b\).
\end{proposition}
\begin{proof}
For \(V_r Z^a\) with the axial derivative missing \(V_r\), use two
\(L^4_z\) factors, the instantaneous trace in \eqref{eq:tracef} and
\eqref{eq:extraa}. This costs \(\nu^{-1/4}\DD^2\). For
\(rf Z^{a,0}\) let \(c=5/12\). Interpolating \eqref{eq:tracef}
with the two wall bounds following it gives
\[
 \left\|\sup_r r^{(1+c)/2}(1-r)^{-c}
       \|f\|_{H^{1/12,0}}\right\|_{L^{2/c}_b}\lesssim\DD .
\]
Use a fraction \(2c\) of the wall estimate for each trace and then interpolate
in time. Meanwhile \eqref{eq:zaplus} and \eqref{eq:za} give
\[
 \|r^{c/2}(1-r)^c Z^{a,0}\|_{L_b^{2/(1-c)}L^2(dr)L^\infty_z L^2_\theta}
 \lesssim \nu^{-(1-c)/2}\delta_n .
\]
The axial regularity is \(1-c>1/2\). The radial powers add to
\((1+2c)/2\le1\) and \(H_\theta^{1/12}L_\theta^2\) as a product maps into
\(H_\theta^{-\delta}\) by duality and the two finite Sobolev embeddings.
This proves the power \(7/24\).

For \(Z^a\) at high axial frequency the strong proof already costs
\(\nu^{-1/4}\DD^2\). For \(Z^a\) from \(V^1\), lower its angular orders
by \(\delta\) in the three-region proof of Proposition~\ref{prop:strongQ}.
Inside, \(H^{1-\delta}\) still embeds into \(L^\infty\). In the middle
\(rf\) belongs in angle to \(H^{1/2}\cap L^\infty\) with values in \(L^2_z\).
This acts on \(H^{-\delta}\) in the indicated product. For example, by
duality estimate multiplication on \(H^\delta\) using dyadic angular
blocks. A low multiplier uses \(L^\infty\), a high block \(f_j\) times
a lower function \(w\) uses
\(\|f_j\|_2\,2^{(1/2-\delta)j}\|w\|_{H^\delta}\).
Comparable blocks are summable by Cauchy--Schwarz with their
\(H^{1/2},H^\delta\) norms, using \(\delta>0\) to sum lower outputs.
The same proof uses Hölder in \(z\) with the other factor in \(H^1_z\).
Outside, \(H^{1/2}H^{1/3-\delta}\subset H^{-\delta}\) as a product.
The cost is \(C\nu^{-1/3}\DD D_-\).

For a product with \(Z^b\) and one forced low factor, use \eqref{eq:tracef}
and \eqref{eq:zbplus} at cost \(C\nu^{-1/3}\DD D_-\).
When the axial derivative hits \(V_r\) the angular exponents are
\(1/2-\delta\) and \(1/2\), in either order, which suffice even for
\(L^2_\theta\). Otherwise use \(H^{1-\delta}_\theta\) and \(H^1_\theta\)
with the strong axial pair \(1/3,1/6\).
These costs are admissible since \(D_-\le\nu^p\Db\).

It remains to pair homogeneous \(Z^b\) with a homogeneous or actual high
radial velocity. Use \(\sqrt r V_r\) in \(H^{s_\theta,7/16}\) against
\(Z_1\) if the axial derivative misses \(V_r\), and \(rf\) in \(H^{0,0}\)
against \(Z_2\) otherwise. The axial pair \(7/16,1/16\) gives finite
conjugate factors into \(L^2_z\), and \(25/48>1/2\). For \(L>L_b^*\)
on \(Z^b\), \eqref{eq:zbplus} saves at least
\(\nu^{(2/7)(2/3-25/48)}=\nu^{1/24}\). On the remaining \(Z^b\) modes
use \eqref{eq:early} up to \(T_*\).

For later times the ratios converting \(H_*\) into the two required
traces, and into the trace used for a tensor below, are
\begin{equation}\label{eq:ratios}
 \frac{M_n^{s_\theta}}{K L^{1/16}},\qquad
 \frac{\sqrt{Lr}}{K},\qquad
 \frac{M_n^{s_\theta}}{K\sqrt L}.
\end{equation}
On the rectangle of Lemma~\ref{lem:obs}, use \eqref{eq:later} and
the unweighted trace. For the wall contribution take the minimum with
one, bounded by its two-thirds power. Thus, on \(r\ge a_1\), the late
trace costs at most
\[
 C\nu^p\big((P/L)^{1/6}+P^{1/3}L^{-1/6}\big)E .
\]
The first frequency factor is at most \(CM_n^{1/6}\).
The second is at most \(C(M_n^{1/3}+L^{1/6})\).
Each of the first two ratios is bounded by \(C(M_n+Lr)^{-\delta}\).
On \(r\sim a_0\) their products with the parenthesis therefore cost at
most \(C a_0^{-1/6}\), since \(\delta=11/24\). The third ratio costs
\(CM_n^{-\delta}L^{-1/2}\) and absorbs the parenthesis uniformly.
For \(N=0,\ L\le\nu^{-1/8}\), \eqref{eq:Tzero} suffices directly.

For \(N>N_*\) the first two ratios save at least \(\nu^{\delta/8}\).
For \(L>\nu^{-1/8}\) the two ratios are bounded by \(C(R_*/a_0)^\delta\)
on \(r\sim a_0\ge R_*\), including actual high modes by \eqref{eq:vrbase}.
These two alternatives cover everything outside the preceding cases.
In both, the tensor ratio saves at least \(\nu^{\delta/8}\) everywhere.
All these estimates hold before square summation.
On \(r\le R_*\) use \eqref{eq:smalla} once with the unweighted trace.
On the remaining shells use
\[
 \nu^{-1/3}\sum_{a_0=2^jR_*\le1}
 a_0^{1/3}\big(\nu^p a_0^{-1/6}+(R_*/a_0)^\delta\big)
 \lesssim \nu^{-1/3}(\nu^p+R_*^{1/3})\lesssim\nu^{-7/24}.
\]
Finally the zero axial output uses the same \(V_r Z_h\) product and the
\(V_r(r Z_3)\) product with axial Poincar\'e on \(Z_3\).
This proves both assertions.
\end{proof}
\section{Spectral concentration and radial intervals}\label{sec:bands}

The same two endpoint bounds also control the spectral mass seen by
a prescribed radial interval. The rectangle and its complement are
estimated separately before summing over the physical initial data.

\begin{lemma}[Interior bands]\label{lem:interior}
Let \(\mathcal E=\{|\xi-W(a_0)|\le C_0 M_0\}\) with \(0<M_0\le1\).
Lemmas~\ref{lem:obs} and~\ref{lem:endpoint} imply
\begin{equation}\label{eq:band}
 \|F_*\|_{L^2(\mathcal E)}\lesssim
 \begin{cases}
 (P^2M_0)^{1/3}, & a_0\ge1/2,\ M_0\ge\nu^{1/3},\\
 (PM_0)^{1/5}+\sqrt{a_\nu}, & a_0\le1/2 .
 \end{cases}
\end{equation}
\end{lemma}
\begin{proof}
On the outer half put \(x=W(a_0)\). For \(x\lesssim M_0\) use
\eqref{eq:Sw}. Otherwise take an interval of length comparable to \(x\)
about \(x\), separated from both endpoints by at least \(c x\).
The one-dimensional trace estimate gives
\[
 \sup_{\mathcal E} F_*^2\lesssim
 x^{-1}\|F_*\|_{L^2(|\xi|\lesssim x)}^2+
 P x^{-1}\|F_*\|_{L^2(|\xi|\lesssim x)}
 \lesssim P^{3/2}x^{-1/2}.
\]
The minimum of \(\sqrt{Px}\) and \(M_0^{1/2}P^{3/4}x^{-1/4}\)
is bounded by the first line of \eqref{eq:band}.
For \(a_0\le1/2,\ M_0\ll a_0^2,\ a_0\ge a_\nu\), an interval of length
comparable to \(a_0^2\) gives
\[
 \|F_*\|_{L^2(\mathcal E)}
 \lesssim\min\{\sqrt{a_0},\sqrt{M_0P}\,a_0^{-3/4}\}
 \lesssim(M_0P)^{1/5}.
\]
In the other cases use \eqref{eq:Sa} with
\(q\asymp\max(\sqrt{M_0},a_\nu)\), or the global bound when this is
bounded below. This proves the claim.
\end{proof}

\subsection{Stationary bounds at one temporal frequency}

Only the component driven by \(g_*=-2in\widehat\Phi/\kappa\) needs a spectral
argument. In this subsection write \(u\) for its transformed scalar,
\(J_*=J_*(\widehat\Phi)\) and \(y_*=\omega+\ell W\). We have
\begin{align}
 (\nu\mathcal H_o-b+i y_*)u&=g_* ,\qquad
       \sup_r\kappa |g_*|/\sqrt r\lesssim J_* ,\label{eq:stat1}\\
 \nu^{1/6}L^{1/3}|r^{1/3}\kappa u|+(\nu L)^{1/4}|\kappa u|
       +\sqrt\nu|\kappa D_k u|&\lesssim L^{-1/2}J_* ,\label{eq:stat2}\\
 \nu|\mathcal H_o u|&\lesssim\nu^{1/6} L^{-1/2}N^{-2/3}J_* .
 \label{eq:stat3}
\end{align}
For the trace integrate \((|\widehat\Phi|^2)'\) from zero, using
\(\kappa\ge N\), \(k_r\ge N/r\). The second line uses the stationary
bounds in \Crefp{Lemmas 14.14 and 19.3}, with the spatial weight retained
in \Mrefp{proof of (22)}. In detail,
\(|\kappa^{3/2}D_k g_*|\lesssim NJ_*\), and on the critical radial scale
\(R\) of that proof the inequality
\((R+r)R^{-2/3}\gtrsim r^{1/3}\) gives the first term before Plancherel.
For \eqref{eq:stat3} retain the dissipation in the stationary raised test of
\eqref{eq:raise}. Since
\(\mathcal H_o u=-q_N'-(N+1)q_N/r+(L^2+P_o)u\),
\[
 \nu^2|\mathcal H_o u|^2
 \lesssim\nu\left((|D_k g_*|+L|ru|)|D_k u|
                       +(\nu L^2+b)|D_k u|^2\right).
\]
Insert \(|D_k u|\lesssim(\nu L)^{-1/2}N^{-1}J_*\),
\(|D_k g_*|\lesssim N^{-1/2}J_*\), and
\(|ru|\lesssim\nu^{-1/6}L^{-3/2}N^{-1/3}J_*\).
The last follows from \(r^{2/3}/\kappa\lesssim L^{-2/3}N^{-1/3}\).
Relative to \(\nu^{1/3}L^{-1}N^{-4/3}J_*^2\) the source, shear, potential
and shift costs are bounded respectively by constant multiples of
\(\nu^{1/6}L^{1/2}N^{-1/6}, 1, \nu^{2/3}L^2N^{-2/3},\nu^{1/6}N^{-2/3}\).
All are bounded on the rectangle.

\subsection{The length used by the mean}

Let \(S^c\) denote the homogeneous \(S_\theta\) in \(N\le N_*,L\le L_*\),
including \(N=0\). Write \(\lambda_m\asymp\nu^{1/4}\). On intervals \(I\)
of length comparable to \(\lambda_m\) and distance at least \(8\lambda_m\)
from zero, the required estimate is
\begin{equation}\label{eq:meanlocal}
 \sup_I [\mathbf1_I r^{-1/3}\Lambda_z^{-b_0}S^c]_j
 \lesssim\nu^{-1/6+g}\delta_n,\qquad
 (j,b_0,g)\in\{(1,0,p),(2-\delta,0,p),(s_\theta,1/3,2p)\}.
\end{equation}
We prove it using Lemma~\ref{lem:interior}. The initial lift at \(N\ge1\)
uses \(\sup_r|\kappa u_0(r)|\lesssim L^{-1/2}E\), from integrating the
square using \(|\kappa D_k u_0|+L|\kappa u_0|\lesssim E\).
The bound relative to \(\nu^{-1/6}E\) is at most
\(C\lambda_m^{1/2}L^{1/6}\). Indeed the pointwise multiplier after
the phase estimate is at most
\(CN^j L^{1/6-b_0} r^{1/3}/\kappa^2\). Its exponent is at least \(1/8-(2/15)/6>2p\).
At \(N=0\) use \(|g_0(r)|\lesssim r^{3/4}E\) and the fixed-radius time
bound on \(G_0\). This gives at least the same saving.

For the remaining part take \(r\asymp a_0\) on \(I\), put
\(\kappa_0=(N^2+L^2a_0^2)^{1/2}\) and use a near band of width
\(M_0\asymp a_0\lambda_m\) about \(W(a_0)\). The proof of
Lemma~\ref{lem:interior}, retaining the minimum on the inner half, gives
\[
 B_0=\min\left(1,\begin{cases}
 (\lambda_m P)^{1/3},&a_0\le1/2,\\
 (\lambda_m P^2)^{1/3},&a_0\ge1/2
 \end{cases}\right)
\]
as an upper bound up to a constant for the band norm of \(F_*\).
Indeed on the inner half use
\(\min(\sqrt{a_0},\sqrt{\lambda_m P}\,a_0^{-1/4})+\sqrt{a_\nu}\), with
\(\sqrt{a_\nu}\lesssim(\lambda_mP)^{1/3}\).
On enlarging the band by \(2^j\) the cost increases by at most \(C2^{j/2}\).
When \(2^j a_0\lambda_m\gtrsim a_0^2\), this follows from
\((2^ja_0\lambda_m)^{1/4}\lesssim 2^{j/2}\sqrt{\lambda_m}\)
and \eqref{eq:Sa}.

The multiplier on \(u\) is bounded by
\(C N^j L^{1-b_0}a_0^{2/3}/\kappa_0\), where \(j\) again denotes the
angular exponent. The near contribution by \eqref{eq:stat2} is bounded by
\[
 C\nu^{-1/6}L^{-1/3-b_0}N^{j-2}a_0^{1/3}
 (N/\kappa_0)^2 B_0 .
\]
On the inner half \(L^{-1/3}P^{1/3}N^{j-2}\lesssim1\).
On the outer half use \(\kappa_0\asymp P\). If \(P\asymp L\),
\((N/P)^2\) pays for the extra \(L\) powers together with \(N^{j-2}\).
For \(P\asymp N\) the largest loss in the second triple is
\(N^{2/3-\delta}\), leaving \(1/12-5/192>p\).
The first and third triples have no loss.

Off the near band divide \(g_*-\nu\mathcal H_o u+bu\) by \(iy_*\).
Use \eqref{eq:stat1}--\eqref{eq:stat3}, \(d\omega=L\,d\xi\) in absolute
value and the summable series \(\sum_{m\ge0}2^{-m/2}\).
The resulting bound, dropping harmless extra negative powers of \(L\), is
\begin{equation}\label{eq:meanfar}
 C B_0\left(
 \frac{\nu^{-1/8}a_0^{1/6} N^j}{L^{b_0}\kappa_0^2}
 +\frac{\nu^{-1/12}a_0^{-1/3} N^{j-2/3}}{L^{1/2+b_0}\kappa_0}
 +\frac{a_0^{-1/3} N^j}{L^{3/4+b_0}\kappa_0^2}\right).
\end{equation}
In the first term use \(B_0\le1\) for \(g=p\), and the band estimate
for \(g=2p\). In the second term use \(B_0\le1\) outside and
\(a_0^{-1/3}\lesssim\nu^{-1/12}\) with the inner band estimate inside.
For the second triple the largest residual power of \(N\) inside is
\(N^{2/3-\delta}\). The last term uses \(a_0^{-1/3}\lesssim\nu^{-1/12}\)
and \(B_0\le1\). Plancherel and square summation prove \eqref{eq:meanlocal}.

\subsection{The shorter length used by the fluctuation}

Take \(\lambda=\nu^{1/3}\), \(\sigma=49/96\). On any interval \(I\)
of length comparable to \(\lambda\) consider
\[
 B_1(r)=L^\sigma N^{1+s_\theta}/\kappa,\qquad
 B_2(r)=L^{1+\sigma}r^{2/3}N/\kappa .
\]
For the zero-trace source in the rectangle we claim
\begin{equation}\label{eq:shortlocal}
 \int_\R \|B_i u(\omega)\|_{L^2(I)}\dd\omega\lesssim\nu^p,\qquad i=1,2 .
\end{equation}
Bounded factors depending on the lattice are absorbed in constants.
For the power calculation only, write \(N\asymp\nu^{-n_*}\),
\(L\asymp\nu^{-l_*}\), \(a_0\asymp\nu^{j_*}\) with \(a_0\asymp r\) on
the interval, and \(a_0=\lambda\) at the axis. Use exponent zero for
bounded frequencies and for the radius on the outer half. In the next
formulas abbreviate \((n_*,l_*,j_*)\) by \((n,l,j)\), so that
\[
 0\le n\le1/8,\quad 0\le l\le2/15,\quad 0\le j\le1/3,\quad
 m=\max(n,l),\qquad k=\max(n,l-j).
\]
The bounds \(B_i\lesssim\nu^{-z_i}\) use
\(z_1=\sigma l+(2-\delta)n-k\), \(z_2=(1+\sigma)l-2j/3+n-k\).
With \(z=z_i\) put
\begin{equation}\label{eq:exponents}
\begin{aligned}
 A_1&=-z+k-1/6+5l/6-j/3,\quad A_2=-z+k-1/4+3l/4,\\
 A_*&=\max(A_1,A_2),\\
 D_*&=-z+\min(1/6+j/2+k+l,\ 1/6+3l/2+2n/3,\ 1/4+7l/4+k),\\
 w_*&=\min(D_*-A_*,1/3+j),\qquad
 q_*=\begin{cases}(w_*-m)/5&\text{inside},\\(w_*-2m)/3&\text{outside}.\end{cases}
\end{aligned}
\end{equation}
Here inside and outside refer to the two half-disks. Use the band
\(M_0=\nu^{w_*}\) with a sufficiently large fixed prefactor.
It covers \(W(I)\), since \(w_*\le1/3+j\). We have
\(0<w_*\le5/12+3l/4\). Indeed \(D_*+z\ge1/6\), \(A_*+z<1/6\)
and the upper bound follows by the second options in \(D_*,A_*\).
On the inner half \(q_*\le1/8+l/8-m/4\), so the term \(\sqrt{a_\nu}\)
in \eqref{eq:band} is covered. On the outer half \(w_*\le1/3\).
The mass bound is \(C\nu^{q_*}\) and grows at most by \(C2^{m'/3}\)
on enlarging the band by \(2^{m'}\).

For the near term, \eqref{eq:stat2} and Cauchy--Schwarz cost
\(C\nu^{A_*+w_*/2+q_*}\). At the innermost interval \(A_2\ge A_1\),
so no negative radial power is needed there. On the far bands use
\(\||y_*|^{-1}\|_{L^2_\omega}\lesssim(2^{m'}LM_0)^{-1/2}\).
Equations \eqref{eq:stat1}--\eqref{eq:stat3} bound the sum by
\[
 C\nu^{-z+q_*}
 \left(\frac{\sqrt{a_0\lambda}}{\kappa_0}
 +\frac{\nu^{1/6}}{L^{1/2}N^{2/3}}
 +\frac{\nu^{1/4}}{L^{3/4}\kappa_0}\right)
 L^{-1}M_0^{-1/2}\sum_{m'\ge0}2^{-m'/6}
 \lesssim \nu^{D_*-w_*/2+q_*}.
\]
It remains to verify \(A_*+w_*/2+q_*\ge p\).

\begin{lemma}[Continuous power calculation]\label{lem:vertex}
The preceding inequality holds on the full exponent boxes.
\end{lemma}
\begin{proof}
Take \((h,c)=(7/10,1/5)\) inside and \((5/6,2/3)\) outside.
Use \(A_0=A_2\) for the inner \(B_1\) case and \(A_0=A_1\) otherwise.
A lower bound for the expression is
\[
 \min\{(1-h)A_0+hD_*,\ A_1+h(1/3+j)\}-cm .
\]
Divide the box by the planes \(n=l\), \(n=l-j\).
On each resulting polytope the lower bound is a minimum of affine functions
and hence concave. Its minimum occurs at a vertex. After scaling by \(240\)
the box has side lengths \(30,32,80\) (the last is zero outside).
Every vertex solves a triple of independent equalities with normals among
the coordinate vectors, \((1,-1,0),(1,-1,1)\). Every nonzero determinant
has absolute value one. Solving the triples, rejecting points outside the
box, and evaluating the lower bound gives
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Region & distinct vertices & \(B_1\) minimum & \(B_2\) minimum\\
\midrule
Inner & 12 & \(1/24\) & \(1/15\)\\
Outer & 5 & \(29/576\) & \(157/2304\)\\
\bottomrule
\end{tabular}
\end{center}
For a direct enumeration the inner triples are obtained from
\[
 (n,l)\in\{(0,0),(0,32),(30,0),(30,32),(30,30)\}
\]
in scaled coordinates at each of \(j=0,80\), together with
\((0,32,32),(30,32,2)\). The outer triples have \(j=0\).
The accompanying exact arithmetic file lists each evaluation.
This proves \eqref{eq:shortlocal} with no logarithmic loss.
\end{proof}
\section{Tangential products and the two quadratic forces}\label{sec:tangential}

We keep the exponent \(\sigma=49/96\) and the length \(\lambda=\nu^{1/3}\).
In the notation of this section \(V^0\) is the low axial part of the homogeneous
flat solution with its actual initial amplitude. Neither this projection nor
the smaller rectangle in Section~\ref{sec:bands} is imposed on \(h_0\).

\begin{lemma}[Mass in a short radial interval]\label{lem:mass}
With \(L\le L_*\) imposed on the underlying field, consider the four factors
\begin{equation}\label{eq:left}
 \|V_h^0\|_{H^{s_\theta,\sigma}},\quad
 \|V_3^0\|_{H^{s_\theta,\sigma}},\quad
 r^{-1/3}\|S_\theta^0\|_{H^{s_\theta,\sigma}},\quad
 r^{2/3}\|\partial_zV_3^0\|_{H^{0,\sigma}} .
\end{equation}
Each field can be split before taking its norm into a local part and a part
of short duration, with corresponding nonnegative functions \(P_l,P_d\), so that
\begin{align}
 \sup_{I,\tau}e^{b\tau}\|P_l(\tau)\|_{L^2(I)}
   &\lesssim \nu^p\delta_n,\quad |I|\asymp\lambda,\label{eq:locP}\\
 \sup_\tau e^{b\tau}|P_d(\tau)|+\nu^{1/12}[P_d]&\lesssim\delta_n .
 \label{eq:durP}
\end{align}
The third factor has no short-duration part.
\end{lemma}
\begin{proof}
For \(N>N_*\), the first two factors gain \(L^{\sigma-1}M_n^{-\delta}\)
from \(\mathcal X\), the fourth gains \(L^{\sigma-2/3}M_n^{-1/3}\).
For the third use \(L\sup e^{b\tau}|\kappa u|\lesssim E\), giving the
same or a better factor. The gain \(N_*^{-1/3}=\nu^p\) suffices.
On the rectangle, \(B_1+B_2\) from \eqref{eq:shortlocal} dominates all
four multipliers on the zero-trace toroidal response by its polar formula.
Fourier inversion gives \eqref{eq:locP}. Initial lifts use
\(\sup_r\kappa|u_0|\lesssim L^{-1/2}E\) and
\(r^{2/3}N/\kappa^2\lesssim L^{-2/3}N^{-1/3}\).
For \(B_1\) the cost is bounded by
\(C\sqrt\lambda L^{\sigma-1/2}N^{s_\theta-1}E\), and for \(B_2\) by
\(C\sqrt\lambda L^{\sigma-1/6}N^{-1/3}E\).
The axisymmetric lift has \(|g_0(r)|\lesssim r^{3/4}E\).
Each cost is \(O(\nu^p E)\).

Put \(U_h\) in the short-duration part by \([U_h]_1\lesssim\delta_n\)
and \(L_*^\sigma\lesssim\nu^{-1/12}\).
For \(r\ge1/2\) do the same with \(U_3\) in the second and fourth factors.
The meridional estimate is \([rL V_3]\lesssim L^{-1/2}E\).
Use \(\sqrt L[\kappa^{3/2}V^p]\lesssim E\) for the poloidal component
and \([ru]\lesssim L^{-3/2}E\) for the ordinary toroidal component.
The corresponding suprema follow by subtracting \(S\) from the
\(\mathcal X\) bound, with the explicit \(S\) bounds above.

In the inner half, for the second factor use \(N^{-\delta}\) when
\(N\ge\nu^{-1/11}\), or \(L^{\sigma-1}\) when \(L\ge\nu^{-4/47}\).
These gains are at least \(\nu^p\) in exponent. Otherwise integrate the
physical gradient estimate \eqref{eq:zaplus} from a fixed interior ring.
The pointwise cost is \(C(1+\sqrt{|\log r|})E\), hence the interval cost
\[
 C\sqrt{\lambda(1+|\log\lambda|)}\,
        \nu^{-s_\theta/11-4\sigma/47}E\lesssim\nu^p E .
\]
The strict inequality of exponents absorbs the logarithm.
For the last factor use the interior bound in \eqref{eq:extraa} on
\(rL\partial_r U_3\), since the swirl correction is horizontal.
Together with \(L|U_3|\lesssim e^{-b\tau}E\), integration of
\(r|LU_3|^2\) from an averaging point on an interior ring gives
\(\sup_{r\le1/2}e^{b\tau}\sqrt r L |U_3(r)|\lesssim E\).
Only the term \(2r\Re(\overline{LU_3}L\partial_r U_3)\) has to be
estimated when integrating inwards. Thus \(\sqrt\lambda L_*^\sigma\)
suffices. The interval estimates sum in squares. The radial restrictions
in this proof concern the left factors alone and are never differentiated.
\end{proof}

\begin{proposition}[Weak quadratic estimate]\label{prop:weakQ}
On a smooth interval with \(\NF\le k\), under the stated linear inputs
and the preceding lemmas,
\begin{equation}\label{eq:weakQ}
 \|Q\|_{L^2_{3b/2}\mathcal Y,-}
 +\big\||F_v|_{w,-}+|F_h|_{\rho,-}\big\|_{L_b^2}
 \lesssim\nu^{-7/24}\Db^2 .
\end{equation}
\end{proposition}
\begin{proof}
Proposition~\ref{prop:weakradial} treats the radial terms. Consider first
two low homogeneous factors. Table~\ref{tab:six} records the remaining
products. In the table write \(s=s_\theta\) only within Sobolev indices.
Angular products use the algebra \(H^{s_\theta}\) and its multiplier
action on \(H^{-\delta}\), which follows by interpolation and duality since
\(\delta<s_\theta\). The exponent \(\sigma>1/2\) supplies \(L^\infty_z\).
In row 3 place \(\Omega V\) in \(H^{-\delta}_\theta\).

\begin{table}[ht]
\centering\small
\caption{The two factors in the estimate of tangential transport.}\label{tab:six}
\begin{tabular}{@{}clll@{}}
\toprule
 & Product & \(P\) & \(T\)\\
\midrule
1& \(S_\theta\Omega V_h/r\) & \(r^{-1/3}\|S_\theta\|_{H^{s,\sigma}}\)
 & \(r^{-2/3}\|\Omega V_h\|_{H^{s,0}}\)\\
2& \(V_3\partial_z V_h\) & \(\|V_3\|_{H^{s,\sigma}}\)
 & \(\|\partial_z V_h\|_{H^{s,0}}\)\\
3& \((\partial_z V_\theta)\Omega V\) & \(\|V\|_{H^{s,\sigma}}\)
 & \(\|\partial_z V_\theta\|_{H^{s,0}}\)\\
4& \(S_\theta\Omega\partial_z V\)& \(r^{-1/3}\|S_\theta\|_{H^{s,\sigma}}\)
 & \(r^{1/3}\|\Omega\partial_z V\|_{H^{0,0}}\)\\
5& \(r(\partial_z V_3)\partial_z V\)& \(r^{2/3}\|\partial_z V_3\|_{H^{0,\sigma}}\)
 & \(r^{1/3}\|\partial_z V\|_{H^{s,0}}\)\\
6& \(V_3 r\partial_z^2 V\) & \(\|V_3\|_{H^{s,\sigma}}\)
 & \(r\|\partial_z^2 V\|_{H^{0,0}}\)\\
\bottomrule
\end{tabular}
\end{table}

In row 1 first take \(r\ge r_*=\nu^{4/15}\).
In each row we use
\begin{equation}\label{eq:intervaltrace}
 \sum_I\|\sup_I T\|_{L^2_b}^2
 \lesssim\lambda^{-1}[T]^2+[T][T']
 \lesssim \nu^{-2/3}\delta_n^2 .
\end{equation}
Here \(T'\) differentiates the underlying field while leaving the displayed
radial weight in place. To see the inequality, integrate the squared norm
from an averaging point on the side giving the favorable derivative of
the weight, using an adjacent interval if necessary. For an increasing
weight integrate inward, for a decreasing weight outward. At the endpoints
one can use the wall trace or, at the lower end of row 1, a preceding interval
inside \(r\ge r_*/2\). Enlargements have bounded overlap. This proves the
first inequality.

For rows 2, 3 and 6 the estimates are the volume version of \eqref{eq:R}
and \(\|B\|_{L^2_{2b}}\). In rows 4 and 5 one needs in addition
\([r^{1/3}\partial_z V_3]_1\lesssim\nu^{-1/6}\delta_n\).
For the toroidal component this follows from
\(L[r^{1/3}\kappa u]\lesssim\nu^{-1/6}L^{-1/3}E\).
For the poloidal component use \(\sqrt L r^{1/3}/\sqrt\kappa\lesssim L^{1/6}\)
and \(\sqrt L[\kappa^{3/2}V^p]\lesssim E\).
For the meridional component interpolate \([rL V_3]\lesssim L^{-1/2}E\)
with \([LV_3]\lesssim(\nu L)^{-1/4}E\).
The radial derivative bounds again follow from \(B\).

For row 1 use \eqref{eq:ss} and interpolate \([U_h]_1\lesssim\delta_n\)
with \([\Omega^2U_h/r]\lesssim\nu^{-1/4}\delta_n\), the latter by
subtraction from \(V_h\). The derivative on polar orders \(N\ge4\) uses
\(B\), since Cartesian gradient orders have absolute value at least \(N-2\).
For \(N\le3\) on \(U_h\), and on the heat-factor derivative of the swirl
lift, the radial weight costs \(C\nu^{-8/45}\) on \(C\nu^{-1/4}\).
For nonaxisymmetric \(S_\theta\) use
\(|\partial_r S_\theta|\lesssim Lr|D_k u|\) and
\([\kappa D_k u]\lesssim\nu^{-1/2}L^{-1}E\).
For the swirl phase derivative use \(|g_0(r)|\lesssim r^{3/4}E\)
and \(\|e^{b\tau}G_0'(\tau,r)\|_{L^2_\tau}\lesssim\nu^{-1/2}\).
This proves \([T']\lesssim\nu^{-1/2}\delta_n\), hence \eqref{eq:intervaltrace}.

For \(L\le L_*\) on the left, multiply \eqref{eq:locP} by the square root
of \eqref{eq:intervaltrace}. The cost is
\(C\nu^{-1/3+p}\delta_n^2\). The short-duration terms use the trace
\(C(AB)^{1/2}\) for the right factor, valid in the four nonsingular rows
in which they occur. Indeed
\[
 \|P_d(AB)^{1/2}\|_{L^2_{3b/2}L^2(dr)}^2
 \lesssim \big\||P_d|\big\|_{L^\infty_b}
 [P_d]\|A\|_{L^\infty_b}\|B\|_{L^2_b} .
\]
The square root costs \(\nu^{-(1/12+1/2)/2}=\nu^{-7/24}\).

For \(L>L_*\) on the left, rows 2, 3 and 6 gain \(L_*^{\sigma-1}\).
Rows 1, 4 and 5 have only \(L_*^{\sigma-2/3}\) there.
For these rows retain the per-axial-mode bound
\begin{equation}\label{eq:Tslice}
 [T_\ell]\lesssim(\nu^{-1/6}L^{-1/3}+L^{1/6})d_\ell ,
 \qquad d_\ell^2=\sum_n E_{n\ell}^2 .
\end{equation}
For row 1 use \eqref{eq:highS} and interpolate
\([U_{h,\ell}]_1\lesssim L^{-1/2}d_\ell\) with
\([\Omega^2 U_{h,\ell}/r]\lesssim(\nu L)^{-1/4}d_\ell\).
The first follows by retaining \(\sqrt L\) on the poloidal and meridional
terms and \(L[ru]\lesssim L^{-1/2}E\) on the ordinary toroidal terms.
The second uses the homogeneous supremum with decay \(c\sqrt{\nu L}\)
in \Crefp{Sections 18--19} and the corresponding lift and zero-trace
suprema. In rows 4 and 5 the estimates just proved for
\(r^{1/3}\partial_z V\) retain \eqref{eq:Tslice}. For the axisymmetric
lift use \(\sup |g_0(r)|\lesssim L^{-1}E\) from disk interpolation of the
heat evolution and \Mrefp{(21)}.

As \(L_*\le\nu^{-1/4}\) and \(L\le\sqrt{2/\nu}\), the bound in
\eqref{eq:Tslice} above \(L_*\) is \(C\nu^{-1/6} L_*^{-1/3}d_\ell\).
Below \(L_*\) a factor \(\Lambda_z^\sigma\) instead costs
\(C\nu^{-1/6}L_*^{\sigma-1/3}d_\ell\) and costs \(L_*^\sigma\) on the
derivative estimate. The radial trace then gives, respectively,
\[
 \|\sup_r T_{L>L_*}\|_{L_b^2}\lesssim\nu^{-1/3}L_*^{-1/6}\delta_n,
 \qquad
 \|\sup_r T^{(\sigma)}_{L\le L_*}\|_{L_b^2}
 \lesssim\nu^{-1/3}L_*^{\sigma-1/6}\delta_n .
\]
One may use the interval estimate \eqref{eq:intervaltrace} for these
suprema as well. When both frequencies are high keep \(\sigma\) on the
left. When the right frequency is low put the axial embedding on the
right and save \(L_*^{-2/3}\) on the left. The gain is
\(\nu^{(5/6-\sigma)2/15}\), with \((5/6-\sigma)2/15>p\).

Two terms remain. On \(r<r_*\) in row 1 use the trace of \(S_\theta\)
from zero against \(r^{-1}\Omega V_h\). In \(L^2_bL^2(dr)\), the
\(H^{s_\theta,0}\) cost for \(S_\theta\) there gains \(r_*^{2/3}\)
by \eqref{eq:ss}. Its \(H^{s_\theta,1}\) cost is \(O(\nu^{-1/6}\delta_n)\)
by the volume estimate of \eqref{eq:R} and the separate bounds in its proof.
For the mixed derivative use
\([T_1(Z^b)]\le[T_1(\partial_r V)]+[T_1(Z^a)]\lesssim\nu^{-1/2}\delta_n\)
by the homogeneous graph bound, \Crefp{(23.3)} and \eqref{eq:za}. At \(N=0\)
restore \(G_0\partial_rg_0\) as estimated below. Thus
\([\Lambda_z^\sigma\partial_r S_\theta]_{s_\theta}\lesssim\nu^{-1/2}\delta_n\).
The trace at zero vanishes by \(S_\theta/r\in L^2\) and radial \(H^1\).
Interpolation and the trace gain \(r_*^{(1-\sigma)/3}\) with
\((4/15)(1-\sigma)/3=47/1080>p\).
For the \(U_\theta\) terms omitted in rows 1 and 4, use
\(\alpha_*=2\sigma-1/2\) and the trace bound
\[
 \|\sup_r\|U_\theta\|_{H^{1,\sigma}}\|_{L_b^2}
 \lesssim[\Lambda_z^{1/2}U_\theta]_1^{1/2}
         [\Lambda_z^{\alpha_*}\partial_r U_\theta]_1^{1/2}
 \lesssim\nu^{-(1+\alpha_*)/8}\delta_n .
\]
The derivative estimate interpolates between \(\nu^{-1/4}\) and
\(\nu^{-1/2}\) at axial orders zero and one. For the \(G_0\partial_r g_0\) term in \(Z^a\), use
\(|K\partial_r g_0|\lesssim e^{-\nu L^2\tau}E\) and
\(e^{b\tau}|G_0|\lesssim1\), giving \(L[K G_0\partial_r g_0]\lesssim
\nu^{-1/2}E\) as required to estimate \(\partial_r U_h\) separately.

If one factor comes from \(V^1\), repeat the tangential part of the strong
proof with the angular order on that factor reduced by \(\delta\).
The result is \(C\nu^{-1/3}\DD D_-\). If a factor is an actual high axial
mode, its \(L^2_b\mathcal X\) cost is \(C\DD\). Putting it in the trace
costs \(C\nu^{-1/4}\DD\), and when it is in the volume factor use
the preceding short-duration argument with \([P_d]\lesssim\DD\).
For the output mean, drop the axial derivative in the first two rows,
use row 4 without the axial derivative for the scalar angular transport,
and use \(P_0(V_3\partial_z V_3)=0\).
The differentiated coefficients in \eqref{eq:sources} and \eqref{eq:diskforce}
require products with fewer velocity derivatives. For example
\(V_hV_i\) uses the horizontal trace in row 3 and the volume factor \(V_i\),
and \(r\partial_z(V_hV_i)\) uses rows 3 and 4 with \(r\) in place of the
angular derivative. The same argument applies to each Cartesian horizontal
component. This proves \eqref{eq:weakQ}.
\end{proof}
\section{A localized dual estimate for the fast mean}\label{sec:dual}

The low norm of \(v_f\) controls the amplitude of the fast map in the pressure
comparison. A direct energy estimate of the differentiated force would lose
the power required in \eqref{eq:compareop}. We retain the divergence structure
of \eqref{eq:diskforce}.

\subsection{The two tensors}

Put
\begin{align*}
 R_d&=P_0\{U_h\otimes U_h+
 V_r S_\theta(e_r\otimes e_\theta+e_\theta\otimes e_r)\},\\
 I_*&=P_0(S_\theta^2+2U_\theta S_\theta),\qquad
 R=R_d+I_* e_\theta\otimes e_\theta,\\
 D_v&=-(J/a)R_d,\qquad D_h=-(J^2/a)P_0(V_rV_3)e_r .
\end{align*}
Write \(F_i=\Div D_i+f_i\). In the vector remainder the only term with
the singular angular derivative is
\(-(J/a)r^{-1}((\partial_\theta I_*)e_\theta-I_* e_r)\).
In the scalar remainder it is \(-(J^2/a)r^{-1}\partial_\theta P_0(V_\theta V_3)\).
All other terms have one coefficient derivative, bounded in \(\CC\), and
no derivative on the tensor. Indeed \(A_X C_X=JI\) and one applies the
product rule before separating the angular tensor. The angular part has
zero flux across every circle. These formulas therefore hold as disk
distributions, with no point force at zero.

\begin{lemma}[Integrated tensors]\label{lem:tensors}
With the preceding linear estimates,
\begin{equation}\label{eq:tens}
 \big\||D_v|_w+|D_h|_\rho\big\|_{L^1_b}\lesssim\nu^{-1/6}\DD^2,\qquad
 \big\||D_v|_{w,-}\big\|_{L^1_b}\lesssim\nu^{-1/8}\Db^2 .
\end{equation}
\end{lemma}
\begin{proof}
The \(U_h\) square costs \(C\nu^{-1/8}\DD^2\) by interpolating
\([U_h]_1\) and \([\partial_r U_h]_1\) for the radial supremum on one
factor. For the strong cross term pair \(\sqrt r V_r\) in
\eqref{eq:tracef} with \(r^{-1/2}S_\theta\) in \eqref{eq:ss}.
For the scalar tensor use \(\sqrt r V_3\) instead. For the weak cross
term with \(V_r\) from \(V^1\), the cost is \(C\nu^{-1/6}D_-\DD\).
An actual high axial radial factor has zero pairing with \(S_\theta\).
For homogeneous radial modes up to \(T_*\), use the time supremum of
\(S_\theta/r\) at cost \(\sqrt{T_*}=\nu^{-1/8}\). For later times on
\(r\ge a_1=\nu^{1/4}\), the third ratio of \eqref{eq:ratios} in the proof
of Proposition~\ref{prop:weakradial} gives the trace
\[
 \left\|\mathbf1_{\tau\ge T_*} e^{b\tau}
       \sup_{r\ge a_1}\sqrt r\,\|V_r^0(r)\|_{H^{s_\theta,0}}\right\|_{L^2_\tau}
 \lesssim \nu^p\delta_n .
\]
Use \(r^{-1/2}S_\theta\) as in the strong estimate. On \(r\le a_1\)
the strong proof gains \(a_1^{1/6}=\nu^p\) by retaining
\(r^{-2/3}S_\theta\). These estimates sum to the second bound.
\end{proof}

\subsection{The adjoint on intervals of length \texorpdfstring{\(\mu^{-1/2}\)}{mu to the power -1/2}}

Apply the conjugation \(e^{b'\tau}\) to the mean equations in \eqref{eq:fast}
and change to the auxiliary time \(v_0=\nu\tau\). Put
\(\mu=(b-b')/\nu\asymp\nu^{-1/2}\) and \(\lambda_m=\mu^{-1/2}\).
For a backward Stokes or heat equation with damping \(\mu\), zero terminal
and lateral values, choose a test source \(G\) with
\(\|\xi G\|_{L^2_{v_0}L^2(D)}\le1\).
Here \(\xi=\sqrt r\) for Stokes and \(\xi=r^{-1/2}\) for heat.
For its solution \(z\), \Mrefp{Lemma 8, (31)} gives
\begin{equation}\label{eq:adj}
 \sup_{v_0}\big(\|\xi\bd z\|_2+\sqrt\mu\|\xi z\|_2\big)
 +\|\xi(\partial_{v_0}z,\bd^2 z,\mu z)\|_{L^2_{v_0}L^2(D)}\lesssim1.
\end{equation}
In particular the supremum of the gradient carries the same weight as the
source. The estimate is invariant under time reversal with a corresponding
reversal of the data.

\begin{lemma}[Summed trace of the test]\label{lem:test}
Take \(Z=rz\) for the vector equation and \(Z=z\) for the scalar equation.
For adjacent intervals \(I\) of lengths comparable to \(\lambda_m\) in
\(r\ge8\lambda_m\), put \(B_I=\sup_{v_0,r\in I}\|Z(v_0,r)\|_{L^2_\theta}\).
Then
\begin{equation}\label{eq:test}
 \sup_{v_0,r}\|Z(v_0,r)\|_{L^2_\theta}+
 \left(\sum_I B_I^2\right)^{1/2}\lesssim\sqrt{\lambda_m}.
\end{equation}
\end{lemma}
\begin{proof}
For the first term integrate from the wall as in \eqref{eq:psitrace},
discarding the derivative of \(r^2\) in the vector case. Use both suprema in
\eqref{eq:adj}. On the doubled intervals choose cutoffs \(\chi_I\) with
derivatives \(O(\lambda_m^{-j})\) and put \(Y_I=\chi_I Z\).
The radii are comparable on each support. In flat radial measure the sum
over \(I\) of
\[
 \|\partial_{v_0}Y_I\|_2^2+\|\partial_r^2Y_I\|_2^2+
                      \lambda_m^{-4}\|Y_I\|_2^2
\]
is bounded by \eqref{eq:adj} and local one-dimensional interpolation for the
first derivative on enlarged intervals. In the vector case derivatives of
\(r\) cost at most \(C\lambda_m^{-1}\) relative to \(r\) there.
Integrate from zero terminal value. For each \(I\),
\[
 \sup_{v_0}\|Y_I\|_2^2\le2\|Y_I\|_2\|\partial_{v_0}Y_I\|_2,\qquad
 \sup_{v_0}\|\partial_rY_I\|_2^2
 \le2\|\partial_r^2Y_I\|_2\|\partial_{v_0}Y_I\|_2 .
\]
The norms on the right include time. The second inequality uses the zero
wall trace. The two sums on the left are \(O(\lambda_m^2)\) and \(O(1)\).
Radial Sobolev interpolation followed by Cauchy--Schwarz over the intervals
proves the lemma.
\end{proof}

In particular for any two nonnegative factors \(U_1,U_2\) in flat radial measure,
\begin{equation}\label{eq:sumtest}
 \sum_I B_I\int_{\R_+\times I} U_1 U_2\dtau\dd r
 \lesssim\sqrt{\lambda_m}\sup_I\|U_1\|_{L^2_{\tau,r}(I)}
                                      \|U_2\|_{L^2_{\tau,r}} .
\end{equation}
The bounded overlap is essential. Taking a separate global supremum for every
interval would lose the saving in \eqref{eq:meanlocal}.

\subsection{The angular remainders}

Let \(S^r=S_\theta-S^c\), and use the superscripts \((0),(1)\) on
\(U_\theta\) only in the sense of \eqref{eq:us}. The two useful consequences
of \eqref{eq:highS} are
\begin{equation}\label{eq:Srest}
 [r^{-2/3}S^r]_{2-\delta}\lesssim\nu^{-1/6+p}\Db,\qquad
 [r^{-2s_\theta/3}U_\theta^{(1)}]_{2-\delta}
    \lesssim\nu^{-s_\theta/6}\DD .
\end{equation}
Indeed a forced part uses \(D_-\), and outside the homogeneous rectangle
the multipliers \(N_*^{-\delta}\) or \(L_*^{-1/3}\) suffice.
The second bound interpolates orders \(1,2\) on \(U_\theta^{(1)}\).
Use the frequency splitting of \Mrefp{proof of (19)}, so the \(H^1\)
bound also holds on that piece.

For the two vector tests take the angular orders \((j,k)=(2,1)\) and
\((2-\delta,s_\theta)\). The elementary product inequality
\[
 \|ab\|_{H^j_\theta}\lesssim
 \|a\|_{H^j_\theta}\|b\|_{H^k_\theta}
 +\|b\|_{H^j_\theta}\|a\|_{H^k_\theta}
\]
follows from Fourier convolution since \(k>1/2\). After axial averaging
one may put opposite axial powers on the two factors. The desired savings
relative to \(\nu^{-1/3}\Db^2\) in the angular remainder are \(p\) for
the strong test and \(2p\) for the weak test, before the factor
\(\sqrt{\lambda_m}\) in \eqref{eq:sumtest}. We give the cases explicitly.

\begin{enumerate}
\item For \(S_\theta^2/r\) in \(r\le8\lambda_m\), give each factor
\(r^{-2/3}\), leaving \(r^{1/3}\lesssim\nu^{2p}\). Away from zero,
if \(S^c\) carries the lower order, give it \(r^{-1/3}\).
Use the first triple of \eqref{eq:meanlocal} in the strong test, and
the last triple in the weak test, putting the opposite axial power on
the higher factor by \eqref{eq:highS}. If \(S^r\) carries the lower
order, gain \(p\) by \eqref{eq:Srest}. In the weak test gain the other
\(p\) from the second triple of \eqref{eq:meanlocal} when the higher
factor is \(S^c\), or from \eqref{eq:Srest} otherwise.
\item For \(U_\theta^{(0)} S_\theta/r\) use \eqref{eq:us} and
\([S_\theta/r]_2\) for cost \(\nu^{-1/4}\DD^2\).
For \(U_\theta^{(1)} S_\theta/r\) the same cost applies when
\(S_\theta\) carries the higher order. When \(S^c\) carries the lower
order use the same two triples as in the first case, with \eqref{eq:highS}.
Near zero the two \(r^{-2/3}\) weights suffice. When \(S^r\) carries the
lower order use \eqref{eq:Srest} and \eqref{eq:highS} in the strong test.
In the weak test use both bounds of \eqref{eq:Srest}, gaining
\(p+\delta/6\ge2p\), since \(2(1+s_\theta)/3\ge1\).
\item The scalar test needs order one on \(V_\theta V_3\).
The factor \(r\) in disk measure cancels the angular \(1/r\).
For \(U_\theta\) put the weight \(e^{b'\tau}\) on \(U_h\) alone.
Use \([U_h]_1\|A\|_{L^2_\tau}\lesssim\nu^{-1/4}\DD^2\) since \(b'\le b\)
and \(\|A\|_{L^2_\tau}\le(2b)^{-1/2}\|A\|_{L^\infty_b}\).
Pair \(r^{-1/3}S_\theta\) with \(r^{1/3}V_3\), using the first
triple of \eqref{eq:meanlocal} or \eqref{eq:Srest}. Near zero take
\(r^{-2/3}S_\theta\) and keep \(r^{1/3}\).
\end{enumerate}
The lower-order coefficient terms on the angular tensors use fewer derivatives
and an extra \(r\). Those on \(R_d\) and the scalar radial flux use
\eqref{eq:tens} and Cauchy--Schwarz in \(dr\).
Rotation of a divergence is the divergence of the rotated tensor, so applying
one rotation for the vector \(w\) norm, with optional smoothing before it, has
exactly the costs just computed.

\begin{proposition}[Low mean and fast map]\label{prop:fast}
On the bootstrap interval, under the preceding inputs,
\begin{align}
 \big\||v_f|_w+|h_f|_\rho\big\|_{L^2_{b'}}&\lesssim\nu^{-2/3}\Db^2,
 &\big\||v_f|_{w,-}\big\|_{L^2_{b'}}&\lesssim\nu^{-5/8}\Db^2,\label{eq:lowfast}\\
 N_f+\nu^{-p}N_{f,-}&\lesssim\nu^{-5/3}\Db^2 .\label{eq:Nf}
\end{align}
\end{proposition}
\begin{proof}
In the adjoint pairing the slow-time source contains \(\nu^{-1}\), canceled
by \(dv_0=\nu\,d\tau\). The norm on the left changes by \(\nu^{-1/2}\)
on returning to \(\tau\). Pressure drops out by the zero wall trace and
divergence constraint. Pair divergences with \(\bd z\) by \eqref{eq:adj},
and the other terms with \(Z\) by \eqref{eq:test}--\eqref{eq:sumtest}.
The strong and weak bounds are, respectively, \(\Db^2\) times
\[
 C\nu^{-1/2}(\nu^{-1/6}+\nu^{1/8-1/3+p}),\qquad
 C\nu^{-1/2}(\nu^{-1/8}+\nu^{1/8-1/3+2p}).
\]
This proves \eqref{eq:lowfast}. Conjugation by \(e^{b\tau}\) exactly removes
the damping in the first equation of \eqref{eq:fast}. Use
\Crefp{Lemma 23.8} with zero data and the scalar zero-damping estimate of
\Mrefp{Lemma 8}, after rescaling time. Equations \eqref{eq:strongQ} and
\eqref{eq:weakQ} give
\[
 E_{v,f}+E_{h,f}\lesssim\nu^{-5/6}\Db^2,\qquad
 E_{v,f,-}+E_{h,f,-}\lesssim\nu^{-5/6+p}\Db^2 .
\]

For the displacement use the inverse in \Crefp{Proposition C.1} in the
form of \Mrefp{(36)--(37)}. For \(\mathcal L_X(\eta,\alpha)=(f_0,q_0)\),
with zero data and \(f_0(0)\) of zero wall trace, it is
\begin{equation}\label{eq:inverse}
\begin{aligned}
 E_X&\lesssim\mathcal V(f_0)+\nu^{-1/2}\|q_0\|_2+\nu^{-1}\|q_0\|_\infty,\\
 \mathcal V(f_0)&=\nu^{-3/2}\big\||\partial_\tau f_0|_w\big\|_2+
 \nu^{-1/2}\|B_d(f_0)\|_2+\nu^{-1}\|I(f_0)\|_\infty .
\end{aligned}
\end{equation}
The two extra scalar terms in \(E_X\) follow from the amplitude equation.
For construction by completion the input must be continuous in \(I\times\R\)
and vanish initially. Here \(f_0=-e^{b''\tau}v_f,\ q_0=0\), and the required
continuity follows from the weighted Stokes trace, as in \Mrefp{Section 6}.
In \(\partial_\tau f_0\) remove the weight on \(e^{b\tau}v_f\) using
\(b''<b'\) and \eqref{eq:lowfast}. The bound is
\(E_{X,f}\lesssim\nu^{-1}\nu^{-5/6}\Db^2\) and the smoothed bound gains
\(\nu^p\). For the lower estimate apply \Mrefp{Lemma 9, (40)--(42)}
after conjugation by \(e^{b'''\tau}\), with \(v_0=\nu\tau\),
\(\mu_X=(b''-b''')/\nu\). Its input
\(-\nu^{-1}e^{b'''\tau}v_f\) is solenoidal and
\(\mu_X\asymp\nu^{-1/2}\) is sufficiently large. The conclusion gives
\[
 Y_f\lesssim\nu^{-1/2}\big\||v_f|_w\big\|_{L^2_{b'}},
 \qquad
 Y_{f,-}\lesssim\nu^{-1/2}\big\||v_f|_{w,-}\big\|_{L^2_{b'}} .
\]
The scalar part uses \(b''\asymp\nu\mu_X\). Substitution in \eqref{eq:Ndef}
proves \eqref{eq:Nf}.
\end{proof}
\section{Closing the estimates in the actual coordinates}\label{sec:close}

All estimates in this section are uniform in the length of a smooth existence
interval. We allow a small auxiliary initial mean of size \(\delta_a\) here
to justify the passage to rough initial data. This parameter will be sent
to zero at each fixed viscosity.

\subsection{Fluctuation feedback}

Dilation in flat measure gives
\(|\bd^j\mathcal T f|_w\lesssim|\bd^{j+1} f|_w\) by integrating
\(\lambda^{j-1/2}\) over \((0,1)\). In particular
\[
 \CC(\gamma)\lesssim\nu(h_1+m_X),\qquad
 |\bd\gamma|_w\lesssim\nu(h_2+h_1^2+m_X).
\]
From the exact sources \eqref{eq:sources} and \eqref{eq:embeds} we obtain
\begin{equation}\label{eq:mixed}
\begin{aligned}
 \|S_c+S_m\|_{\mathcal Y}
 &\lesssim\nu(h_1+m_X)B\\
 &\quad+\{\nu(h_2+h_1^2+m_X)+|\bd v|_w+h_1|v|_w+|\bd h|_\rho\} R_V .
\end{aligned}
\end{equation}
For example the product \(r\partial_z(V_h\cdot\bd h)\) costs
\(|\bd h|_\rho\sup_r\|\partial_z V_h\|_{H^{1,0}}\). In the term
\(h\partial_z V\) use \(|h|_w\lesssim|\bd h|_\rho\) against
\(\partial_zV_h,r\partial_z^2V\). In the smoothed estimate put the
lower angular norm on the coefficient, including \(\bd h\) in
\(L^2(r^2dr)H^{-\delta}_\theta\). The other factor has its original
angular order. The multiplier estimates following \eqref{eq:powers}
apply to all these products.

For the strong bound, the first line of \eqref{eq:mixed} and coefficients
of size \(C\nu\NF\) in the second line use \(R_V\lesssim B\). The large
coefficients \(\nu h_{2f},|\bd v_f|_w,|\bd h_f|_\rho\) have exponent
\(20/24\) with at least \(b''\) of decay. Use \eqref{eq:R} at weight
\(2b-b''=4b/3\), giving \(20/24-1/3=1/2\). In the smoothed bound at
\(3b/2\), the first-order coefficients have an extra \(\nu^p\) by
Table~\ref{tab:fast} and \eqref{eq:regshort}, with \(b/2\) to spare.
For the second line the fast high terms cost
\(\nu^{21/24-1/3}\NF\DD\). Terms of size \(C\nu\NF\) directly cost
\(C\nu^{2/3}\NF\DD\) using \eqref{eq:R} at \(3b/2\).
Combining \eqref{eq:Fweak}, \eqref{eq:strongQ} and \eqref{eq:weakQ} gives
\begin{equation}\label{eq:Dclose}
\begin{aligned}
 \DD&\le\delta_n+C\NF\DD+C\nu^{-5/6}\DD^2,\\
 D_-&\le C\nu^p\NF\DD+C\nu^{-19/24}\Db^2,\\
 \Db&\le\delta_n+C\NF\Db+C\nu^{-5/6}\Db^2 .
\end{aligned}
\end{equation}
In particular the small factor on the weak linear error is needed even
though we seek a strong physical \(L^2\) conclusion.

\subsection{Regular means and map}

Define \(K_1=C_X/a-I,\ d_X=\Div\eta,\ e_X=g_X-2-2d_X\).
Expansion of \(1/a\) to first order with exact remainder gives
\begin{equation}\label{eq:regmap}
\begin{aligned}
 \mathcal L_X(\eta_g,\alpha_g)
 &=\binom{-v_g-K_1v+\nu\mathcal E_X+b''\eta_f}
          {4\nu\alpha^2/a-2\nu e_X(0)+b''\alpha_f},\\
 \mathcal E_X
 &=(G/a-I):\bd^2\eta+
  2(B_X/a-I)[\mathcal T d_X+(d_X(0)+\alpha)y]\\
 &\quad +(B_X/a)[\mathcal T e_X+(e_X(0)-2\alpha^2/a)y].
\end{aligned}
\end{equation}
In \eqref{eq:meancoord} subtracting \eqref{eq:fast} replaces \(F_v,F_h\)
by \(b v_f,b h_f\). All other products retain the full fields. This
distinction prevents a loss from the fast high derivatives.

\begin{proposition}\label{prop:reg}
The regular energies satisfy
\begin{equation}\label{eq:regclose}
\begin{aligned}
 N_v+\nu^{-p}N_{v,-}
 &\lesssim\nu^{-1-p}\delta_a+N_f+\nu^{-p}N_{f,-}+\NF^2,\\
 N_X+\nu^{-p}N_{X,-}
 &\lesssim N_v+\nu^{-p}N_{v,-}+N_f+\nu^{-p}N_{f,-}+\NF^2 .
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
The regular mean source is measured in \(L^2_\tau\) of
\((|\cdot|_w,|\cdot|_\rho)\) with target \(C\nu^{3/2}\) times its
dimensionless size. For its smoothed horizontal part the target is
\(C\nu^{3/2+p}\). Damping is bounded by the low norms in \eqref{eq:Ndef}
since \(b\asymp\sqrt\nu\). For the regular map, \eqref{eq:inverse}
gives the vector targets for \(I,\ L^2B_d,\ L^2 w\) of a time derivative
as \(\nu,\sqrt\nu,\nu^{3/2}\), with an additional \(\nu^p\) in the
lower norm. For \(\mathcal E_X\) divide these targets by \(\nu\).
The input \(-v_g\) satisfies them by \(E_{v,g}\). The damping obeys
\[
 \mathcal V(b''\eta_f)+
 \nu^{-1/2}\|b''\alpha_f\|_2+\nu^{-1}\|b''\alpha_f\|_\infty
 \lesssim\nu^{-1/2}Y_f .
\]
For the time derivative, the \(b''|\widehat\eta|_w\) term in
\eqref{eq:yf} pays for removing the lower exponential. The same bound
holds after rotation smoothing.

For products consisting entirely of regular fields,
\(m_{Xg},h_{1g},h_{2g}\) are bounded in time by \(C N_X\), and
\(m_{Xg},h_{1g},|\bd M_g|_w,h_{2g},|\bd^3 M_g|_w\) in time \(L^2\)
cost \(C\nu^{-1/2}N_X\) by \eqref{eq:embeds} and \eqref{eq:energies}.
The \(L^2\) costs of \(|M_{g,\tau}|_w,|\bd M_{g,\tau}|_w,|\alpha_{g,\tau}|\)
are \(C\sqrt\nu N_X\). In the first of these use the zero disk integral of
each component of \(M_{g,\tau}\), a consequence of the wall value.
More precisely integrating along rays and averaging over the disk gives
\begin{equation}\label{eq:center}
 |M_\tau(0)|+|M_\tau|_w\lesssim|\bd M_\tau|_w .
\end{equation}
The angular part also follows from \(|\Omega M_\tau|\le r|\bd M_\tau|\).
One can apply the same estimate to the regular and fast maps separately.
The mean suprema \(\CC(v_g),|\bd v_g|_w,|\bd h_g|_\rho\) cost \(C\nu N_v\).
The lower spatial derivatives in time \(L^2\), including \(|\bd h_g|_\rho\),
cost \(C\sqrt\nu N_v\). For the scalar use the weighted Dirichlet estimate
\(\|\rho\bd h_g\|_2\lesssim\|\rho\bd^2h_g\|_2\), justified below.
Thus regular products achieve the stated targets. In smoothed horizontal
and map products use the lower regular bound on one factor with its
smoothed angular order. The scalar \(h_g\) occurs only in the scalar
regular equation and in the already estimated fluctuation source.

For the weighted Dirichlet estimate, on \(1/2<r<1\) the ordinary inequality
\(\|\bd h\|_2\lesssim\|\bd^2 h\|_2\) follows by compactness since an affine
function vanishing on the outer circle vanishes identically. On the inner
disk write \(\bd h(r,\theta)\) as its value at a radius between \(1/2\)
and \(1\) plus the integral of \(\partial_r\bd h\). Average the anchor
over that annulus. By Cauchy--Schwarz the square of the integral is bounded
by \(r^{-1}\int_r^1 t^2|\bd^2 h(t,\theta)|^2\dt\), which is integrable
against \(r^2dr\). This proves the asserted inequality.

For mixed products we give the full power calculation in
Table~\ref{tab:regular}. Every entry is an exponent in units of \(1/24\)
after omission of the factor \(C\NF^2\). All rows include at least one
fast field. For regular \(m_{Xg},h_{1g},|\bd M_g|_w,h_{2g}\) paired with
a fast factor, \eqref{eq:regshort} supplies powers \(9,3,6,0\) on
transferring a fixed fraction of its decay. A supremum converted into
a fast time integral costs six units.

\begin{table}[ht]
\centering\small
\caption{Regular equations with at least one damped factor.
The targets include the additional weak power.}\label{tab:regular}
\begin{tabular}{@{}rll@{}}
\toprule
Target & Product or norm & Lower bound on the power\\
\midrule
37 & \(m_X(\nu\bd^2v,\nu\bd^2h,\bd\pi)\)& \(8+32\)\\
37 & \(\nu h_1(\bd v,\bd h)\)& \(24+\min(14,18)\)\\
37 & \(\CC(v)\bd v\)& \(23+\min(14,18)\)\\
37 & \((\bd\gamma)v\)& \(24-10+23\)\\
37 & \(h_1\CC(v)v\)& \(\min(24+18,23+18)\)\\
\midrule
1 & \(m_X h_2\)& \(8-4\)\\
1 & \((\bd M)^2\) in the lower norm & \(1+1\)\\
$-11$ & \(m_X\bd^3M,\ h_1h_2\)& \(\min(8-16,-10,-6)\)\\
13 & \(m_X\bd M_\tau,\ h_1 M_\tau\)& \(\min(8+8,14,18)\)\\
\midrule
25 & \(I(K_1v)\)& \(\min(8+20,4+23,6+23)\)\\
13 & \(B_d(K_1v)\)& \(\min(8+8,14,18,-10+23)\)\\
37 & \(\partial_\tau(K_1v)\)& \(\min(8+32,14+23,18+23)\)\\
\bottomrule
\end{tabular}
\end{table}

Here is how the list accounts for the products. In the mean equations,
use the coefficient sizes in \eqref{eq:mixed}, now against disk fields.
The two parts of \(A_X\bd(C_Xv)v\) use \(\CC(v)|\bd v|_w\) and
\(h_1\CC(v)|v|_w\). The \(\bd\gamma\) term includes
\(\nu(h_2+h_1^2+m_X)\CC(v)\).
For the map, a smooth function vanishing quadratically in \((M,\alpha)\)
has derivative costs through order three bounded by
\[
 m_X|\bd M|_w,\quad m_Xh_2+h_1|\bd M|_w,\quad
 m_X|\bd^3M|_w+h_1h_2+h_1^2|\bd M|_w .
\]
A mixed time and spatial derivative costs
\(C(m_X|\bd M_\tau|_w+h_1(|M_\tau|_w+|\alpha_\tau|))\).
Use \eqref{eq:center} for the derivative of a center value.
Differentiating the prefactors of the integral drift adds terms bounded by
\(C(h_2+h_1^2)(h_1+m_X)\) and cubic terms with only first derivatives.
The dilation bound before \eqref{eq:mixed} and
\(\CC(\mathcal T d_X)\lesssim h_1\) control all these terms.
For the \(I\) norm of a product of two first derivatives in the lower estimate,
place \emph{both} factors in the algebra \(H_\theta^{13/24}\).
The fast factors then each carry exponent one. This also works when one
derivative occurs under a radial integral. Using only the strong exponents
would give zero in this row. For the strong bound the target in that row
is zero. The scalar quadratic terms cost \(C\nu m_X^2\) in the supremum
and use \(\|m_X\|_2\lesssim\nu^{-1/2}\NF\) for the time integral,
with the extra weak factor from the regular lower norm or fast smallness.

For \(K_1v\) the differentiated term in the supremum is estimated by
\(|\bd M|_w\CC(v)\). In the second derivative use
\(m_X|\bd^2v|_w+h_1|\bd v|_w+(h_2+h_1^2)\CC(v)\).
In the time derivative use
\(m_X|v_\tau|_w+(|M_\tau|_w+|\alpha_\tau|)\CC(v)\).
These are the last three rows. The input to \eqref{eq:regmap} at initial
time is \((-v(0),0)\), with the required zero lateral trace. Apply the
a priori part of \eqref{eq:inverse}, the disk Stokes and scalar estimates
to obtain \eqref{eq:regclose}.
\end{proof}

\subsection{Absorption}

Write \(z=\nu^{-5/6}\Db\). Under \(z+\NF\le k\) the last line of
\eqref{eq:Dclose} gives \(z\le2\nu^{-5/6}\delta_n\) on choosing \(k\)
small. Apply \eqref{eq:Nf} and the two lines of \eqref{eq:regclose}
successively, substituting the first into the second. This yields
\[
 \NF\le C\big(\nu^{-1-p}\delta_a+\nu^{-5/3}\delta_n^2\big)+C\NF^2 .
\]
Reduce \(k\) once more to absorb \(C\NF^2\). For
\(\delta_n\le c\nu^{5/6},\ \delta_a\le c\nu^{1+p}\), choosing \(c\) small
now gives the strict improvement \(z+\NF\le k/2\) and
\begin{equation}\label{eq:finalN}
 \Db\lesssim\delta_n,\qquad
 \NF\lesssim\nu^{-1-p}\delta_a+\nu^{-5/3}\delta_n^2 .
\end{equation}
All smallness choices precede the choice of data and are independent of the
observation interval and of the frequencies present in the data.
\section{Continuation and the physical conclusion}\label{sec:finish}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
First work with compatible smooth data with
\(\delta_a\le c\nu^{1+p},\ \delta_n\le c\nu^{5/6}\).
Use the physical local solution and start \eqref{eq:coord} from the identity
by \Crefp{Proposition C.10}. In physical time the prescribed horizontal mean
is smooth, in particular in \(C_t C_x^4\cap C_t^1 C_x^2\), vanishes at the wall,
and has initial \(H^2(D)\) norm \(O(c\nu^{1+p})\).
The small initial traces follow from \Crefp{Lemma 23.1} or directly from
\(\eta_\tau(0)=-v(0),\ \alpha_\tau(0)=0\).
The damped fields start from zero. The initial traces for \(N_{X,-}\)
cost \(C\delta_a/\nu\) before multiplication by \(\nu^{-p}\), which explains
the margin on this auxiliary mean.

For this step we use the coordinate trace and approximation arguments of
\Crefp{Lemmas C.8 and C.11} in the finite-energy version of
\Mrefp{Lemma 10 and Section 8}. They justify the chain rule for the pullbacks
on a smooth physical interval and continuity of the running energies.
At fixed \(\nu\) the full \(E_X\) there is finite and the maps are small
in \(C^1\). The graph terms are finite by the weighted disk slice estimate
on second derivatives of a field in \(L^2 H^3\).
The fast problems are causal and the force \eqref{eq:flatforce} on an initial
subinterval agrees with its restriction from a larger one. Thus \(D_-\)
is continuous in the upper endpoint as well.
The strict improvement after \eqref{eq:finalN} propagates the bounds on the
maximal common interval.

There are two continuation issues. At a finite endpoint the physical solution
has \(\int\|u(t)\|_\infty^2\dt<\infty\). For \(V\) use the trace
\(\sup_r\|V\|_{H^{1,1}}\lesssim(AB)^{1/2}\), obtained by integration
from the wall and \Crefp{(23.3)}. For \(v\) use \eqref{eq:embeds} and
Table~\ref{tab:fast}. For \(h\) one needs an ordinary unweighted estimate.
By \Crefp{Lemma 23.7}, \(\|\Div R_3\|_{L^2(D)}\lesssim AB\), and the same
bound for \(\|R_3\|_2\) follows from the trace and \(A\lesssim B\).
Since \(\bd J,J\) are bounded, \(\|F_h\|_2\lesssim AB\) is square integrable
in time. Test the last equation of \eqref{eq:meancoord} with \(-\Delta h\),
using the Dirichlet elliptic estimate and smallness of
\(G/a-I,\ \gamma/\nu\). This gives \(h\in L^\infty H^1\cap L^2 H^2\)
at fixed viscosity. Thus the physical Stokes energy estimate, obtained by
testing with the Stokes operator and bounding convection by
\(\|u\|_\infty\|\nabla u\|_2\), controls \(H^1\) up to the endpoint.
The local theory of \Crefp{Appendix D} continues the physical solution.

For the coordinate map \eqref{eq:finalN} gives finite full \(E_X\)
at fixed viscosity, possibly growing as \(\nu\) decreases.
The supremum of \(\CC(M)+\CC(\bd M)+|\alpha|\) is small by
Lemma~\ref{lem:powers}. These are the continuation assumptions of
\Mrefp{Lemma 10}, now applied to the extended smooth physical mean.
The small-energy restart of \Crefp{Proposition C.10} alone would require
smallness of the full energy. The fast linear problems extend by uniqueness
from the original inputs. This excludes a finite endpoint.

For these solutions, \eqref{eq:graphout} and \eqref{eq:piola} give
\(\|\Pn u(t)\|_{L^2(\Om)}\lesssim\delta_n e^{-c_0\sqrt\nu t}\), since
\(a\ge1/2\) and the Jacobians are bounded. By \eqref{eq:regshort} and
Table~\ref{tab:fast}, \eqref{eq:mapshort} holds.
The physical horizontal mean satisfies \(m^\#=C_X v/\nu\), with the time
arguments matched by \(s=\nu t\). The angular embedding for \(I(v_g)\)
after smoothing and the fast bound of power \(23\) give
\begin{equation}\label{eq:envgeneral}
 \|m(s)\|_\infty\lesssim
  (\nu^{-1-p}\delta_a+\nu^{-5/3}\delta_n^2)
       \big(\nu^p+\nu^{-p}e^{-c_1s/\sqrt\nu}\big).
\end{equation}
The horizontal and radial estimates in \eqref{eq:readin} follow from
\eqref{eq:graphout}, \eqref{eq:vrbase}--\eqref{eq:ss}, and
\eqref{eq:finalN}, with \(\delta_n\) in place of \(d\).

For the profile comparison assume \(\delta_n>0\), put
\(g'=\Pn h_0/\delta_n\) and now use \(V^0[g']\) on \emph{all} axial modes.
At low frequencies the difference is exactly \(V^1\). Its horizontal
\(U\) component costs \(C\DD\) in \(L^2_\tau L^2(dr)H^{1,0}\).
Its \(S_\theta\) component costs \(C\nu^{-1/6}D_-\) by the rotation-smoothed
version of \eqref{eq:ss}, because \(2-\delta>1\).
For the actual and the flat high modes, separately,
\(\|A_{\hi}\|_{L^2_\tau}\lesssim\sqrt\nu\|B_{\hi}\|_{L^2_\tau}\).
Hence
\[
 \nu^{1/6}\|B_h(V-\delta_n V^0[g'])\|_{L^2_\tau}
 \lesssim\nu^{1/6}\DD+D_-\lesssim\nu^p\delta_n .
\]
Proposition~\ref{prop:composition} therefore holds with \(\delta_n,g'\).
Nothing in that proposition uses a zero initial mean for the mean equation.

Finally take data in \eqref{eq:data}. If \(d=0\) the solution is \(U_P\).
Otherwise start the physical local solution and restart at positive
\(t_j\downarrow0\). By \Crefp{Lemmas D.9 and D.10} the restarted data are
smooth, compatible, and converge in \(H^2\). In particular
\(\delta_{a,j}\to0,\ \delta_{n,j}\to d,\ g'_j\to h_0/d\).
Fix \(\nu,d\) in this passage. Take a factor-two margin in \(c\) so that
the auxiliary smallness conditions hold for all sufficiently large \(j\).
The global restarted solutions coincide on overlaps by uniqueness.

The nonzero-mode bound passes to the limit, as does \eqref{eq:envgeneral}
at each positive time, giving \eqref{eq:env}. The stress estimate
\eqref{eq:stress} follows by Fatou on the translated time intervals.
For the tensor in \eqref{eq:barpair}, the restarted integrated physical
stress is simply \(\int_{\nu t_j}^\infty T(s)\ds\) before normalization.
The omitted initial interval tends to zero in \(\ttt\) by \eqref{eq:stress}.
The normalizations converge, and the flat intensity is continuous in
\(L^1(dr)L^2_\theta\) by linearity, \eqref{eq:ss} and the product estimate
of Proposition~\ref{prop:composition}. This passes the last estimate of
\eqref{eq:intens} to the limit, by \eqref{eq:kernel}.
We can now apply Theorem~\ref{thm:disk} to the original physical solution,
which has exactly zero initial \((m,q)\). Equation \eqref{eq:meanbounds}
gives \eqref{eq:maina}. The horizontal contribution to the normalized
error is \(O(\nu^{11/24})\), and \eqref{eq:meanapprox} with \eqref{eq:intens}
gives \eqref{eq:mainprofile}.

At fixed viscosity, the energy inequality for the physical \(m\) gives
\((\|m\|_2^2)'+c\|m\|_2^2\le C\nu^{-4}\|T\|_2^2\), with integrable
right side. The scalar energy inequality has an integrable right side
bounded by \(C\|m\|_2\|q\|_2+C\nu^{-2}\|T_3\|_2^2\).
Convolution with an exponentially decaying kernel proves return of both
means. Equation \eqref{eq:mainn} treats the other modes.
For regularity at zero, \(H^2\) continuity and the projected equation give
continuity of \(u_t\) into \(L^2\). On \([\epsilon,T]\) the differentiated
energy inequality is
\[
 \frac{d}{dt}\|u_t\|_2^2+\nu\|\nabla u_t\|_2^2
 \le C\nu^{-1}\|u\|_\infty^2\|u_t\|_2^2 .
\]
Let \(\epsilon\downarrow0\). Then \(u_t\in L^2(0,T;H^1)\), and stationary
Stokes regularity applied with \(u\cdot\nabla u\in L^\infty(0,T;H^1)\)
gives \(u\in L^2(0,T;H^3)\). This completes the conditional proof.
\end{proof}
\section{Dependence on the preprint estimates and scope}\label{sec:status}

This section specifies the hypotheses on the literature in
Theorem~\ref{thm:main}. We take the following results, including the
indicated intermediate bounds in their proofs, as inputs. The versions
are fixed in the references. Their proofs have not been independently
certified here. In every viscosity-uniform estimate the constants may
depend on the fixed period and on fixed cutoff and weight parameters.
In particular they are independent of the data, the end time and the
Fourier indices. Existence times for the local restarts may depend
on the smooth physical solution and on \(\nu\).

\begin{enumerate}
\item \emph{Fixed coordinates.}
Use the physical compatibility and elliptic recovery in
\Crefp{Section 5, Lemma 17.6 and Lemmas 19.6--19.7}.
On \(0<\nu L^2\le2\) use \Crefp{Propositions 18.1 and 19.8}
and the estimates of Lemmas 18.2--18.4 and 19.1--19.5 at weight
\(s_{\rm wt}=1/2\) for the flat, causal solution with solenoidal
no-slip \(H^2\) data or zero data with ordinary velocity forcing.
These include the spatial bounds retained in \Mrefp{(11)--(24)}
as specified in Section~\ref{sec:modal}. The time rate is at most
a sufficiently small constant times \(\sqrt{\nu L}\).
The compatibility assertion concerns the full initial potentials.
The unrestricted moments in Appendix~\ref{app:endpoint} enter only
through a scalar Dirichlet comparison.

\item \emph{Stationary scalar equations.}
For the same low frequencies and shifts, use
\Crefp{Lemma 13.2 and Corollary 13.5} at \(N=0\).
At \(N\ge1\) the Dirichlet estimates, the slope layer and the coupled
source estimate used here are \Crefp{Lemmas 14.1--14.5, 14.7, 14.12,
14.14 and 14.15}, including the dual test in Lemma 14.2, the localized
bounds of Lemma 14.4, and the scaled estimate in the proof of Lemma 14.14.
In the latter estimate we retain the factor
\((R+r)R^{-2/3}\gtrsim r^{1/3}\) used in \eqref{eq:stat2}.
We also use the rescaling in Step~1 of the proof of \Crefp{Lemma 14.13}
and the whole-line Dirichlet comparison in Steps~1--4 of the proof of
\Crefp{Lemma 17.2}. For a truncated impulse \(f_0\) we use that comparison
only up to the weighted Dirichlet bounds. The initial slope
\((T_D^{-1}f_0)'(1)\) need not vanish.
The slope estimate (14.12) is used only when \(P(\nu/L)^{1/3}\le1\).
All additional sources to which the strong part of \eqref{eq:cost} is
applied have zero wall trace. The weighted derivative, endpoint bands
and single-time tail in Section~\ref{sec:late} are derived in this paper.

\item \emph{Moving coefficients.}
Use the projection and pressure bounds in \Crefp{Lemmas 20.8--20.9},
the high-frequency result \Crefp{Proposition 21.1} for \(\nu L^2>2\),
and \Crefp{Lemmas 22.2--22.4} on the low frequencies for the small
regular reference map. The only time-dependent map put into this last
result is \((\eta_g,\alpha_g)\), starting at zero. The actual map retains
the small coefficient and angular derivative bounds of Section~\ref{sec:graph}.
Use the embeddings, identities and disk estimates in
\Crefp{Lemmas 20.1, 23.1--23.3, 23.7--23.8 and (23.7)--(23.10)}.
In using Lemma 23.7 we need just the product estimate for \(\Div R_3\).

\item \emph{Mean and displacement.}
Use the weighted heat and Stokes estimates of \Mrefp{Lemma 8} with
\(\mu\ge1\), and the scalar zero-damping estimate with weight
\(\sqrt r\). Use the linear coordinate inverse of \Crefp{Proposition C.1}
in \eqref{eq:inverse}, the large-damping solenoidal estimate of
\Mrefp{Lemma 9} and the interpolation in its proof, (43). The inverse
for an existing energy solution requires the time traces and weighted
second time derivative in \Crefp{Proposition C.1}. For the full map
these follow by the argument of \Mrefp{Lemma 10 and Section 8},
and for the damped part by construction with zero initial sources.
Subtracting the two supplies them for the regular part.
The rotation multiplier commutes with these linear problems.

\item \emph{Starting and continuing the solution.}
Use the local solution, uniqueness, positive-time smoothing and restart
in \Crefp{Appendix D, in particular Lemmas D.9--D.10}, the local map
construction of \Crefp{Proposition C.10} and the trace and approximation
arguments of \Crefp{Lemmas C.8 and C.11} in the finite-energy continuation
form of \Mrefp{Lemma 10 and Section 8}. The latter step allows a finite
full map energy at fixed \(\nu\) with small coefficient suprema.
Section~\ref{sec:finish} verifies these conditions before using it.
\end{enumerate}

The conditional conclusion concerns general data in \eqref{eq:data} only.
The factor \(C\nu^{-5/6}\Db^2\) in \eqref{eq:Dclose} gives a relative
cost of order \(\nu^{-1/6}\) at size \(\nu^{2/3}\). In particular the
time localization of the homogeneous motion cannot be assigned to
a forced radial response by the argument of Lemma~\ref{lem:late}.
The present implication proves neither stability at that larger radius
nor sharpness. It also leaves the dependence of
\(I_\nu^0\) on viscosity intact.
\appendix
\section{A scalar estimate in physical measure}\label{app:scalar}

We supply the unweighted estimate used in \eqref{eq:scalphys}. It avoids any
extrapolation to a different weight in a stated resolvent theorem. Write
\(\|\cdot\|_0=\|\cdot\|_{L^2(r\,dr)}\). Let \(H\) be the positive Dirichlet
realization of \(-\partial_r^2-r^{-1}\partial_r+V\) on the regular branch,
with real potential \(V\ge L^2\) as in \(\mathcal H_o\) or \(-\mathcal B_0\).
Set \(y_*=\omega+\ell W\). For \(0\le b\le c\sqrt{\nu L}\), the solution of
\[
 (\nu H-b+i y_*)u=g
\]
satisfies
\begin{equation}\label{eq:physicalres}
 \sqrt{\nu L}\|u\|_0+\nu^{1/3}L^{2/3}\|r^{2/3}u\|_0+
 \nu\|Hu\|_0+\|y_*u\|_0\lesssim\|g\|_0 .
\end{equation}
Here and in this appendix \(L\ge2\pi/L_z\), with \(\nu_0\) chosen small.

First put \(b=0\) and take \(R\) to be the square root of
\(1+\omega/\ell\) clipped to \([0,1]\) before taking the root. Let
\[
 d_0=(\nu/L)^{1/4},\qquad
 d_1=\begin{cases}d_0,&R\le d_0,\\(\nu/(LR))^{1/3},&R>d_0,\end{cases}
 \qquad \Gamma=\nu/d_1^2 .
\]
One has \(|y_*|\gtrsim\Gamma\) outside \(|r-R|<d_1\) and
\(\Gamma\ge\sqrt{\nu L}\). Write \(U=\|u\|_0\), \(G=\|g\|_0\) and
\(D_1=\|u'\|_0\). The real part gives \(\nu D_1^2\le GU\).
At a point \(r\), integration from the wall gives \(r|u(r)|^2\le2UD_1\).
Hence the inner strip has squared mass at most \(4d_1UD_1\).
For the complement use the imaginary part with the test \(\chi u\), where
\(\chi\) equals \(\sgn y_*\) off the strip, has the same sign as \(y_*\)
everywhere and \(|\chi'|\lesssim d_1^{-1}\). If the zero is exterior take a
constant sign. Integration by parts gives
\[
 \Gamma U^2\lesssim GU+\nu d_1^{-1}D_1U+\Gamma d_1 UD_1 .
\]
Since \(\Gamma d_1^2=\nu\), Young's inequality yields \(\Gamma U\lesssim G\).
This proves the same estimate at \(b>0\) by absorption, and
\(D_1\lesssim G/\sqrt{\nu\Gamma}\).

Next test the shifted equation with \(y_*u\) in the imaginary part. With
\(Y_*=\|y_*u\|_0\),
\[
 Y_*^2\le GY_*+2\nu L D_1\|ru\|_0,\qquad
 \|ru\|_0\le RU+L^{-1/2}Y_*^{1/2}U^{1/2}.
\]
The latter follows from \(r^2\le R^2+|y_*|/L\).
Use \(\sqrt\nu LR\le\Gamma^{3/2}\) and \(\sqrt{\nu L}\le\Gamma\) to
bound the last two contributions by \(C(G^2+G^{3/2}Y_*^{1/2})\).
Thus \(Y_*+\nu\|Hu\|_0\lesssim G\). Finally
\[
 \nu^{1/3}L^{2/3}r^{2/3}
 \lesssim \Gamma+(\nu L)^{1/3}|y_*|^{1/3}
 \lesssim \Gamma+|y_*| .
\]
This proves \eqref{eq:physicalres}. The argument uses only the scalar form
and real Lipschitz multipliers, justified first on the form domain and then
by the equation in \(L^2\).

At \(b=0\) the causal zero-data solution with compactly supported source has a
square integrable extension by zero to negative time by the positive gap of
\(\nu H\). Plancherel gives the space-time bound. For \(b>0\) the extra
source \(bu\) is a contraction on \(L^2_\tau L^2(r\,dr)\) by the first
term of \eqref{eq:physicalres}. Uniqueness on finite intervals identifies
the resulting solution with the exponentially conjugated solution.
Density removes the time restriction on the source. Substituting
\([\sqrt r g_*]\lesssim\sqrt\nu E\) gives \eqref{eq:scalphys}.
\section{Late radial velocity at angular frequency zero}\label{app:zero}

We prove \eqref{eq:Tzero}. Throughout this appendix \(N=0\) and
\(L\le\nu^{-1/8}\). Swirl has no effect on the homogeneous meridional
equations. Put \(v_*=i\psi,\ \ell V_3=-(\psi'+\psi/r)\) and
\[
 B_0=\partial_r^2+r^{-1}\partial_r-r^{-2}-L^2,\quad
 w=B_0\psi,\quad k_0=(r^{-2}+L^2)^{1/2},\quad
 D_0=(\partial_r,k_0),\quad \Lambda=1+Lr .
\]
Use \(Q_0=L^2(r^2dr)\), \(J_0(f)=\|\sqrt\Lambda D_0 f\|_{Q_0}\),
and denote the Dirichlet inverse by \(B_{0,D}^{-1}\).
For initial velocity \(g\) the equations and bounds are
\[
 (\partial_\tau+i\ell W-\nu B_0)w=0,\quad
 w_0=-\ell g_3'-L^2\psi(0),\quad
 \|w_0\|_{L^2(rdr)}+L^{-1}\|D_0w_0\|_{L^2(rdr)}\lesssim E .
\]
The last bound uses \(g_3'/r\) in the Cartesian Hessian and
\(\psi(0)/r\) in the horizontal gradient. No trace is imposed on \(w_0\).

\ssect{Dirichlet comparison}
Use \(s=1/2,\ a=-1/2\) in the notation of \Crefp{Sections 13 and 18}.
The solution splits into the Dirichlet evolution \(w_D\) from \(w_0\)
and a wall correction. The initial slope moment vanishes by no slip.
By Step 2 of \Crefp{Lemma 18.2}, the \(L^2\) norm of the weighted slope
of \(B_{0,D}^{-1}w_D\), multiplied by \(\sqrt L\), is at most \(CE\).
The unit-slope bound of Step 1 in \Crefp{Corollary 13.5} therefore gives
for the correction, measured in \(\sqrt L L^2_b J_0\) after inversion,
\[
 C\sup_\omega
 \left(\frac{1+L}{1+L+(L/\nu)^{1/3}+\sqrt{|\omega|/\nu}}\right)^{1/2}E
 \lesssim\nu^{1/6}L^{1/3}E .
\]
For a Dirichlet solution \(w_D\) with extra source \(f_1'+f_0\) one has
\begin{equation}\label{eq:dir0}
 \sqrt L\|J_0(B_{0,D}^{-1}w_D)\|_{L_b^2}
 \lesssim\|w_D(0)\|_{Q_0}+\nu^{-1/2}\|f_1\|_{L_b^2 Q_0}
                  +\|f_0\|_{L_b^1 Q_0}.
\end{equation}
Indeed \(H=-f_1/\ell\) in \Crefp{Lemma 13.2}. For the initial term extend
to negative times by reversing diffusion. The cost of the resulting force
is \(O(\sqrt\nu\|w_D(0)\|_{Q_0})\) by Step 1 of \Crefp{Lemma 18.2}.
This argument for the Dirichlet solution uses no moment compatibility.
Plancherel gives the first two terms, and translation and Minkowski give
the last one.

\ssect{Cutoffs and residual}
Set \(\alpha=\nu^{1/12}\) and take a smooth cutoff \(\chi\) vanishing on
\(r\le\alpha\) and \(1-r\le\alpha/(1+L)\), equal to one beyond twice
each width and with first derivatives bounded by the respective reciprocal
widths times an absolute constant. Set
\[
 T_c=(\nu L^2\alpha^2)^{-1/3},\qquad
 A=\chi w_0\exp(-\nu\ell^2(W')^2\tau^3/3),\qquad w^a=e^{-i\ell W\tau}A .
\]
The discarded initial norm in \(Q_0\) is \(O(\sqrt\alpha E)\).
At zero this uses the extra factor \(r\) in the measure. Near the wall
\(\sup|w_0|\lesssim\sqrt L E\) by the interval trace estimate.
Since \(bT_c\lesssim1\), differentiation gives
\[
 e^{b\tau}\big(\|A\|_{Q_0}+\sqrt\alpha\, L^{-1}\|D_0 A\|_{Q_0}\big)
 \lesssim E\exp(-c(\tau/T_c)^3).
\]
For the damping derivative trade \(C/r\) against weaker cubic decay.
Direct substitution leaves
\[
 -\nu e^{-i\ell W\tau}B_0A+
 i\nu\ell\tau e^{-i\ell W\tau}
    \{2W'A'+(W''+W'/r)A\}.
\]
Write \(B_0 A=(A'+A/r)'-L^2A\) and commute one derivative through the
phase, retaining the term in \(W'\). By \eqref{eq:dir0}, the comparison
of \(w_D\) and \(w^a\) costs at most
\[
 CE\big(\sqrt\alpha+\sqrt\nu L\alpha^{-1/2}\sqrt{T_c}
 +\nu L^2 T_c+\nu L^2\alpha^{-1/2}T_c^2\big).
\]
The four powers of \(\nu\) are at least \(1/24,13/72,4/9,7/72\),
respectively. The wall correction costs at most \(C\nu^{1/8}E\).
The argument with only a first derivative of \(A\) follows by density
in the indicated weighted norms.

\ssect{The explicit term}
For \(d_0=\sqrt{r\Lambda}\) the ratio
\(|(\log d_0)'|/k_0\) is uniformly less than one. Conjugating the real
Dirichlet form by \(d_0\) in \(L^2(r\,dr)\) thus bounds
\(J_0(B_{0,D}^{-1}w^a)\) by a constant times the supremum of
\(\left|\int r^2\Lambda w^a\bar f\,dr\right|\) over \(J_0(f)\le1\),
\(f(1)=0\). Integrate once by parts in the phase using \(W'=-2r\).
The resulting bound is
\[
 \frac C{L\tau}\left(
 \sup_{r\ge\alpha}\frac{\sqrt\Lambda}{r}\|A\|_{Q_0}+
 \sup_{r\ge\alpha}\frac{\sqrt\Lambda}{r k_0}\|A'\|_{Q_0}\right).
\]
Retaining \((1+L\alpha)^{-1/2}\) in the second supremum yields
\[
 \sqrt L e^{b\tau}J_0(B_{0,D}^{-1}w^a)
 \lesssim \frac E\tau
 \left(\frac{1+\sqrt{L\alpha}}{\sqrt L\,\alpha}
       +\frac{\sqrt L}{\sqrt{\alpha(1+L\alpha)}}\right)
 \lesssim\frac E{\tau\alpha}.
\]
Integration for \(\tau\ge T_*\) saves \(T_*^{-1/2}/\alpha=\nu^{1/24}\).
Finally \(\sup_r\sqrt r\,\Lambda|\psi|\lesssim J_0(\psi)\) by integrating
\((r\Lambda^2|\psi|^2)'\) from the wall. This proves \eqref{eq:Tzero}.
\section{Mass on the two endpoint bands}\label{app:endpoint}

Here we prove \eqref{eq:Sa} and \eqref{eq:Sw} for the rectangle of
Lemma~\ref{lem:obs}. We give the details of the cutoffs because an
arbitrary cut of the poloidal datum need not have zero wall moment.

\subsection{The scalar system and the data}

Put \(T=T_p,\ S_o=T+4L^2r\kappa^{-2}\partial_r\), \(c_1=4n^2/\kappa^2\)
and \(Q=-\gamma+i(\omega+\ell W)\). Use \(0\le\gamma\le c\sqrt{\nu L}\),
in particular \(\gamma=b\) for the bands. Use the transform
\(\int_0^\infty e^{(\gamma-i\omega)\tau}f(\tau)\dtau\).
Suppress hats and write \(w=T\Phi,\ o=u/\kappa\), with \(u\) as in
Section~\ref{sec:modal}. The transformed homogeneous equations from
\Crefp{(14.7)} are
\begin{equation}\label{eq:syst}
\begin{aligned}
 (Q-\nu T)w+i\ell c_1\Phi+2\nu n\ell T o &=w_0,\\
 (Q-\nu S_o)o+2in\Phi/\kappa^2-2\nu n\ell w/\kappa^4 &=o_0,\\
 \Phi(1)=\Phi'(1)=o(1)&=0 .
\end{aligned}
\end{equation}
The first equation has been multiplied by \(-1\) relative to the stationary
forcing convention there. Write \(J_*(v)=|\sqrt\kappa D_k v|\) as before.
For the clamped problem, a rough right side \((g_1'+g_2,\chi)\) and an
additional pair \((g_0,\chi_0)\) of zero wall trace give, by
\Crefp{Lemma 14.15, (14.13)},
\begin{equation}\label{eq:cost}
\begin{aligned}
 &\sqrt L J_*(\Phi)+(\nu L)^{1/4}|w|+\sqrt\nu |k_r w|
   +\nu^{5/6}L^{2/3}|w'|+\sqrt\nu L|\kappa^2D_k o|\\
 &\qquad\lesssim \nu^{-1/2}|(g_1,g_2/k_r,Lr\kappa\chi)|
       +\frac{J_*(g_0)}{N\sqrt L}
       +\frac{\sqrt L}N|\kappa^{5/2}D_k\chi_0| .
\end{aligned}
\end{equation}
All norms without a displayed measure here are in \(dr\).

For initial velocity \(g\) of unit modal \(H^2\) norm let
\(\zeta=\partial_1g_2-\partial_2g_1\). One has
\begin{align*}
 o_0&=(\ell r g_\theta-ng_3)/\kappa^2 ,\\
 w_0&=-ir(\Delta_\ell g)_r+2n\ell o_0
     =-\ell r g_3'-n\zeta+iL^2r g_r+2n\ell o_0 .
\end{align*}
Here \(\Delta_\ell\) is the vector Laplacian at axial frequency \(\ell\).
The last equality uses \(\Div g=0\). The data satisfy
\begin{align}
 |w_0|+|\kappa^2D_k o_0|+P^{-1}\|D_k w_0\|_{L^2(r\,dr)}
 +P^{-1/2}\sup_{r\ge1/2}|w_0(r)|&\lesssim1,\label{eq:auxdata}\\
 |w_0|_{r\le x}+NL|o_0|_{r\le x}&\lesssim\sqrt x
 \qquad(0<x\le1).\label{eq:initialnear}
\end{align}
Indeed \Crefp{Lemma 17.6} bounds \(|w_0|+|r\kappa S_o o_0|\).
For \(u_0=\kappa o_0\), Step 1 of \Crefp{Lemma 19.2} controls
\(|r k_r D_k u_0|\) by the latter norm. This bounds
\(|\kappa^2D_k o_0|\) since \(|\kappa'|\le k_r\kappa\).
In the first-order formula for \(w_0\), the \(D_k\) norm of \(\zeta\) in
physical measure is bounded by its \(H^1\) norm with axial frequency
included. Differentiating \(r g_3'\) and \(r g_r\) costs the corresponding
radial derivative and at most \(1+P\) times the undifferentiated factor
without \(r\). The toroidal term costs \(NL/N^2\lesssim P\). This proves
the derivative estimate, and the interval trace inequality gives the
outer supremum. For \eqref{eq:initialnear} use the formula with the
Laplacian and \(NL|o_0(r)|\lesssim L^2r|g_\theta(r)|+L|g_3(r)|\).
The latter scalar has \(N\ge1\), so that
\(\|Lg_3/r\|_{L^2(r\,dr)}\lesssim1\).

\subsection{Estimates for particular solutions on a bounded band}

Write \(\Psi=T_D^{-1}f\) for the regular Dirichlet inverse applied to
a trial poloidal vorticity \(f\). A trial toroidal field is denoted by \(z\).
In addition to the scalar residuals \((Q-\nu T)f-w_0\) and
\((Q-\nu S_o)z-o_0\), the cost of reinserting the two fields, after making
the slope of \(\Psi\) zero, is bounded by
\begin{equation}\label{eq:rein}
 \sqrt L J_*(\Psi)+\sqrt\nu NL^2|r f/\kappa^3|
       +\sqrt\nu NL |D_k z| .
\end{equation}
This includes observation of the trial potential itself. Indeed the two
sources involving \(\Psi\) vanish at the wall and use the last two terms
of \eqref{eq:cost}, with
\(|c_1|+|c_1'|/k_r\lesssim1\). The viscous terms use the rough norm since
\(|1/r-2L^2r/\kappa^2|\le k_r\). Also \(NL^2r/\kappa^3\lesssim k_r\).

Put \(\eta=(\nu/L)^{1/3}\) and \(A_b=P+\eta^{-1}+\sqrt{|\omega|/\nu}\).
For \(|\omega|\le C_0L\) there is a solution \(u_b\) of
\((Q-\nu T)u_b=0\) with \((T_D^{-1}u_b)'(1)=1\), and
\begin{equation}\label{eq:unit}
 \sqrt L J_*(T_D^{-1}u_b)+\sqrt\nu NL^2|ru_b/\kappa^3|
 \lesssim\sqrt L\big(\sqrt{P/A_b}+(\nu/L)^{1/4}\big).
\end{equation}
Steps 1--3 of \Crefp{Lemma 14.4} give the first term and
\(|u_b|\lesssim\sqrt{A_b}\), with exponentially small mass on the inner
half. On the outer half \(NL^2r/\kappa^3\lesssim1\). Since
\(P\lesssim\sqrt{L/\nu}\) in the rectangle, \(\sqrt{\nu A_b}\)
has the required bound. Thus we subtract \(m u_b\), with
\(m=(T_D^{-1}f)'(1)\), paying \eqref{eq:unit} times \(|m|\).

\ssect{Poloidal impulses}
For arbitrary \(f_0\in L^2(dr)\) as first right side in \eqref{eq:syst},
with second right side zero, the cost in \(L_\omega^2\) of
\(\sqrt L J_*(\Phi)\) on the band is \(O(|f_0|)\).
To see this, evolve the scalar Dirichlet equation from \(f_0\) for
positive time and match to reversed diffusion for negative time.
As in Steps 1--4 of \Crefp{Lemma 17.2}, the negative-time forcing in
the forward equation is \(-2\nu T w_D\). Its rough norm before multiplication
by \(\nu^{-1/2}\) is \(O(\sqrt\nu |f_0|)\) by the dissipation estimate.
The values match at zero, so there is no delta in this whole-line comparison.
Applying \Crefp{Lemmas 14.1--14.3} and Plancherel gives
\[
 \left\|e^{\gamma\tau}\left(\sqrt\nu|D_k w_D|
       +\sqrt L J_*(T_D^{-1}w_D)+\sqrt L\,|(T_D^{-1}w_D)'(1)|\right)
 \right\|_{L^2(\R)}\lesssim |f_0| .
\]
The stationary slope weight \(B\) there is at least \(\sqrt L\).
The proof up to this inequality uses only the Dirichlet problem, by density
from smooth Dirichlet data. Restrict to positive times \emph{before}
transforming again. The source is now \(f_0\), and these three \(L^2\)
bounds persist. Apply \eqref{eq:unit} to remove the slope on the band and
then \eqref{eq:rein} and \eqref{eq:cost}. No fractional time regularity
of the zero extension of a nonzero initial slope is used. The construction
estimates a stationary comparison on the band only.

\ssect{Toroidal impulses}
We record the scalar estimate needed for the second right side. For a
Dirichlet scalar \((Q-\nu S_o)z=g_1'+g_2\), put \(D=|D_k z|,\ U=|z|\)
and \(G=|(g_1,g_2/k_r)|\). Then
\begin{equation}\label{eq:torrough}
 \nu(D+d_1^{-1}U)\lesssim G ,
\end{equation}
where \(d_1\) is as in Appendix~\ref{app:scalar}.
The drift coefficient in \(S_o\) divided by \(2k_r\) is
\((1/2+L^2r^2/\kappa^2)/\kappa\le1/\sqrt2\).
The real part therefore gives \(c\nu D^2\le GD+\gamma U^2\) up to a
constant. The sign test in Appendix~\ref{app:scalar} uses
\(\sup|z|^2\le2UD\) and gives
\[
 \nu d_1^{-2}U^2\lesssim
 \nu d_1^{-1}DU+\nu D^2+G(D+d_1^{-1}U).
\]
Young's inequality and absorption of \(\gamma U^2\) give
\eqref{eq:torrough}. The closed form on the completion for \(D\)
is coercive before the shift, and the embedding into \(L^2(dr)\) is
compact by \(k_r\ge1/r\) and interval compactness off the axis.
Consequently the same matched construction as above applies. Indeed
\eqref{eq:torrough} excludes eigenvalues up to twice the chosen shift,
so the analytic Dirichlet semigroup has the required decay at fixed
parameters. Cutting off the negative branch at distance \(R\) adds a
rough error at most \(C|z(0)|/(L\sqrt R)\) by the energy estimate.
The conclusion after restriction is
\(\sqrt\nu\|D_k\widehat z\|_{L^2_{\omega,r}}\lesssim |z(0)|\) for the
unforced scalar evolution. By \eqref{eq:rein} a toroidal impulse \(o_0\)
costs \(CNL|o_0|\) in the poloidal observation.
For a Dirichlet trial \(z=f/Q\) from a part \(f\) of the datum, remove its
residual by solving \((Q-\nu S_o)z_c=\nu S_o z\).
By \eqref{eq:torrough}, \(|D_k z_c|\lesssim |D_k z|\), so its full cost
is \(C\sqrt\nu NL|D_k z|\). This correction is important because a
derivative in the toroidal source is not allowed by the rough term
of \eqref{eq:cost}.

\ssect{Elliptic observation and moment}
By Step 1 in \Crefp{Lemma 14.2},
\[
 J_*(T_D^{-1}f)\lesssim
 \sup_{J_*(v)\le1,\ v(1)=0}\left|\int_0^1\kappa f\bar v\,dr\right|.
\]
A trace estimate on a radial interval of length \(c/k_r\) gives
\(|\kappa v|\lesssim\sqrt r\), using the zero extension at the wall.
Wall integration gives \(|\kappa v|\lesssim\sqrt{P(1-r)}\) on the outer
half. Take \(\chi\) supported on \(1-r\le c/P\), equal to one at the wall,
with \(|\chi'|\lesssim P\). Integrating \(T\Psi=f\) against \(\chi\)
and using \(k_r\asymp\kappa\asymp P\) there yields
\begin{equation}\label{eq:moment1}
 |\Psi'(1)|\lesssim J_*(\Psi)+\left|\int_0^1\chi f\,dr\right|.
\end{equation}

\subsection{The band at the axis}

The norm of \(F_*\) on a band in \(\xi\) is the norm of
\(\sqrt L J_*(\widehat\Phi)\) on its image in \(\omega\).
It suffices to treat small \(q\) since \(\|F_*\|_2\lesssim1\).
On \(|\omega+\ell|\le C_0Lq^2\) cut off both data on \(r\le C_2 q\),
where \(C_2\) is large and fixed. Smooth the cutoffs up to \(2C_2q\)
with derivative bounded by \(C/q\). By \eqref{eq:initialnear}
the impulses removed cost \(C\sqrt q\).
On the remaining support, \(|Q|\gtrsim Lr^2,\ |Q'/Q|\lesssim1/r\).
Denote the remaining poloidal datum by \(f\) and use \(w^a=f/Q\).
The elliptic test and \eqref{eq:initialnear} give
\[
 J_*(T_D^{-1}w^a)
 \lesssim L^{-1}\sum_{x\gtrsim q}\int_{r\sim x}r^{-3/2}|f|\,dr
 \lesssim L^{-1}\sum_{x\gtrsim q}x^{-1/2}
 \lesssim L^{-1}q^{-1/2},
\]
where the radii are dyadic. The slope has the same bound by
\eqref{eq:moment1}. After correction by \eqref{eq:unit}, the observation
cost integrated in frequency is at most \(C\sqrt q\), since the square root
of the bandwidth is \(O(\sqrt L q)\).

Write \(\nu T w^a\) in divergence form with lower terms. By
\eqref{eq:cost} and \eqref{eq:rein}, the remaining cost is bounded by
\[
 C\sqrt{L}q\sqrt\nu\, |D_k w^a|
 \lesssim \sqrt{\nu/L}\,P q^{-3/2}\le\sqrt q.
\]
Here \eqref{eq:auxdata} loses \(q^{-1/2}\) in changing \(r\,dr\) to \(dr\),
and \(q^2\ge\sqrt{\nu/L}\,P\). For the remaining toroidal datum \(f_o\),
the scalar correction above gives the bound
\[
 C\sqrt L q\sqrt\nu\, NL |D_k(f_o/Q)|
 \lesssim \frac{\sqrt{\nu L}}{Nq}\lesssim\sqrt q .
\]
Indeed \(|D_k o_0|\lesssim N^{-2}\) and \(q\ge(\nu L)^{1/4}\)
with \(\nu L\le1\). This proves \eqref{eq:Sa}.

\subsection{The band at the wall}

The band in \eqref{eq:Sw} admits \(q\ge\nu^{1/3}\), while the argument
below needs \(q\ge\eta=(\nu/L)^{1/3}\). Since \(L=|\ell|\ge2\pi/L_z\),
\[
 \widetilde q=\max(q,\eta),\qquad
 1\le\widetilde q/q\le\max\{1,(L_z/(2\pi))^{1/3}\}.
\]
The norm on \(|\omega|\le C_0Lq\) is bounded by the norm on the enlarged
band \(|\omega|\le C_0L\widetilde q\), and
\(\sqrt{P\widetilde q}\lesssim_{L_z}\sqrt{Pq}\). If \(P\widetilde q\)
is not small the global bound suffices. Otherwise write \(q\) for
\(\widetilde q\) below. Throughout the rectangle \(P\eta\lesssim1\).
Remove both data on \(r\le C_2q\) and \(1-r\le C_2q\) with the same
cutoff convention. The axis costs \(C\sqrt q\). The wall poloidal impulse
costs \(C\sqrt{Pq}\) by \eqref{eq:auxdata}, and the toroidal one costs
\(CNLq/P^2\lesssim q\) by its zero trace and the same estimate.

Split the remaining poloidal datum by a fixed smooth partition into
\(r\le3/4\) and \(r\ge1/2\). For the inner part \(f\), \(|Q|\gtrsim L\).
The trial \(f/Q\) has potential and slope bounded by \(C/L\).
The rough contribution after multiplication by the square root of the
bandwidth is at most \(C\sqrt{\nu/L}\,P\), using the conversion
\(q^{-1/2}\) from physical measure. This is \(O(\sqrt{Pq})\) because
\((\nu/L)P\lesssim q\).

For the outer part \(f\) put \(y=1-r\). On its support \(|Q|\gtrsim Ly\).
Use the wall test up to \(y=1/P\) and Cauchy--Schwarz thereafter to get
\[
 J_*(T_D^{-1}(f/Q))\lesssim
 \frac1L\left(\int_0^{1/P}P y^{-1/2}\,dy+
       \left(\int_{1/P}^1 y^{-2}\,dy\right)^{1/2}\right)
 \lesssim\sqrt P/L .
\]
Equation \eqref{eq:moment1} allows an extra
\(1+\log^+(1/(Pq))\) on the slope. In \eqref{eq:unit} this is absorbed
by \(\sqrt{P\eta}+(\nu/L)^{1/4}\) since \(q\ge\eta,\ P\ge1\).
The rough cost at one frequency is bounded by
\[
 \frac{C\sqrt\nu}{L}\left(\frac Pq+\frac{\sqrt P}{q^{3/2}}\right)
 \lesssim\sqrt{P/L}.
\]
The first summand uses the derivative bound in \eqref{eq:auxdata}.
The second uses the wall supremum for derivatives of the cutoff and
the reciprocal denominator. Both estimates follow from \(q\ge\eta\)
and \(P\eta\lesssim1\). Multiplication by \(\sqrt{Lq}\) gives the
desired power. Finally the remaining toroidal datum satisfies
\(|D_k(f_o/Q)|\lesssim (LqN^2)^{-1}\) by \(k_r\ge1/r\) and the wall
Hardy inequality for \(o_0/(1-r)\). Its integrated cost is
\(C\sqrt{\nu Lq}/(Nq)\lesssim\sqrt{Pq}\) since \(P\ge L\) and
\(q\ge\nu^{1/3}\). This proves \eqref{eq:Sw}.
\section{A differentiated estimate on the bounded frequency band}\label{app:commute}

We prove the two derivative estimates of Lemma~\ref{lem:obs}. Use the
rectangle of that lemma, unit data, \(\gamma=b\) and \(|\omega|\le C_0 L\),
with \(C_0\) fixed. All bounds in this appendix are uniform there. In
particular \(P\eta\le1\) for \(\nu_0\) small, with \(\eta=(\nu/L)^{1/3}\).
Write \(\langle f\rangle\) for the \(L^2(d\omega\,dr)\) norm on this band.
Use \eqref{eq:syst} and the notation of Appendix~\ref{app:endpoint}.

\subsection{Bounds on a wall collar}

By \Crefp{Lemma 19.4 and the dissipation in the proof of Lemma 19.5},
with \(\rho_*=\min(1,P(1-r))\), one has
\begin{equation}\label{eq:dbase}
\begin{aligned}
 &\sqrt L\|J_*(\Phi)\|_{L_\omega^2}
 +(\nu L)^{1/4}\langle w\rangle+
 \sqrt\nu\langle k_r w\rangle+
 \nu^{5/6}L^{2/3}\langle w'\rangle\\
 &\hspace{25mm}
 +\sqrt\nu\langle\rho_* w'\rangle+
 \sqrt\nu L\langle\kappa^2D_k o\rangle\lesssim1.
\end{aligned}
\end{equation}
For the penultimate term apply the dissipation to \((\rho_*w)'\)
and use \(|\rho_*'|\le k_r\). Put \(x=1-r\),
\(I_0=\{x\le2\eta\}\), \(I=\{\eta\le x\le2\eta\}\).
We also need
\begin{equation}\label{eq:wallstrip}
\begin{aligned}
 &\sqrt\nu\big(\langle\mathbf1_{x\ge\eta}w'\rangle+
              \eta^{-1}\langle\mathbf1_I w\rangle\big)\\
 &\hspace{12mm}
 +\nu^{-1/2} L\langle\mathbf1_{I_0}x^2w\rangle+
 \sqrt\nu\|w(1)\|_{L^2_\omega}\lesssim1 .
\end{aligned}
\end{equation}
In the first equation of \eqref{eq:syst} put both couplings on the right.
Write \(w=w_D-m_b u_b\), with \(w_D\) the Dirichlet solution for these
sources and the initial impulse, and \(m_b=(T_D^{-1}w_D)'(1)\).
We claim
\[
 \sqrt\nu\langle D_k w_D\rangle+\sqrt L\|m_b\|_{L_\omega^2}\lesssim1 .
\]
For \(w_0\) this is the matched Dirichlet estimate in
Appendix~\ref{app:endpoint}. For the toroidal source use
\Crefp{Lemmas 14.1 and 14.3} with rough cost
\(C\sqrt\nu NL\langle D_k o\rangle\lesssim1\).
For the curvature source divide by \(L\), conjugating if necessary, and
apply \Crefp{Lemma 14.7, (14.11)} with scalar forcing a constant of
modulus one times \(c_1\Phi\). The source vanishes at the wall.
Rescaling as in Step 1 of \Crefp{Lemma 14.13} gives for this part \(w_c\)
\[
 \sqrt{\nu/L}\,|\sqrt\kappa D_k w_c|\lesssim J_*(\Phi).
\]
Indeed the rescaled \(w\) is \(R^2w_c(R\cdot)\), the diffusion parameter
is \((\nu/L)R^{-4}\) and both derivative norms acquire the common
factor \(R^{1/2}\) after cancellation. Use the fixed-sign estimate
following (14.11) if \(|1+\omega/\ell|>2\). Equation (14.12) there
bounds its slope by \(CJ_*(\Phi)/P\) since \(P\eta\le1\).
Now apply \eqref{eq:dbase}.

The Dirichlet part of \eqref{eq:wallstrip} follows by the wall Hardy
inequality and \(L\eta^3=\nu\). For the correction the proof of
\Crefp{Lemma 14.4, (14.6)} gives
\[
 |u_b(1)|\lesssim A_b,\qquad
 |\mathbf1_{x\ge y}u_b|\lesssim A_b^{1/2}e^{-c A_b y},\qquad
 |\mathbf1_{x\ge\eta}u_b'|\lesssim A_b^{3/2}e^{-c A_b\eta}.
\]
For the second bound let \(U_b(1)=1\) and \(V_b=T_D^{-1}U_b\) as in
that proof, so \(u_b=U_b/V_b'(1)\) and \(|V_b'(1)|\gtrsim A_b^{-1}\).
On \(r\ge1/2\) use \(dr\le2r\,dr\) in (14.6) of \cite{C}.
On the inner half take the cutoff \(\chi\) in Step~2 there.
At weight \(s=1/2\) the measure \(r^{-2s}r\,dr\) is \(dr\), so
\(k_r\ge1\) gives
\[
 \|\chi U_b\|_{L^2(dr)}
 \le\|D_k(\chi U_b)\|_{L^2(dr)}
 \lesssim\|U_b\|_{L^2((1/2,3/4),r\,dr)}
 \lesssim A_b^{-1/2}e^{-cA_b}.
\]
Dividing by the slope gives the stated bound for \(0\le y\le1\),
with a possibly smaller \(c\). For the last use the real part with
a squared cutoff vanishing up to \(\eta/2\) and equal to one beyond
\(\eta\). Its cost is \(C(\eta^{-1}+\sqrt{b/\nu})\lesssim A_b\)
times the preceding mass bound. Since \(A_b\eta\ge1\),
\(|x^2 u_b|\lesssim A_b^{-3/2}\),
\(\sqrt\nu\,\eta^{-3/2}=\sqrt L\), and \(A_b\lesssim\sqrt{L/\nu}\)
on the band, multiplication by \(m_b\) proves \eqref{eq:wallstrip}.

\subsection{A derivative tangent to the boundary}

Set \(p_0(z)=z(1-z)\), \(Z=-(\omega+ib)/\ell\), and let \(\chi(x/\eta)\)
be a smooth cutoff equal to one for \(x\le\eta\) and zero for \(x\ge2\eta\).
Define
\begin{align}
 X&=\frac{rW}{2\ell}+\frac{3-Z}{2\ell}(r-1)\chi(x/\eta),&
 Y&=p_0(Z)\partial_\omega+X\partial_r,\notag\\
 a_c&=(W+Z-1)/\ell,& E_c&=YQ-a_c Q .\label{eq:XY}
\end{align}
The polynomial identity \(p_0(Z)-p_0(W)=(Z-W)(1-Z-W)\) implies
\[
 |E_c|\lesssim x\mathbf1_{I_0},\qquad
 -2X'(1)-a_c(1)=0,\qquad
 L(|X|/r+|X'|+|a_c|+|a_c'|)\lesssim1 .
\]
Derivatives two and three of \(X\) cost at most
\(C L^{-1}(1+\eta^{1-j}\mathbf1_I)\) for \(j=2,3\).
The wall adjustment in \(X\) gives the second identity, which controls
the highest derivative of the vorticity at the wall.

Let \(v=Yw+a_c w,\ z=Yo+a_c o,\ \Psi=T_D^{-1}v,\ \psi_e=\Psi-Y\Phi\).
The traces of \(Y\Phi\) and its first derivative vanish at one,
and \(z(1)=0\). We have
\begin{equation}\label{eq:psierr}
\begin{aligned}
 T\psi_e&=([Y,T]+a_cT)\Phi,\\
 J_*(\psi_e)&\lesssim L^{-1}J_*(\Phi),\\
 |\Psi'(1)|&\lesssim L^{-1}\big(1+(P\eta)^{-1/2}\big)J_*(\Phi).
\end{aligned}
\end{equation}
In fact with \(b_T=1/r-2L^2r/\kappa^2\),
\[
 [Y,T]=-2X'\partial_r^2+
 (X b_T'-X''-b_T X')\partial_r-X(k_r^2)' .
\]
In the elliptic test of Appendix~\ref{app:endpoint} integrate the
second-order term by parts once. Away from \(I\), the coefficients of
the derivatives of orders \(2,1,0\) are bounded by
\(CL^{-1}(1,k_r,k_r^2)\), respectively, and the leading coefficient
has derivative bounded by \(Ck_r/L\). Also \(|\kappa'|\le k_r\kappa\).
On \(I\) the extra term is bounded by
\(C(L\eta)^{-1}\int_I \kappa|\Phi'||f|\,dr\) for a zero-wall test \(f\).
Use \(\eta^{-1}\|f\|_{L^2(I)}\lesssim\|f'\|_{L^2(I_0)}\) and
\(\kappa\asymp P\) there. This proves the second line.
For the slope use \eqref{eq:moment1} on the same source, integrating its
highest term by parts with the collar cutoff. The boundary term vanishes
by \(\Phi'(1)=0\). The cutoff derivative has norm \(O(\sqrt P)\),
and \(\eta^{-1}\mathbf1_I\) has norm \(O(\eta^{-1/2})\).
Use \(|\Phi'|_{r\ge1/2}\lesssim P^{-1/2}J_*(\Phi)\) and
\(|\Phi|_{r\ge1/2}\lesssim P^{-3/2}J_*(\Phi)\) to get the last line.

\subsection{The rough terms of the differentiated equations}

For \(U=T,S_o\) put \(R_U=[Y,U]-U(a_c\,\cdot)\). Then
\begin{align}
 (Q-\nu U)(Y+a_c)f&=Y[(Q-\nu U)f]+\nu R_U f-E_c f,\label{eq:comm1}\\
 Y(Uf)&=U(Y+a_c)f+R_U f .\notag
\end{align}
For \(R_U=A_2\partial_r^2+A_1\partial_r+A_0\), the displayed commutator
and \eqref{eq:XY} give
\begin{align*}
 L|A_2|&\lesssim x\mathbf1_{x<\eta}+\mathbf1_{x\ge\eta},\\
 L(|A_1|+|A_2'|)&\lesssim k_r+\eta^{-1}\mathbf1_I,\\
 L(|A_0|+|A_1'|+|A_2''|)&\lesssim k_r^2+\eta^{-2}\mathbf1_I .
\end{align*}
Here \(A_2=-2X'-a_c\). The other coefficients follow by using the
drift \(b_U\) of \(U\), with
\(|\partial_r^j b_U|\lesssim r^{-1-j}\), \(0\le j\le2\).

Let \(\|\cdot\|_*\) be the infimum of \(|(g_1,g_2/k_r)|\)
over \(g_1'+g_2\) representing the argument. Equivalently it is the
dual norm for \(|D_k f|\) on the Dirichlet form domain, by extending
a functional from the range of \(D_k\).
Write
\[
 R_U f=\partial_r\{A_2 f'+(A_1-A_2')f\}+
               (A_0-A_1'+A_2'')f .
\]
The term with \(\eta^{-2}\mathbf1_I\) is estimated in the dual by
\(C\eta^{-1}|\mathbf1_I f|/L\) using the wall Hardy inequality.
The same test bounds \(\|E_c f\|_*\) by \(C|\mathbf1_{I_0}x^2f|\).
On \(x<\eta\) use \(x\le\rho_*\). On \(x\ge\eta\) use
\eqref{eq:wallstrip}. For \(o\), which vanishes at the wall, use
\(\eta^{-1}|\mathbf1_I o|\lesssim|\mathbf1_{I_0} o'|\).
Consequently
\begin{equation}\label{eq:costcomm}
 \nu^{-1/2}\left\|\|\nu R_T w-E_c w\|_*+
                 \nu NL\|R_T o\|_*\right\|_{L^2_\omega}
 \lesssim L^{-1}.
\end{equation}
In the second term we used \(\sqrt\nu N\langle D_k o\rangle\lesssim L^{-1}\).

The toroidal source \(\nu R_{S_o}o-E_c o\) can be removed before using
the coupled resolvent. In fact the unweighted norm suffices. For the
Dirichlet solution
\((Q-\nu S_o)z_1=\nu R_{S_o}o-E_c o\),
the preceding dual estimate on \(R_{S_o}o\) is \(C|D_k o|/L\).
Also
\(\|E_c o\|_*\lesssim\eta^3|D_k o|\) since \(o(1)=0\).
Hence \eqref{eq:torrough} and \(\eta^3=\nu/L\) give
\[
 |D_k z_1|\lesssim L^{-1}|D_k o|,\qquad
 \sqrt\nu NL\langle D_k z_1\rangle\lesssim L^{-1}.
\]
The last expression is exactly the cost of its poloidal coupling in
\eqref{eq:rein}.

\subsection{Slope, impulses and couplings}

We now show
\begin{equation}\label{eq:derY}
 \sqrt L\|J_*(Y\Phi)\|_{L^2_\omega}\lesssim P/L .
\end{equation}
Applying \eqref{eq:comm1} to \eqref{eq:syst} gives the same left sides
on \(v,\Psi,z\), with sources
\begin{align*}
 &X w_0'+\nu R_T w-E_c w-2\nu n\ell R_T o+
                       i\ell(c_1\psi_e-Xc_1'\Phi),\\
 &X o_0'+\nu R_{S_o}o-E_c o+
 2in(\kappa^{-2}\psi_e-X(\kappa^{-2})'\Phi)
 +2\nu n\ell\{X(\kappa^{-4})'-a_c\kappa^{-4}\}w .
\end{align*}
This calculation precedes the slope correction, so \(\Psi'(1)\)
has the possibly nonzero value in \eqref{eq:psierr}.

First remove \(z_1\) as above and subtract \(\Psi'(1)u_b\) from \(v\)
to restore the clamped condition. Only the observation and the couplings
of the latter field enter the remaining estimate. Indeed
\[
 \big(1+(P\eta)^{-1/2}\big)
       \big(\sqrt{P/A_b}+\eta^{3/4}\big)\lesssim1,
\]
so \eqref{eq:unit}, \eqref{eq:psierr} and \eqref{eq:dbase} give total
cost \(C/L\). A full derivative norm of the unit-slope vorticity is not
needed here.

The terms \(Xw_0'\) and \(Xo_0'\) are sums of two fixed spatial impulses
times bounded functions of \(\omega\) on this band. For each pair
\((f,g)\) of spatial coefficients, \(|X|\lesssim r/L\) coefficientwise
and \eqref{eq:auxdata} give
\[
 |f|+NL|g|\lesssim L^{-1}\|D_k w_0\|_{L^2(r\,dr)}
                 +N|D_k o_0|\lesssim P/L .
\]
Use the two impulse bounds of Appendix~\ref{app:endpoint}, and then
multiply the resulting stationary solutions by their frequency coefficients.
Each is clamped. This is why arbitrary moments of the cut data had to be
allowed there.

The commutator sources have already been estimated. For the terms in
\(\Phi,\psi_e\) use the two strong terms of \eqref{eq:cost} since their
traces vanish. Explicitly,
\begin{align*}
 J_*(c_1\psi_e-Xc_1'\Phi)&\lesssim L^{-1}J_*(\Phi),\\
 |\kappa^{5/2}D_k(\kappa^{-2}\psi_e-X(\kappa^{-2})'\Phi)|
    &\lesssim L^{-1}J_*(\Phi).
\end{align*}
These inequalities follow from \eqref{eq:psierr},
\(L(|X|/r+|X'|)\lesssim1\) and
\(|\partial_r^j(\kappa^{-m})|\lesssim_m r^{-j}\kappa^{-m}\)
for \(j\le2\). The term involving \(w\) in the second source uses
the rough cost \(C L^{-1}\sqrt\nu\,|k_r w|\), as in \eqref{eq:rein}.
Thus the remaining clamped pair has observation bounded by \(C/L\)
in \(L^2_\omega\) by \eqref{eq:cost} and \eqref{eq:dbase}. Restoring
the impulses, the slope layer and \(\psi_e\) proves \eqref{eq:derY}.

At fixed indices and viscosity the estimates may first be applied to
smooth physical data. The larger admissible exponential weight supplies
the frequency derivative in the graph norms, and the equations give
interior smoothness and ordinary boundary traces away from the axis.
For smooth regular modes \(X=O(r)\) at zero with \(X/r\) smooth in
\(r^2\) there, so the differentiated quantities stay on the regular
branch. The estimates pass by approximation in the Stokes domain.
Equivalently, the identities for the rough sources hold in the dual
of the form domain and the uniform bounds pass by weak compactness.

\subsection{Two consequences of the differentiated bound}

Use the mass norm \(\|f\|_{\mathfrak m}=|\kappa^{3/2} f/r|\).
Since \(|p_0(-\omega/\ell)|\le|p_0(Z)|\) and
\[
 \|X\Phi'\|_{\mathfrak m}\lesssim(P/L)J_*(\Phi),
\]
\eqref{eq:derY} proves \eqref{eq:Sm}. To obtain \eqref{eq:Sd}, put
\(\xi=-\omega/\ell\) and replace \(Z\) in \(Y\) by \(\xi\), obtaining
\(Y_0\) and a real \(X_0\). With \(2b\) admissible, \Crefp{Lemma 19.4}
gives \(\sqrt L\,b\|J_*(\partial_\omega\Phi)\|_2\lesssim1\).
The change in the polynomial is \(O(b/L)\).
The change in \(X\) and its first derivative is \(O(b/L^2)\), supported
in the outer half. There
\(|\sqrt\kappa\Phi''|\lesssim\sqrt P |w|+P J_*(\Phi)\).
Hence
\[
 \sqrt L\|J_*((X-X_0)\Phi')\|_{L^2_\omega}
 \lesssim \frac b{L^2}\big(P+\sqrt{LP}(\nu L)^{-1/4}\big)
 \lesssim P/L .
\]
Thus \eqref{eq:derY} holds with \(Y_0\). For \(f=\Phi\), integration by
parts in the real part gives
\begin{align*}
 &2\Re\int\kappa\big((X_0 f')'\bar f'+k_r^2 X_0 f'\bar f\big)\,dr\\
 &\qquad=\int\left((2\kappa X_0'-(\kappa X_0)')|f'|^2
                       -(\kappa k_r^2 X_0)'|f|^2\right)\,dr .
\end{align*}
Both endpoint terms vanish for regular modes by \(X_0(1)=X_0(0)=0\)
and \(N\ge1\). The last line is bounded by \(C J_*(f)^2/L\).
On differentiating \(J_*(f)\), regularized first as
\((J_*(f)^2+\epsilon^2)^{1/2}\), we obtain
\[
 |p_0(\xi)\partial_\omega J_*(f)|
 \lesssim J_*(Y_0 f)+L^{-1}J_*(f).
\]
The change of variable \(|d\omega|=L|d\xi|\) gives \eqref{eq:Sd}
and completes the proof.
\section*{Reproducibility}
The source archive includes the Python programs, data and run logs in
\texttt{anc/}. The checks reproduce the opening examples, the exact
vertex evaluations in Lemma~\ref{lem:vertex} and the power calculations,
and test symbolic identities. In the vertex calculation each of the
two bounds is evaluated at 12 inner and 5 outer vertices, giving 34
evaluations. The checks cover finite calculations only. The analytic
estimates and the external hypotheses of Section~\ref{sec:status}
require separate mathematical justification.

\section*{Research direction, AI assistance and human review}
Rui Hao directed the research on the stability of pipe Poiseuille flow under the condition of zero initial axial mean.

ChatGPT and Codex assisted with the analysis of the stability estimates, the review of the proofs, the finite calculations and the preparation of the manuscript and verification files. AI generated most of the manuscript.

Rui Hao has reviewed and understood parts of the work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted to use this work for AI training or fine-tuning.

\end{document}